%% file: paper.tex
\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\usepackage{xstring}
\usepackage{needspace}
\DeclareFieldFormat{url}{\url{#1}}
\DeclareFieldFormat{doi}{\textsc{doi}\addcolon\space\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\rev}{69485509c4317cb59d726ce415d798cecb5dd6e75b672d0db8f1d664eb43781f}
\newcommand{\revB}{d1d3dbe6956403f9aa805d95d8db5b8f98fd43ddf7f2e8ba6ce1f346372c938c}

\newcommand{\lettered}[1]{\addtocounter{theorem}{-1}\renewcommand{\thetheorem}{#1}%
  \renewcommand{\theHtheorem}{main.#1}}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\nset}[1]{[#1]}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\ind}[1]{\mathbf 1[#1]}

\newcommand{\Mat}[3]{M_{#2,#3}(#1)}
\newcommand{\irk}[2]{\rho_{#1}(#2)}
\newcommand{\op}[1]{#1^{\mathrm{op}}}
\newcommand{\mapc}[2]{#1^{#2}}
\DeclareMathOperator{\Sylv}{Sylvester}
\DeclareMathOperator{\FlatCol}{FlatColumnSpace}
\DeclareMathOperator{\FlatKer}{FlatKernel}
\DeclareMathOperator{\Dim}{Dim}
\DeclareMathOperator{\Spans}{Spans}
\DeclareMathOperator{\RCoh}{Coh}
\DeclareMathOperator{\FFK}{FreeKer}
\newcommand{\W}[1]{W_{#1}}

\newcommand{\words}[1]{#1^{*}}
\newcommand{\ew}{e}
\newcommand{\SB}[2]{S_{#1}(#2)}
\newcommand{\DB}[2]{D_{#1}(#2)}
\newcommand{\ps}[2]{#1[\![#2]\!]}
\newcommand{\restr}[2]{#1|_{#2}}
\newcommand{\ofps}[1]{\iota_{#1}}
\newcommand{\tolt}[1]{\pi_{#1}}
\newcommand{\rqt}[1]{\partial_{#1}}
\newcommand{\rvs}[1]{#1^{\vee}}

\newcommand{\FA}[2]{#1\langle #2\rangle}
\newcommand{\Compl}[2]{\widehat{#1\langle #2\rangle}}
\newcommand{\augid}{\mathfrak a}

\newcommand{\ball}[2]{\mathrm B(#1,#2)}
\newcommand{\Ip}[1]{I(#1)}
\newcommand{\IX}{I_X}
\newcommand{\Hv}[1]{H(#1)}
\newcommand{\Nv}[1]{N(#1)}
\newcommand{\Fr}[1]{F_{#1}}
\DeclareMathOperator{\SphC}{Sph}
\DeclareMathOperator{\Pres}{Pres}
\DeclareMathOperator{\Germ}{Germ}
\newcommand{\Hahn}[2]{#1(\!(t^{#2})\!)}
\newcommand{\Lex}{\Z\times_{\mathrm{lex}}\Z}

\title{Sylvester domains and weak global dimension of free power series rings}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Sylvester domains and free power series rings}

\hypersetup{
  pdftitle={Sylvester domains and weak global dimension of free power series rings},
  pdfauthor={Yifeng Li},
  pdfsubject={Let S\_B(X) be the ring of all noncommutative formal power series over a ring B in a set X, and let D\_B(X) be its subring of series with finitely many nonzero coefficients in each degree, which for commutative B is isomorphic to the augmentation-adic completion of the free algebra. These rings can differ when X is infinite. We prove that over a principal ideal domain both are Sylvester domains, have finite free kernels on both sides, and preserve inner rank upon passage to the fraction field. Their weak global dimension is 1[B is not a field] + 1[X is nonempty]. For an infinite alphabet and a commutative Bezout domain B, the completion is a Sylvester domain if and only if B is a principal ideal domain. The same criterion characterizes right and left coherence and weak global dimension at most two. For unrestricted series over the valuation ring of a valuation onto a nontrivial totally ordered abelian group and a nonempty countable alphabet, we characterize the Sylvester property, weak global dimension two and preservation of inner rank by a two-dimensional interpolation condition. Its failure is witnessed over one variable by a row of length three. Finally, we construct a coherent valuation domain of weak global dimension one whose one-variable power series ring has weak global dimension two and is incoherent. All results are formalised in Lean 4.},
  pdfkeywords={free power series, Sylvester domain, inner rank, weak global dimension, coherent ring, valuation ring, Bézout domain, Hahn series, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $\SB BX$ be the ring of all noncommutative formal power series over a ring $B$ in a set $X$,
and let $\DB BX$ be its subring of series with finitely many nonzero coefficients in each degree,
which for commutative $B$ is isomorphic to the augmentation-adic completion of the free algebra.
These rings can differ when $X$ is infinite. We prove that over a principal ideal domain both are
Sylvester domains, have finite free kernels on both sides, and preserve inner rank upon passage to
the fraction field. Their weak global dimension is $\ind{B\text{ is not a field}}+\ind{X\ne\varnothing}$.
For an infinite alphabet and a commutative Bézout domain $B$, the completion is a Sylvester domain
if and only if $B$ is a principal ideal domain. The same criterion characterizes right and left
coherence and weak global dimension at most two. For unrestricted series over the valuation ring of
a valuation onto a nontrivial totally ordered abelian group and a nonempty countable alphabet, we
characterize the Sylvester property, weak global dimension two and preservation of inner rank by a
two-dimensional interpolation condition. Its failure is witnessed over one variable by a row of
length three. Finally, we construct a coherent valuation domain of weak global dimension one whose
one-variable power series ring has weak global dimension two and is incoherent. All results are
formalised in Lean~4.
\end{abstract}

\keywords{free power series, Sylvester domain, inner rank, weak global dimension, coherent ring,
valuation ring, Bézout domain, Hahn series, formal verification}

\section{Introduction}\label{sec:intro}

\input{sections/intro}

\section{Series, kernels and the completion}\label{sec:defs}

\input{sections/defs}

\section{Field series, finite observation and coefficient descent}\label{sec:descent}

\subsection{Recovering the input constant}\label{sec:pid}

\input{sections/pid}

\subsection{Finite subalphabets and field embeddings}\label{sec:field}

\input{sections/field}

\section{Degreewise finite series over Bézout domains}\label{sec:bezout}

\input{sections/bezout}

\section{Valuation interpolation and matrix obstructions}\label{sec:tests}

\input{sections/tests}

\section{Integral factorization and bounded chains}\label{sec:lift}

\input{sections/lift}

\section{Coarsening and simultaneous elimination}\label{sec:elimination}

\subsection{Lifting across an empty intersection}\label{sec:residue}

\input{sections/residue}

\subsection{Simultaneous elimination for countable alphabets}\label{sec:order}

\input{sections/order}

\section{Real value groups, higher-rank examples and open questions}\label{sec:examples}

\subsection{Arbitrary alphabets and real value groups}\label{sec:real}

\input{sections/real}

\subsection{Weak dimension two without coherence}\label{sec:hahn}

\input{sections/hahn}

\subsection{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Xue states, for a commutative ring $A$ that is complete and separated for a regular nonunit
$\pi$ such that $A/\pi A$ is a valuation domain whose value group is a dense subgroup of $\R$, in
particular for the power series ring in one variable over such a valuation domain, that the weak global dimension of $A$ is $2$ if the value
group is $\R$ and the completion of the fraction field of $A/\pi A$ is spherically complete, and $3$
otherwise \cite[Theorem~1.1, p.~2]{Xue2027}. Let $v$, $\Gamma$, $V$ and $X$ be as in \cref{thm:B},
with $X$ countable, and suppose that the condition $P$ of \cref{thm:B} fails. What is the weak
global dimension of $\SB VX$ in the usual sense, the supremum of the flat dimensions of its right
modules defined by $\mathrm{Tor}$, when $\Gamma$ has rank greater than one or $X$ has more than one
element, and is it bounded by a constant independent of $v$ and $X$? The matrix conditions of
\cref{def:flat} distinguish only the values $0$, $1$ and $2$.
\item For every infinite set $X$ and every commutative Bézout domain $B$, $\Compl BX$ is a Sylvester
domain exactly when $B$ is a principal ideal domain (\cref{thm:F}(v)), and for every set $X$ with
two distinct letters it is not one when $B$ does not have scalar interpolation (the paragraph after
\cref{thm:F}); for the valuation ring $V$ of a valuation onto a nontrivial totally ordered abelian
group and finite nonempty $X$, $\Compl VX$ is a Sylvester domain exactly when the condition $P$ of
\cref{thm:B} holds (\cref{thm:B}(i), \cref{prop:completion} and \cref{sec:facts}(f)).
For a fixed finite nonempty set $X$, for which commutative Bézout domains $B$ with scalar
interpolation is $\Compl BX$ a Sylvester domain?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists, for a numbered theorem, proposition, lemma, corollary, definition or remark, the
declarations corresponding to it, including definitions and auxiliary declarations where the
printed statement combines several facts, and the files that contain them. The declarations are those of batches \texttt{B0176} and \texttt{B0212} of
\cite{clarelab2026math}, of the two Lake projects \texttt{papers/P0063/lean} and
\texttt{papers/P0063/lean-bezout} of \cite{li2026math}, and of Mathlib where the row names a path
such as \path{Mathlib/RingTheory/HahnSeries/Valuation.lean}, which denotes that file of Mathlib at the
commit \texttt{fc4f59e5} recorded in the manifests of both projects. Batch \texttt{B0176} supplies
\texttt{R0450}, \texttt{R0451} and \texttt{R0452}; batch \texttt{B0212} supplies \texttt{R0578},
\texttt{R0579}, \texttt{R0580} and the flat-dimension theorems. In a row that names a file of a Lake
project, the declarations in that file are proved in that project, from declarations of the
project, of the batch it requires and of Mathlib. Batch \texttt{B0176} proves the positive assertions
of the second item of \cref{thm:E} through the criterion for spherically complete valuations, and
the project \texttt{papers/P0063/lean} proves them through \cref{thm:B}. For a ring $S$, the predicate
\texttt{HasWeakGlobalDimension}~$S$~$n$ of \texttt{B0176/Statements/Main.lean} is declared for
every natural number $n$ and is false for $n>2$; for $n\in\{0,1,2\}$ it is $\Dim(S,n)$ of
\cref{def:flat}.

A path such as \texttt{B0176/Statements/Main.lean} denotes the file
\path{batches/B0176/B0176/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0176}, and the names in it are relative to the namespace \texttt{B0176}; this batch contains
no copies of modules of other batches and no libraries of other authors, and it requires only
Mathlib. A path such as \texttt{B0212/Statements/Main.lean} denotes the file
\path{batches/B0212/B0212/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, the commit of the tag
\texttt{B0212}, with names relative to the namespace \texttt{B0212}; this batch requires only Mathlib
and contains, in \path{batches/B0212/B0176}, unchanged copies of the files of \texttt{B0176} that it
imports, against which \texttt{papers/P0063/lean-bezout} is compiled. A path such as
\texttt{P0063/Theorems.lean} denotes the file \path{papers/P0063/lean/P0063/Theorems.lean} of
\cite{li2026math}, with names relative to the namespace \texttt{P0063}, and a path such as
\texttt{P0063Bezout/Theorems.lean} denotes the file
\path{papers/P0063/lean-bezout/P0063Bezout/Theorems.lean}, with names relative to the namespace
\texttt{P0063Bezout}.

\input{leanmap}

\end{document}

%% file: sections/intro.tex
The inner rank $\irk SA$ of a matrix $A$ over a ring $S$ is the least width of a factorization
$A=UD$, and a ring $S$ with $1\ne0$ is a Sylvester domain if whenever $P\in\Mat Sab$,
$Q\in\Mat Sbc$ and $PQ=0$, one has $\irk SP+\irk SQ\le b$ (\cref{def:rank}); in this paper
principal ideal domains are commutative. Dicks and Sontag
show that a Sylvester domain has weak global dimension at most two \cite[Theorem~6,
p.~253]{DicksSontag1978}. They record that free power series algebras over a
field are Sylvester domains and, after Bedoya and Lewin, that one indeterminate over a principal
ideal domain gives one \cite[p.~261]{DicksSontag1978}. Their Problem~3 asks whether free algebras
over Bézout domains, even over valuation rings, and free power series algebras, even over principal
ideal domains or valuation rings, are Sylvester domains, and what weak global dimension the latter
have \cite[\S7, p.~268]{DicksSontag1978}. Ara and Dicks state that free algebras over commutative
Bézout domains are Sylvester domains by Theorem~3.3 of \cite{Dicks1983} \cite[Open Questions~3.9,
p.~9, and proof of Theorem~3.3, p.~7]{AraDicks2007}. They complete the free algebra at the powers of its
augmentation ideal \cite[Notation~3.1, pp.~6--7]{AraDicks2007} and ask whether this completion is
a Sylvester domain for commutative Bézout coefficients, noting that the case of a principal ideal
domain is open \cite[Open Questions~3.9(3), p.~9]{AraDicks2007}.

\paragraph{Principal ideal domains.}
Let $\SB BX$ be the ring of all free power series over a ring $B$ in a set $X$ and $\DB BX$ its
subring of series with finitely many nonzero coefficients in each degree (\cref{def:series}); the
predicates $\W2$, $\Dim$, $\FlatKer$, $\RCoh$ and $\FFK$ and the matrices $A_K$ are those of
\cref{def:rank} and \cref{sec:defs}.

\needspace{12\baselineskip}
\begingroup\lettered{A}
\begin{theorem}\label{thm:A}
Let $B$ be a principal ideal domain with fraction field $K$ and canonical map $\varphi\colon B\to
K$, let $L$ be a field, $f\colon K\to L$ a ring map and $X$ a set, and put
$d=\ind{B\text{ is not a field}}+\ind{X\ne\varnothing}$. Let $S$ be $\SB BX$ or $\DB BX$.
\begin{enumerate}[label=(\roman*)]
\item $S$ is a Sylvester domain, and $\FFK(S)$, $\FFK(\op S)$ and $\Dim(S,d)$ hold.
\item For all $a,b\in\N$ and $A\in\Mat Sab$, $\irk{\SB KX}{A_K}=\irk SA$,
$\irk{\SB KJ}{\restr{(A_K)}J}\le\irk SA$ for every finite $J\subseteq X$, and
$\irk{\SB KJ}{\restr{(A_K)}J}=\irk SA$ for some finite $J\subseteq X$.
\item $\irk{\SB BX}A=\irk{\SB LX}{\mapc A{f\circ\varphi}}$ for every matrix $A$ over $\SB BX$,
and $\irk{\DB BX}A=\irk{\DB LX}{\mapc A{f\circ\varphi}}$ for every matrix $A$ over $\DB BX$.
\end{enumerate}
\end{theorem}
\endgroup

By \cref{prop:completion}, $\DB BX$ is isomorphic to the augmentation completion $\Compl BX$ for
commutative $B$; for a principal ideal domain $B$ the isomorphism and its opposite carry
\cref{thm:A}(i) over (\cref{sec:facts}(d), (e)), so that $\Compl BX$ is a Sylvester domain with
finite free right and left kernels, hence right and left coherent, with $\Dim(\Compl BX,d)$; and if $v$ is an
additive valuation of a field $K$ with valuation ring $V$ and inclusion $\iota\colon V\to K$ such
that $\Pres(v,X)$ holds (\cref{sec:valuations}), then \cref{thm:A}(ii), (iii) for $B=K$, applied to $A_K$, show
that for every matrix $A$ over $\SB VX$ the inner rank $\irk{\SB VX}A$ is the maximum of the inner
ranks of the restrictions of $A_K$ to finite subsets of $X$ and equals
$\irk{\SB LX}{\mapc A{f\circ\iota}}$ for every field $L$ and every ring map $f\colon K\to L$.

The direct predecessors of \cref{thm:A} are the cases recorded by
Dicks and Sontag, the completion of the free algebra over a field, which is a local semifir
\cite[Theorem~2.9.5 and Proposition~2.9.9, pp.~160--161]{Cohn2006}, the free algebra over a
principal ideal domain \cite[Corollary~14, p.~260]{DicksSontag1978}, also
\cite[Theorem~5.5.4, p.~292]{Cohn2006}, and, for power series in
one variable over a principal ideal domain that is not a field, right coherence and weak global
dimension two \cite[Theorem~2 and Corollary~1, pp.~23--24]{JondrupSmall1974}. The proof of
Corollary~14 of Dicks and Sontag, through their Theorem~13 \cite[p.~259]{DicksSontag1978}, shows
that the map from the free algebra over a principal ideal domain to the free algebra over its
fraction field preserves inner rank. Jaikin-Zapirain and
Souza state that $\mathbb F_p[[G]]$ is a Sylvester domain with the finite-quotient rank for finitely
generated torsion-free pro-$p$ groups $G$ with an open free-by-$\Z_p$ subgroup \cite[Theorem~1.1,
p.~454]{JaikinSouza2026}, using skew power series \cite[Proposition~4.1, p.~469]{JaikinSouza2026};
\cref{thm:A} is applied to completed group algebras in \cite[\S10, proof of Theorem~2.12(4) and
Corollary~10.2]{Li2026rank}.

\paragraph{Bézout domains.}
A commutative Bézout domain is a commutative domain in which every finitely generated ideal is
principal. Let $B$ be one, with fraction field $K$; we identify $B$ with its image in $K$. We say that
$B$ has scalar interpolation if for all sequences $(\ell_i)_{i\in\N}$ in $K$ and $(u_j)_{j\in\N}$ in
$B$ such that some $a\in B$ with $a\ne0$ has $a\ell_i\in B$ for all $i$, and $\ell_iu_j\in B$ for all
$i$ and $j$, there is $c\in B$, possibly $c=0$, with $\ell_ic\in B$ for all $i$ and $c\mid u_j$ in $B$
for all $j$.

\needspace{10\baselineskip}
\begingroup\lettered{F}
\begin{theorem}\label{thm:F}
Let $B$ be a commutative Bézout domain with fraction field $K$, let $X$ be a set and $D=\DB BX$.
\begin{enumerate}[label=(\roman*)]
\item If $B$ does not have scalar interpolation and $X$ contains two distinct letters, there are
$T\in\Mat D12$ and $Z\in\Mat D22$ with $TZ=0$ such that $\FlatKer(T)$ fails, $\irk DZ=2$ and
$\irk{\SB KX}{Z_K}=1$, and neither $\RCoh(D)$ nor $\RCoh(\op D)$ holds.
\item If $B$ has scalar interpolation, $B$ is not a principal ideal domain and $X$ is infinite,
there are $T\in\Mat D13$ and $Z\in\Mat D33$ with $TZ=0$ such that $\FlatKer(T)$ fails,
$\irk DZ=3$ and $\irk{\SB KX}{Z_K}=2$, and neither $\RCoh(D)$ nor $\RCoh(\op D)$ holds.
\item If $X$ is infinite, each of $\Sylv(D)$, $\W2$ for $D$, $\RCoh(D)$, $\RCoh(\op D)$ and the
statement that $\irk DA=\irk{\SB KX}{A_K}$ for all $m,n\in\N$ and every $A\in\Mat Dmn$ is
equivalent to $B$ being a principal ideal domain.
\item Let $v$ be an additive valuation of a field $K$ onto a nontrivial totally ordered abelian group
$\Gamma$, with valuation ring $V$, and let $X$ be infinite. Then each of the five statements of
(iii) for $B=V$ and $D=\DB VX$, with $A_K$ formed with the inclusion $V\subseteq K$, is equivalent to
the existence of an isomorphism of ordered groups $\Gamma\to\Z$.
\item Let $\theta\colon D\to\Compl BX$ be the isomorphism of \cref{prop:completion}. If $X$ is
infinite, each of $\Sylv(\Compl BX)$, $\W2$ for $\Compl BX$, $\RCoh(\Compl BX)$,
$\RCoh(\op{\Compl BX})$ and the statement that
$\irk{\Compl BX}A=\irk{\SB KX}{(\mapc A{\theta^{-1}})_K}$ for all $m,n\in\N$ and every
$A\in\Mat{\Compl BX}mn$ is equivalent to $B$ being a principal ideal domain, and in the situation of
(iv) each of these five statements for $B=V$ is equivalent to the existence of an isomorphism of
ordered groups $\Gamma\to\Z$. Each of the five statements of (iii) holds for $\DB BY$ for every set
$Y$ if and only if $B$ is a principal ideal domain, and the same holds for the five statements on
$\Compl BY$, formed with the isomorphism $\DB BY\to\Compl BY$ of \cref{prop:completion}.
\end{enumerate}
\label{cor:completion-bezout}
\end{theorem}
\endgroup

The construction of part (i) uses two letters. If $B$ does not have scalar interpolation and $X$
contains two distinct letters, none of the five statements of (iii) holds for $\DB BX$ and none of
the five statements of (v) holds for $\Compl BX$, and if moreover $X$ is finite, so that
$\DB BX=\SB BX$ (\cref{sec:facts}(f)), none of the five statements of (iii) holds with $\SB BX$ in
place of $D$.
The two support conventions differ for valuation rings: for a field $k$ and the valuation ring $V$
of the Hahn valuation of $\Hahn k\R$ (\cref{def:hahn}), the ring $\SB VX$ satisfies $\Dim(\SB VX,2)$, is a Sylvester
domain and preserves inner ranks into $\SB{\Hahn k\R}X$ for every nonempty set $X$, while for every
infinite set $X$ none of the five statements of (iii) holds for $\DB VX$ (see \eqref{prop:supports} in \cref{sec:hahn}).
This $V$ is not a principal ideal domain, while for every finite nonempty set $X$ each of the five
statements of (iii) holds for $\DB VX$, with $A_K$ formed with the inclusion $V\subseteq\Hahn k\R$;
so the infinite alphabet in (iii) and (iv) cannot be replaced by a fixed finite one.

\Cref{thm:A} answers the Sylvester question of Problem~3 for principal ideal domains, for the ring
$\SB BX$ of all series and for $\DB BX$, and by \cref{prop:completion} the principal ideal domain
case of Question~3.9(3) of Ara and Dicks for every alphabet. \Cref{thm:F}(v) classifies the
completion for infinite alphabets, and \cref{prop:lex} gives a negative answer to the general Bézout
question already for one variable.

\paragraph{Valuation domains.}
Let $v$ be an additive valuation of a field $K$ onto a nontrivial totally ordered abelian group
$\Gamma$, with valuation ring $V$, and let $P$ be the conjunction of the following two conditions
(\cref{def:valuation,def:balls}). Interpolation $\Ip\N$: for all sequences $\alpha,\beta$ in
$\Gamma$ with $\alpha_i\le\beta_j$ for all $i,j\in\N$ some $\gamma\in\Gamma$ has
$\alpha_i\le\gamma\le\beta_j$ for all $i,j$. The ball condition $\Nv v$: for every decreasing
sequence of balls $\ball{c_n}{\rho_n}=\{x\in K:v(x-c_n)\ge\rho_n\}$ whose thresholds $\rho_n$ are
bounded above and whose intersection is empty, there are a convex subgroup $D\le\Gamma$, an element
$\eta\in\Gamma$ and $N\in\N$ such that $\rho_n\in\eta+D$ for all $n\ge N$ and every element of
$\eta+D$ is at most $\rho_n$ for some $n\ge N$. The condition $\Fr r$ is interpolation for
countable families of rows in $K^r$ and integral columns in $V^r$ (\cref{def:fgi}); $\IX$, $\Hv v$
and $\Pres(v,X)$ are defined in \cref{sec:valuations}, and $A_x$ is the image of a matrix $A$ over
$\ps Vz$ along a letter $x$ (\cref{def:series}).

\needspace{10\baselineskip}
\begingroup\lettered{B}
\begin{theorem}\label{thm:B}
Let $K$ be a field, $\Gamma$ a nontrivial totally ordered abelian group and $v$ an additive
valuation of $K$ onto $\Gamma$ with valuation ring $V$, put $P=\Ip\N\wedge\Nv v$, and form $A_K$
with the inclusion $V\subseteq K$.
\begin{enumerate}[label=(\roman*)]
\item Let $X$ be a nonempty countable set and $S=\SB VX$. Then each of the following is equivalent
to $P$: $\W2$ for $S$; $\Dim(S,2)$; $\Sylv(S)$; $\Pres(v,X)$; $\FlatKer(T)$ for every
$T\in\Mat S13$; $\irk ST+\irk SZ\le3$ for all $T\in\Mat S13$ and $Z\in\Mat S33$ with $TZ=0$;
$\irk SZ=\irk{\SB KX}{Z_K}$ for every $Z\in\Mat S33$.
\item $\Fr2$ holds if and only if $P$ holds; for every $r\in\N$ with $r\ge2$, $\Fr r$ holds if and
only if $P$ holds; and $\Fr r$ holds for every $r\in\N$ if and only if $P$ holds.
\end{enumerate}
\end{theorem}
\endgroup

\begingroup\lettered{C}
\begin{theorem}\label{thm:C}
Let $K$, $\Gamma$, $v$, $V$ and $P$ be as in \cref{thm:B}.
\begin{enumerate}[label=(\roman*)]
\item If $P$ fails, there are $C\in\Mat{\ps Vz}13$ and $A\in\Mat{\ps Vz}33$ with $CA=0$ such that
for every set $X$ and every $x\in X$
\[
\irk{\SB VX}{C_x}=1,\qquad \irk{\SB VX}{A_x}=3,\qquad
\irk{\SB KX}{(A_x)_K}=2,\qquad \text{not }\FlatKer(C_x).
\]
\item For every nonempty set $X$, if $\IX$ fails, then $\SB VX$ does not satisfy $\W2$, $\SB VX$ is
not a Sylvester domain, and $\Pres(v,X)$ fails.
\item If $\Hv v$ holds, then for every nonempty set $X$ each of $\Dim(\SB VX,2)$, $\Sylv(\SB VX)$
and $\Pres(v,X)$ is equivalent to $\IX$, and if $\IX$ fails, $\SB VX$ does not satisfy $\W2$.
\end{enumerate}
\end{theorem}
\endgroup

\needspace{8\baselineskip}
\begingroup\lettered{D}
\begin{theorem}\label{thm:D}
Let $K$ be a field, $\Gamma$ a nontrivial additive subgroup of $\R$ with the order of $\R$, $v$ an
additive valuation of $K$ onto $\Gamma$ with valuation ring $V$, and $X$ a nonempty set. Let $Q$ be
the statement that (some $d\in\Gamma$ with $d>0$ has $d\le g$ for every $g\in\Gamma$ with $g>0$,
or $\Gamma=\R$) and $\Hv v$ holds. Then each of $\Dim(\SB VX,2)$, $\Sylv(\SB VX)$ and $\Pres(v,X)$ is
equivalent to $Q$, and if $Q$ fails, $\SB VX$ does not satisfy $\W2$; $\RCoh(\SB VX)$ is equivalent
to $Q$, $\RCoh(\op{\SB VX})$ is equivalent to $Q$, and if $Q$ holds, then $\FFK(\SB VX)$ and
$\FFK(\op{\SB VX})$ hold.
\end{theorem}
\endgroup

The direct predecessors of \cref{thm:D} are in one variable. Jøndrup and Small record Gruson's
question on valuation rings of rank one \cite[p.~22]{JondrupSmall1974}; for a valuation onto a
nontrivial subgroup of $\R$, \cref{thm:D} with one letter shows that $\ps Vz$ is right coherent
exactly under the condition $Q$ (\cref{sec:real}).
For complete $K$ with value group $\R$, Wang proves that coherence of $\ps{\mathcal O_K}z$ is
equivalent to spherical completeness \cite[v1, Theorem~1.1(i), p.~1]{Wang2026}. His positive proof
passes to the stable images of the kernels modulo the powers of a regular parameter, whose
transition maps are surjective \cite[v2, Proposition~3.2, p.~3, and proof of Theorem~3.1,
pp.~3--4]{Wang2026}; in the negative construction completeness is used only for an empty nested
family of balls with valuation thresholds bounded above \cite[v2, Remark~4.3, p.~6]{Wang2026}, an
observation he credits to Adam Jones \cite[v2, Acknowledgements, p.~12]{Wang2026}. Aouichaoui,
Jones and Wang state, for a valuation ring $V$ of rank one with value group $\Gamma\subseteq\R$,
that coherence of $\ps Vz$ and the identity $\mathrm{w.gl.dim}\,\ps Vz=\mathrm{w.gl.dim}\,V+1$ are each
equivalent to $V$ being almost maximal with $\Gamma=0$, $\Gamma\cong\Z$ or $\Gamma=\R$ \cite[v2,
Theorem~A, p.~2]{AJW2026}, where almost maximal means that for every $\varepsilon>0$ every descending chain of
closed balls of radius at least $\varepsilon$ in the fraction field has nonempty intersection \cite[v2,
Section~2.2, p.~6]{AJW2026}. A Lean theorem of Google DeepMind gives, for a field $k$, the
nonnegative subring $V$ of $\Hahn k\R$ and $S=\ps Vz$, a basis of size at most $n$ of the kernel of
every $S$-linear map $S^n\to S^m$ \cite[lines~766--802]{DeepMindHahn}; under the condition of
\cref{thm:D}, the right kernel of every matrix over $\SB VX$ with $b$ columns has a basis of at most
$b$ elements (\cref{sec:real}).

\paragraph{Weak dimension two without coherence.}

\needspace{8\baselineskip}
\begingroup\lettered{E}
\begin{theorem}\label{thm:E}
\begin{enumerate}[label=(\roman*)]
\item Let $K$ be a field, $v\colon K\to\Gamma\cup\{\infty\}$ an additive valuation with valuation
ring $V$, and $a,c\in K$ with $a\ne0$, $v(c)>0$ and $n\,v(c)<v(a)$ for every $n\in\N$. Then
$\ps Vz$ is not right coherent, and for every nonempty set $X$ neither $\SB VX$ nor $\op{\SB VX}$
is right coherent.
\item There are ultrafilters $\mathcal U$ on $\N$ with $\{n\}\notin\mathcal U$ for every $n\in\N$.
Let $k$ be a field and $\mathcal U$ such an ultrafilter, and let $V$ be the valuation ring of the Hahn valuation $v$ of
$\Hahn k\Gamma$ for $\Gamma=\Germ(\mathcal U,\Z)$ (\cref{def:hahn}). Then $\RCoh(V)$ and $\Dim(V,1)$ hold, every
$V$-module $M$ has $\operatorname{fd}_VM\le1$ and some $V$-module is not flat, $\Dim(\ps Vz,2)$
holds, every $\ps Vz$-module $M$ has $\operatorname{fd}_{\ps Vz}M\le2$, some $\ps Vz$-module $M$
does not have $\operatorname{fd}_{\ps Vz}M\le1$, and $\ps Vz$ is not right coherent. For every
nonempty countable set $X$ the statements $\Dim(\SB VX,2)$, $\Sylv(\SB VX)$ and $\Pres(v,X)$ hold while neither $\SB VX$ nor
$\op{\SB VX}$ is right coherent.
\end{enumerate}
\end{theorem}
\endgroup

Jøndrup and Small derive the identity $\mathrm{w.gl.dim}\,\ps Vz=\mathrm{w.gl.dim}\,V+1$ from left
coherence \cite[Lemma~1, p.~21]{JondrupSmall1974}. Aouichaoui, Jones and Wang ask whether the
identity holds for valuation rings of rank greater than one \cite[v2, p.~3]{AJW2026} and propose
the conjecture that for a coherent ring $R$, $\ps Rz$ is coherent if and only if its weak dimension
is that of $R$ plus one \cite[v2, Conjecture~1.1, p.~4]{AJW2026}. By \cref{thm:E}(ii), with weak
dimension measured by flat resolutions as in \cref{lem:homological}(c), the implication from the
identity to coherence in this conjecture fails for the coherent ring $V$ of \cref{thm:E}(ii).
Jøndrup and Small state that the power series ring in one variable over a valuation ring not of
rank one is incoherent \cite[Theorem~1, p.~21]{JondrupSmall1974}, for a valuation domain that is
not a field, and Anderson and Watkins and Jones state this for valuation domains of rank one whose
value group is a proper dense subgroup of $\R$ \cite[p.~187]{AndersonWatkins1987},
\cite[Theorem~3.1, p.~8]{Jones2025}.

\paragraph{The proofs.}
Over a principal ideal domain one denominator serves all integral outputs, since the input constant
of an injective matrix over $\SB KX$ is a fixed linear function of finitely many output coefficients
(\cref{lem:finite-observation}). For valuations, lifts are controlled by the threshold sets
$T_j\subseteq\Gamma$ of \cref{lem:leading}: an empty intersection of the constant cosets over some
$T_j$ is handled in the residue field of a coarsening of $v$ (\cref{sec:residue}), and the remaining
lifts are ordered by inclusion of the translation monoids $\{\gamma:T_j+\gamma\subseteq T_j\}$
(\cref{sec:order}). For \cref{thm:F} and \cref{cor:explicit-witness}, one block construction
(\cref{prop:block}) turns an interpolation problem with a single common denominator into a zero
product $TZ=0$ whose flat factorizations would solve the problem.

\paragraph{Formal verification.}
Every numbered statement is proved in Lean~4 with Mathlib. Batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0176}{\texttt{B0176}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, contains \cref{thm:A} as the result
\texttt{R0450}; \cref{thm:D}, items (ii) and (iii) of \cref{thm:C}, the equivalences of $P$ with
$\Dim(\SB VX,2)$, $\Sylv(\SB VX)$ and $\Pres(v,X)$ and the failure of $\W2$ without $P$ in
\cref{thm:B}(i), the last equivalence of \cref{thm:B}(ii), and witnesses of sizes
$(r+1)\times(2r+1)$ and $(2r+1)\times(2r+1)$ with $r\in\{1,2\}$ in place of those of
\cref{thm:C}(i) as \texttt{R0451}; and \cref{thm:E} without the existence of the ultrafilters and
the statements on flat resolutions as \texttt{R0452}. Batch
\href{https://github.com/clareLab/math/tree/\revB/batches/B0212}{\texttt{B0212}} (commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}) of the same
repository contains items (i) to (iv) of \cref{thm:F} as the result \texttt{R0578}, the
equivalence of $\Fr2$ with $P$ and the field of \cref{prop:separation} as \texttt{R0579}, the row
witnesses from which the matrix tests of \cref{thm:B}(i), \cref{thm:C}(i), \cref{prop:obstruction}
and \cref{cor:explicit-witness} are derived as \texttt{R0580} and in its proof, and the
first sentence of \cref{lem:homological}(c) and the flat-dimension statements of \cref{thm:E}(ii) as the theorems
\texttt{matrix\_weakDimension} and \texttt{hahn\_flatDimension}. \Cref{thm:B}, \cref{thm:C}(i) and
\cref{thm:E}(ii) combine results of both batches with statements proved in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0063/lean-bezout}{\texttt{papers/P0063/lean-bezout}},
on \texttt{B0212}. This project and the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0063/lean}{\texttt{papers/P0063/lean}}, on
\texttt{B0176}, of \cite{li2026math} restate the results of the batches and prove from them, with
further declarations of the batches and of Mathlib, these combinations, \cref{thm:F}(v), parts (a)
and (b) and the last sentence of (c) of \cref{lem:homological}, \cref{prop:completion}, the bound $l\le b$ of
\cref{prop:kernel-basis}(a), the assertion of \cref{lem:discrete}(b) that $V$ is not a field, the
degree bounds of \cref{cor:explicit-witness}, the combined statements \eqref{prop:supports} and
\cref{prop:lex}, and the consequences stated in the running text; \cref{app:lean} lists the
declarations of every numbered theorem, proposition, lemma, corollary, definition and remark.

%% file: sections/defs.tex
Rings are associative and unital, ring maps preserve $1$, $\N$ contains $0$,
$\nset a=\{0,\dots,a-1\}$, and a set is countable if it is finite or countably infinite.

\subsection{Matrices}\label{sec:matrices}

For a ring $S$ and $a,b\in\N$, $\Mat Sab$ is the set of matrices with rows indexed by $\nset a$ and
columns indexed by $\nset b$; every size, including the width of a product, may be $0$. For
a map $\varphi\colon S\to T$ and $A\in\Mat Sab$ we write $\mapc A\varphi\in\Mat Tab$ for the matrix
with entries $\varphi(A_{ij})$. The left notions below are the right notions in the opposite ring
$\op S$.

\begin{definition}\label{def:rank}
Let $S$ be a ring, $a,b\in\N$ and $A\in\Mat Sab$. The \emph{inner rank} of $A$ is
\[
\irk SA=\min\{l\in\N:\ A=UD\text{ for some }U\in\Mat Sal,\ D\in\Mat Slb\}.
\]
The ring $S$ is a \emph{Sylvester domain}, written $\Sylv(S)$, if $0\ne1$ in $S$ and
$\irk SP+\irk SQ\le q$ for all $p,q,s\in\N$, $P\in\Mat Spq$ and $Q\in\Mat Sqs$ with $PQ=0$.

\label{def:flat}In the two conditions below, $m,n\in\N$, $Z\in\Mat Sbm$ and $R\in\Mat Smn$ are
arbitrary, and the conclusion asks for some $l\in\N$, $U\in\Mat Sbl$ and $D\in\Mat Slm$:
\begin{align*}
\FlatCol(A)&:\quad AZR=0\ \Longrightarrow\ \exists\,l,U,D:\ AZ=AUD,\ DR=0,\\
\FlatKer(A)&:\quad AZ=0\text{ and }ZR=0\ \Longrightarrow\ \exists\,l,U,D:\ AU=0,\ Z=UD,\ DR=0.
\end{align*}
The ring $S$ satisfies $\W0$ if for all $a,b$ and every $A\in\Mat Sab$ there is $D\in\Mat Sba$ with
$ADA=A$; it satisfies $\W1$ if $\FlatCol(A)$ holds for all $a,b$ and every $A\in\Mat Sab$, and $\W2$ if
$\FlatKer(A)$ holds for all of them. Write $\Dim(S,0)$, $\Dim(S,1)$ and $\Dim(S,2)$ for $\W0$, for
$\W1$ and not $\W0$, and for $\W2$ and not $\W1$, respectively. We use this notation only for these
three indices. These predicates express the corresponding values of \emph{weak global dimension}.

\label{def:coherent}For $U\in\Mat Sbl$ write $\Spans(A,U)$ if $AU=0$ and for every column
$y\in\Mat Sb1$ with $Ay=0$ there is a column $d\in\Mat Sl1$ with $y=Ud$. The ring $S$ is
\emph{right coherent}, written $\RCoh(S)$, if for all $a,b$ and every $A\in\Mat Sab$ there are
$l\in\N$ and $U\in\Mat Sbl$ with $\Spans(A,U)$. The ring $S$ has \emph{finite free right kernels},
written $\FFK(S)$, if moreover $U$ can always be chosen so that $Ud=0$ implies $d=0$ for every column
$d\in\Mat Sl1$. The ring $S$ is \emph{left coherent} if $\RCoh(\op S)$, and has \emph{finite free left
kernels} if $\FFK(\op S)$.
\end{definition}

Let $S$ be a commutative ring and $k,n\in\N$. An $S$-module $M$ has a \emph{flat resolution of
length} $0$ if $M$ is flat, and a flat resolution of length $k+1$ if there is an exact sequence
$0\to Q\to E\to M\to0$ of $S$-modules with $E$ flat such that $Q$ has a flat resolution of length
$k$. The module $M$ has \emph{flat dimension at most $n$}, written $\operatorname{fd}_SM\le n$, if it
has a flat resolution of some length $k\le n$; thus $\operatorname{fd}_SM\le0$ says that $M$ is
flat.

\begin{lemma}\label{lem:homological}
Let $S$ be a ring.
\begin{enumerate}[label=(\alph*)]
\item If $S$ is commutative, $a,b\in\N$ and $A\in\Mat Sab$, then $\FlatKer(A)$ holds if and only if
the kernel of $S^b\to S^a$, $y\mapsto Ay$, is a flat $S$-module, and $\FlatCol(A)$ holds if and
only if its image is a flat $S$-module.
\item $\RCoh(S)$ holds if and only if for every $b\in\N$ every finitely generated submodule of the
right $S$-module $S^b$ of columns is finitely presented.
\item If $S$ is commutative and $n\in\{0,1,2\}$, then $\W n$ holds for $S$ if and only if
$\operatorname{fd}_SM\le n$ for every $S$-module $M$. Consequently $\Dim(S,0)$ holds if and only if
every $S$-module is flat, and for $n\in\{1,2\}$, $\Dim(S,n)$ holds if and only if
$\operatorname{fd}_SM\le n$ for every $S$-module $M$ and $\operatorname{fd}_SM\le n-1$ fails for some
$S$-module $M$.
\end{enumerate}
\end{lemma}

\begin{proof}
By the equational criterion of flatness, a module $M$ over a commutative ring $S$ is flat if and only
if for all $l\in\N$, $f\in S^l$ and $x\colon S^l\to M$ with $x(f)=0$ there are $k\in\N$,
$h\colon S^l\to S^k$ and $y\colon S^k\to M$ with $x=yh$ and $h(f)=0$. For flat $M$ the same holds for
a map $f\colon S^n\to S^l$ with $xf=0$, the conclusion being $x=yh$ and $hf=0$. The single-relation
criterion implies this finite-system criterion by induction on the number of relations. Having
factored $x=yh$ with $h$ annihilating the first relations, apply the single-relation criterion to $y$
and the image under $h$ of the next relation. Composing the two factorizations preserves all previous
zero relations.

(a) For a submodule $M\subseteq S^p$, the maps $S^m\to M$ are the matrices $Z\in\Mat Spm$ with columns
in $M$, and a map $S^n\to S^m$ annihilated by $Z$ is a matrix $R\in\Mat Smn$ with $ZR=0$. So $M$ is flat
if and only if for all $m,n$, $Z\in\Mat Spm$ with columns in $M$ and $R\in\Mat Smn$ with $ZR=0$ there
are $k$, $W\in\Mat Spk$ with columns in $M$ and $D\in\Mat Skm$ with $Z=WD$ and $DR=0$; the case $n=1$
is the single-relation criterion. The columns of $Z$ lie in the kernel exactly when $AZ=0$, which
gives $\FlatKer(A)$ with $U=W$; the matrices with columns in the image are the $AZ$, and $W=AU$ gives
$\FlatCol(A)$. (b) The submodule generated by the columns of $A\in\Mat Sba$ is the image of
$S^a\to S^b$, $d\mapsto Ad$; it is finitely presented if and only if the kernel of this map is
finitely generated, that is, $\Spans(A,U)$ for some $U$. Here we use that the kernel of any surjection
from a finite free module onto a finitely presented module is finitely generated.

(c) Let $S$ be commutative. By the finite-system criterion, flat modules are closed under finite
products and under kernels of surjections between flat modules; hence, if
$0\to N\to P\xrightarrow pC\to0$ is exact with $P$ projective, then $\operatorname{fd}_SC\le n+1$
implies $\operatorname{fd}_SN\le n$: for a resolution $0\to L\xrightarrow jE\to C\to0$ and a lift
$g\colon P\to E$ of $p$, the sequence $0\to N\to P\times L\to E\to0$, $(s,l)\mapsto g(s)-j(l)$, is
exact. A map from a finitely generated module to the free module $S^{(I)}$ of finitely supported
families factors through finitely many coordinates, so by (a) $\W1$ makes every submodule of
$S^{(I)}$ flat and $\W2$ the kernel of every map $S^{(J)}\to S^{(I)}$; $\W0$ makes every module flat,
as $fDf=f$ gives $x=x(1_l-fD)$ with $(1_l-fD)f=0$, and conversely the finite-system criterion for
the cokernel of $A\in\Mat Sab$ gives $D$ with $ADA=A$. Applied to the surjection $S^{(M)}\to M$ and
its kernel, this gives $\operatorname{fd}_SM\le n$ for every $M$ under $\W n$; conversely, the
dimension shift along $0\to\operatorname{im}A\to S^a\to\operatorname{coker}A\to0$ and
$0\to\ker A\to S^b\to\operatorname{im}A\to0$ makes $\operatorname{im}A$ flat if every module has flat
dimension at most one and $\ker A$ flat if every module has flat dimension at most two, and (a) gives
$\FlatCol(A)$ and $\FlatKer(A)$. Substituting these equivalences into \cref{def:flat} gives the
assertions on $\Dim(S,n)$.
\end{proof}

\subsection{Series}\label{sec:series}

For a set $X$, $\words X$ is the set of words (finite lists) in $X$, $\ew$ is the empty word,
$\abs w$ is the length of $w$ and $uv$ is concatenation. For $x\in X$ and $n\in\N$, $x^n$ is the
word $x\cdots x$ of length $n$.

\begin{definition}\label{def:series}
Let $B$ be a ring and $X$ a set. The ring $\SB BX$ of \emph{free power series} over $B$ in $X$
consists of all maps $f\colon\words X\to B$, $w\mapsto f_w$, with pointwise addition, unit
$1_w=\ind{w=\ew}$ and the \emph{cut product}
\[
(fg)_w=\sum_{i=0}^{\abs w}f_{w_{<i}}\,g_{w_{\ge i}},
\]
where $w_{<i}$ is the prefix of length $i$ of $w$ and $w_{\ge i}$ the remaining suffix; equivalently
$(fg)_w=\sum_{uv=w}f_ug_v$. We call $f_\ew$ the \emph{constant} of $f$; $b\in B$ also denotes the
series with constant $b$ and all other coefficients $0$, and a letter $x\in X$ also denotes the
series with coefficient $1$ at the one-letter word $x$ and $0$ at all other words. The subring
$\DB BX$ consists of
the $f$ for which $\{w:\abs w=n,\ f_w\ne0\}$ is finite for every $n\in\N$; we write
$i\colon\DB BX\to\SB BX$ for the inclusion. For a map $\varphi\colon B\to C$, a series $f$ over $B$
is sent to the series $\mapc f\varphi$ with coefficients $\varphi(f_w)$; if $\varphi$ is a ring map
this sends $\DB BX$ to $\DB CX$. For a finite subset $J\subseteq X$ the \emph{restriction}
$\restr fJ\in\SB BJ$ has $(\restr fJ)_w=f_w$ for $w\in\words J$. For $x\in X$ and a power series
$p=\sum_np_nz^n\in\ps Bz$, the series $\ofps x(p)\in\SB BX$ has coefficient $p_n$ at $x^n$ for
every $n$ and $0$ at all other words, and $\tolt x(f)=\sum_nf_{x^n}z^n\in\ps Bz$. We apply all these
maps entrywise to matrices over their respective source rings: for $A$ over $\SB BX$ we write
$\mapc A\varphi$, $\restr AJ$ and $\tolt x(A)$, the last being the image of $A$ over $\ps Bz$, and
for $A$ over $\ps Bz$ and $x\in X$ we write $A_x=\ofps x(A)$. For a commutative domain $B$ with
fraction field $K$ and a matrix $A$ over $\SB BX$, $A_K$ is the matrix over $\SB KX$ obtained by
applying $B\to K$ to every coefficient; for $A$ over $\DB BX$, $A_K$ is formed after the inclusion
$\DB BX\subseteq\SB BX$.
\end{definition}

\subsection{Valuations}\label{sec:valuations}

Throughout, $\Gamma$ is a totally ordered abelian group, written additively, and
$\Gamma\cup\{\infty\}$ is ordered with $\infty$ as its largest element.

\begin{definition}\label{def:valuation}
An \emph{additive valuation} of a field $K$ is a map $v\colon K\to\Gamma\cup\{\infty\}$ with
$v(0)=\infty$, $v(1)=0$, $v(xy)=v(x)+v(y)$ and $v(x+y)\ge\min(v(x),v(y))$ for all $x,y\in K$. Its
\emph{valuation ring} is the subring $V=\{x\in K:v(x)\ge0\}$. For $c\in K$ and $\rho\in\Gamma$ the
\emph{ball} is $\ball c\rho=\{x\in K:v(x-c)\ge\rho\}$; we call $\rho$ its \emph{threshold}. For a set
$J$, $\Ip J$ is the statement that for all maps $\alpha,\beta\colon J\to\Gamma$ with
$\alpha_i\le\beta_j$ for all $i,j\in J$ there is $\gamma\in\Gamma$ with $\alpha_i\le\gamma\le\beta_j$
for all $i,j\in J$. For a set $X$ we write $\IX=\Ip{\N\sqcup X}$.
\end{definition}

We say that $v$ is \emph{onto} $\Gamma$ if for every $\gamma\in\Gamma$ there is $x\in K$ with
$v(x)=\gamma$. A subset $D\subseteq\Gamma$ is \emph{convex} if $a\le x\le b$ and $a,b\in D$ imply
$x\in D$.

\begin{definition}\label{def:balls}
Let $v$ be an additive valuation of $K$. A set $T\subseteq K\times\Gamma$ is a \emph{chain of balls}
if for any two distinct $(c,\rho),(c',\rho')\in T$ one of $\ball c\rho$, $\ball{c'}{\rho'}$ contains
the other. We write:
\begin{enumerate}[label=(\alph*)]
\item $\Hv v$ if every chain of balls $T$ whose thresholds $\{\rho:(c,\rho)\in T\}$ are bounded
above in $\Gamma$ has a point $x\in K$ with $x\in\ball c\rho$ for all $(c,\rho)\in T$; $T=\varnothing$
is allowed;
\item $\SphC(v)$, and call $v$ \emph{spherically complete}, if the same holds for every chain of
balls;
\item $\Nv v$ if for all $c\colon\N\to K$ and $\rho\colon\N\to\Gamma$ such that
$\ball{c_m}{\rho_m}\subseteq\ball{c_n}{\rho_n}$ whenever $n\le m$, $\{\rho_n\}$ is bounded above and
$\bigcap_n\ball{c_n}{\rho_n}=\varnothing$, there are a convex subgroup $D\le\Gamma$, $\eta\in\Gamma$
and $N\in\N$ with
\[
\rho_n-\eta\in D\ \text{ for all }n\ge N,\qquad
\text{for every }d\in D\text{ some }n\ge N\text{ has }\eta+d\le\rho_n.
\]
\end{enumerate}
\end{definition}

\begin{definition}\label{def:fgi}
Let $v$ be an additive valuation of $K$ with valuation ring $V$, let $r\in\N$ and let $I$ be a
set. The statement $\Fr r(I)$ holds if for all families of rows $\ell_i\in K^r$ and columns
$u_j\in K^r$ indexed by $i,j\in I$ such that
\begin{enumerate}[label=(\roman*)]
\item every $u_{jk}$ lies in $V$,
\item some $a\in V$ with $a\ne0$ has $a\ell_{ik}\in V$ for all $i$ and $k$, and
\item $\ell_iu_j=\sum_k\ell_{ik}u_{jk}\in V$ for all $i$ and $j$,
\end{enumerate}
there are $m\in\N$ and columns $C_0,\dots,C_{m-1}\in V^r$ with $\ell_iC_l\in V$ for all $i$ and
$l$, and for each $j$ some $d\in V^m$ with $u_{jk}=\sum_lC_{lk}d_l$ for every $k$. We write
$\Fr r=\Fr r(\N)$.
\end{definition}

The following three remarks concern sequences, that is $\Fr r=\Fr r(\N)$. For $r\le s$, $\Fr s$ implies $\Fr r$, since rows and columns padded by zeros satisfy (i) to (iii) in
$K^s$ and the first $r$ coordinates of the resulting columns serve in $K^r$. If $\Fr r$ holds, the
columns in its conclusion can be chosen with $m\le r$: a basis of the $V$-span of $C_0,\dots,C_{m-1}$,
taken as in the proof of \cref{thm:D}, consists of $V$-combinations of them, so it keeps
$\ell_iC_l\in V$, and it is linearly independent over $V$, hence has at most $r$ members. Conversely, if every coordinate vector
of $K^r$ is among the $u_j$, then every family of $m$ columns in $V^r$ whose $V$-span contains all
$u_j$ has $m\ge r$.

For an additive valuation $v$ of $K$ with valuation ring $V$ and a set $X$ we write $\Pres(v,X)$ if
$\irk{\SB VX}A=\irk{\SB KX}{A_K}$ for all $m,n\in\N$ and every $A\in\Mat{\SB VX}mn$.

\subsection{Standard facts}\label{sec:facts}

Let $B$ be a ring, $X$ a set, $\varphi\colon B\to C$ a ring map, $J\subseteq X$ finite and $x\in X$.
(a) $\SB BX$ is a ring and $\DB BX$ a subring; $f\mapsto\mapc f\varphi$, $f\mapsto\restr fJ$,
$f\mapsto f_\ew$, $\ofps x$ and $\tolt x$ are ring maps, with $\tolt x\circ\ofps x=\mathrm{id}$ and
$\mapc{\ofps x(p)}\varphi=\ofps x(\mapc p\varphi)$. (b) If $B$ is commutative, reversal of words,
$(\rvs f)_w=f_{\bar w}$ with $\bar w$ the reversed word, is a ring isomorphism $\SB BX\to\op{\SB BX}$
restricting to $\DB BX\to\op{\DB BX}$, and $f\mapsto\sum_nf_{\ast^n}z^n$ is a ring isomorphism
$\SB B{\{\ast\}}\to\ps Bz$. Both follow from the cut formula, since the cuts of $x^n$ are the words
$x^ix^{n-i}$. (c) For a ring $S$ and $A\in\Mat Sab$, some factorization $A=UD$ has width $\irk SA$;
$\irk SA\le\min(a,b)$, by $A=1_aA=A1_b$; $\irk SA\le l$ for every factorization through width $l$,
and $r\le\irk SA$ if $r\le l$ for all of them; a product through width $0$ is $0$; and $\irk SA\ge1$
if $A\ne0$. (d) For a ring map $f\colon S\to T$, $\irk T{\mapc Af}\le\irk SA$, with equality if some
ring map $g\colon T\to S$ has $g\circ f=\mathrm{id}_S$. (e) A ring isomorphism $S\to T$ transports
right coherence in both directions, and $\FFK$, $\W2$ and $\Dim(\cdot,n)$ for $n\in\{0,1,2\}$ from $S$
to $T$. Items (c) to (e) follow from the definitions, using the inverse isomorphism in (e). (f) If $X$ is
finite, then $\DB BX=\SB BX$, so that the inclusion $i\colon\DB BX\to\SB BX$ is a ring isomorphism:
the words of length $n$ are the images of the finitely many maps $\nset n\to X$ under list formation.

\begin{proposition}\label{prop:completion}
Let $B$ be a commutative ring and $X$ a set. Let $\FA BX$ be the free $B$-algebra on $X$, whose
elements are the finite sums $\sum_wc_ww$ with $c_w\in B$, let $\augid$ be the kernel of the
augmentation $\FA BX\to B$, $\sum_wc_ww\mapsto c_\ew$, which is both the left ideal and the
two-sided ideal of $\FA BX$ generated by $X$, and let $\Compl BX$ be the ring of sequences
$(p_n)_{n\in\N}$ with $p_n\in\FA BX/\augid^n$ such that $p_{n+1}$ maps to $p_n$ under the quotient map
$\FA BX/\augid^{n+1}\to\FA BX/\augid^n$, with coordinatewise operations. For $f\in\DB BX$ and
$n\in\N$ put $\tau_n(f)=\sum_{\abs w<n}f_ww\in\FA BX$. Then $f\mapsto(\tau_n(f)+\augid^n)_{n\in\N}$
is a ring isomorphism $\DB BX\to\Compl BX$.
\end{proposition}

\begin{proof}
The ideal $\augid$ is the $B$-span of the nonempty words; it contains $X$, and a nonempty word is its
prefix times its last letter, so the left ideal generated by $X$ contains $\augid$. For every $n$,
$\augid^n$ is the $B$-span of the words of length at least $n$ (for $n=0$ both are $\FA BX$): by induction on $n$ and the cut
formula, a product of $n$ elements of $\augid$ has coefficient $0$ at every word of length less than
$n$, and for $n\ge1$ a word of length at least $n$ is the product of its first $n-1$ letters and its remaining
nonempty suffix. So the words of length less than $n$ give a $B$-basis of $\FA BX/\augid^n$, which
is zero for $n=0$, and $\tau_{n+1}(f)-\tau_n(f)\in\augid^n$. For an infinite alphabet the hypothesis
$f\in\DB BX$ enters twice: it makes each $\tau_n(f)$ a finite sum, and it holds for the series built
from a compatible sequence below; for finite $X$ both are automatic by \cref{sec:facts}(f). For
$\abs w<n$ the coefficient of $\tau_n(f)\tau_n(g)$ at $w$ is $\sum_{uv=w}f_ug_v=(fg)_w$ by the cut
formula, so the map is a ring map, and it is injective since $f_w$ is the coefficient of
$\tau_{\abs w+1}(f)$ at $w$. Conversely, for compatible $(p_n)$ let $f_w$ be the coefficient at $w$ of
the representative of $p_{\abs w+1}$ in the span of the words of length at most $\abs w$; by
compatibility the representative of $p_n$ has coefficient $f_w$ at every $w$ with $\abs w<n$, so
$f\in\DB BX$ and $\tau_n(f)+\augid^n=p_n$.
\end{proof}

%% file: sections/pid.tex
For $x\in X$ and $f\in\SB BX$ let $(\rqt xf)_w=f_{wx}$. For a matrix $U$ over $\SB BX$, $U_w$ is
the matrix over $B$ of the coefficients at $w$ of its entries, and $\rqt xU$ is taken
entrywise; columns over $B$ are read as constant columns. A matrix $U\in\Mat{\SB BX}mr$
\emph{detects constants on} a finite set $F\subseteq\words X$ if every $f\in\SB BX^r$ with
$(Uf)_w=0$ for all $w\in F$ has $f_\ew=0$.

\needspace{11\baselineskip}
\begin{lemma}\label{lem:generation}
Let $B$ be a ring, $X$ a set and $U\in\Mat{\SB BX}bl$.
\begin{enumerate}[label=(\alph*)]
\item For $x\in X$ and $y\in\SB BX^l$, $\rqt x(Uy)=U\,\rqt xy+(\rqt xU)\,y_\ew$.
\item Let $Q\subseteq B^l$ and let $M\subseteq\SB BX^b$ be such that for every $y\in M$ some
$d\in Q$ has $y_\ew=U_\ew d$ and $\rqt x(y-Ud)\in M$ for every $x\in X$. Then every $y\in M$ is
$Uf$ for some $f\in\SB BX^l$ with $f_v\in Q$ for every word $v$.
\item If $U_\ew d=0$ implies $d=0$ for $d\in B^l$, then $Uf=0$ implies $f=0$ for $f\in\SB BX^l$.
\item If every $c\in B^b$ is $U_\ew d$ for some $d\in B^l$, then every $y\in\SB BX^b$ is $Uf$ for
some $f\in\SB BX^l$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In $(fg)_{wx}$ the cut after $wx$ gives $(\rqt xf)_wg_\ew$ and the other cuts give
$(f\,\rqt xg)_w$. (b) Choose $d(z)\in Q$ for each $z\in M$, put $z_\ew=y$,
$z_{xv}=\rqt x(z_v-Ud(z_v))$ and $f_v=d(z_v)\in Q$. Since $d(z_v)$ is
constant, induction on $v$ gives
$(z_v)_w=y_{wv}-\sum_{v=pt,\ p\ne\ew}U_{wp}f_t$; at $w=\ew$, where $(z_v)_\ew=U_\ew f_v$, this
reads $y_v=(Uf)_v$. (c) If $f_t=0$ for $\abs t<\abs v$, then $0=(Uf)_v=U_\ew f_v$, so $f_v=0$.
(d) Take $M=\SB BX^b$ and $Q=B^l$ in (b).
\end{proof}

\begin{proposition}\label{prop:kernel-basis}
\begin{enumerate}[label=(\alph*)]
\item Let $B$ be a commutative domain in which every ideal is principal, $X$ a set and
$A\in\Mat{\SB BX}ab$. There are $l\le b$ and $U\in\Mat{\SB BX}bl$ with $AU=0$ such that every
$y$ with $Ay=0$ is $Uf$ for some $f$, and $U_\ew d=0$ implies $d=0$ for $d\in B^l$. Consequently
$\FFK(\SB BX)$ and $\FFK(\op{\SB BX})$.
\item For every ring $S$, $\FFK(S)$ implies $\W2$ for $S$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The constants of the solutions of $Ay=0$ form a submodule of $B^b$, free since $B$ is principal; lift a basis to solutions,
the columns of $U$, so that $U_\ew$ is injective and $l\le b$. If $Ay=0$ and $d$ gives the coordinates of $y_\ew$, then $y-Ud$ is a solution
with zero constant, so its right quotients are solutions by \cref{lem:generation}(a). Apply
\cref{lem:generation}(b) with $Q=B^l$, (c), and reversal, \cref{sec:facts}(b), (e). (b) If $AZ=0=ZR$, then
$Z=UD$ with $U$ generating and free, and $U(DR)=0$ gives $DR=0$.
\end{proof}

The bound $l\le b$ in (a) is attained for $A=0$: over every ring $S$, $\Spans(0,1_b)$ holds for
$0\in\Mat Sab$, and if $\psi\colon S\to L$ is a ring map to a field and $W\in\Mat Sbl$ has
$\Spans(0,W)$, then $b\le l$, as the unit columns give $WD=1_b$ and $\mapc W\psi\colon L^l\to L^b$ is
surjective. This applies to $\SB BX$ and $\DB BX$
for every commutative domain $B$ (constant term, then fraction field) and to $\SB VX$ for the
valuation ring $V$ of every additive valuation of a field $K$ (constant term, then $V\subseteq K$),
where the bound $s\le b$ of \cref{sec:real} is attained too.

\begin{lemma}\label{lem:field-complement}
Let $K$ be a field and $X$ a set.
\begin{enumerate}[label=(\alph*)]
\item For $A\in\Mat{\SB KX}ab$ there are $l+k=b$, $U\in\Mat{\SB KX}bl$, $W\in\Mat{\SB KX}bk$ and
$Y\in\Mat{\SB KX}kb$ with $AU=0$, every $y$ with $Ay=0$ of the form $Uf$, $AWg=0$ only for $g=0$,
and $A=AWY$.
\item $\Sylv(\SB KX)$, and $\SB KX$ satisfies $\W1$.
\item If $U\in\Mat{\SB KX}mr$, $V\in\Mat{\SB KX}rn$ and $r\le\irk{\SB KX}{UV}$, then $Uu=0$
implies $u=0$ for $u\in\SB KX^r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Complete the independent columns of $U_\ew$, for $U$ from \cref{prop:kernel-basis}(a), by
$k=b-l$ constant columns forming $W$. As $[U,W]_\ew$ is bijective, $[U,W]$ is injective and has a
right inverse, \cref{lem:generation}(c), (d). Choose a right inverse $H$ of $[U,W]$, and let $Y$
consist of the last $k$ rows of $H$. Then $A=A[U,W]H=AWY$. If $AWg=0$, then $Wg=Uh$ for some $h$,
hence $g=0$. (b) The constants of $0$ and $1$ differ. If $PQ=0$, (a) for $P$ gives
$Q=UQ'$ and $P=(PW)Y$, so the two ranks add to at most $l+k$. If $AZR=0$, then $AZ=AW(YZ)$ and
$YZR=0$. (c) By (a) for $U$, $UV=UW(YV)$ forces $k=r$, so $l=0$ and
the kernel of $U$ is zero.
\end{proof}

\begin{lemma}[Finite recovery of input constants]\label{lem:finite-observation}
Let $K$ be a field.
\begin{enumerate}[label=(\alph*)]
\item Let $I$, $E$ be sets, $\varphi_e\colon I\to K$ finitely supported and $\beta_e\in K$ for
$e\in E$, and put $\varphi_e(x)=\sum_i\varphi_e(i)x_i$ for $x\colon I\to K$. If for every finite
$s\subseteq E$ some $x$ has $\varphi_e(x)=\beta_e$ for all $e\in s$, then some $x$ has
$\varphi_e(x)=\beta_e$ for all $e\in E$.
\item Let $X$ be a set and $U\in\Mat{\SB KX}br$ with $Uu=0$ only for $u=0$. There are a finite
$F\subseteq\words X$ and a $K$-linear $g\colon K^{F\times\nset b}\to K^r$ with
$u_\ew=g\Bigl(\bigl(((Uu)_w)_i\bigr)_{(w,i)\in F\times\nset b}\Bigr)$ for every $u\in\SB KX^r$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $\Psi\colon M\to M_1$ and $\psi\colon M\to M_2$ are linear maps of vector spaces with
$\ker\Psi\subseteq\ker\psi$, then $\psi=g\Psi$ for a linear $g$: $\psi$ induces a map on
$\Psi(M)\cong M/\ker\Psi$, which extends to $M_1$.

(a) For finitely supported $c\colon E\to K$ let $\Psi(c)=\sum_ec_e\varphi_e$ and
$\psi(c)=\sum_ec_e\beta_e$. If $\Psi(c)=0$, a solution $x$ of the equations indexed by the support
of $c$ gives $\psi(c)=\Psi(c)(x)=0$. So $\psi=g\Psi$, and $x_i=g(\delta_i)$ has
$\varphi_e(x)=g(\varphi_e)=\psi(\delta_e)=\beta_e$.

(b) By the cut formula each $((Uu)_w)_i$ is a finitely supported linear form in the coefficients
of $u$. Let $E(F)\subseteq K^r$ be the space of the constants of the $u$ with $(Uu)_w=0$ for
$w\in F$. It decreases as $F$ grows, so for $F_0$ with $\dim E(F_0)$ least, $E(F)=E(F_0)$ for all
finite $F\supseteq F_0$. If $0\ne c\in E(F_0)$, the system $Uu=0$, $u_\ew=c$ is finitely solvable,
since a finite part involves the words of a finite $s$ and $c\in E(F_0\cup s)$; by (a) it is
solvable, against injectivity. So $E(F_0)=0$: $u\mapsto u_\ew$ vanishes on the kernel of
$u\mapsto((Uu)_w)_{w\in F_0}$ and factors through it.
\end{proof}

For a field $K$ and a word $w\in\words X$, the $1\times1$ matrix $(w)$ over $\SB KX$ has inner rank
$1$, being nonzero, and its restriction to every finite $J\subseteq X$ missing a letter of $w$ is zero,
of inner rank $0$. For $x\in X$ and $N\in\N$, whenever $F$ and $g$ are as in
\cref{lem:finite-observation}(b) for the $1\times1$ matrix $(x^N)$, the set $F$ contains the word
$x^N$: otherwise $u=1$ would give $((x^N)u)_w=0$ for all $w\in F$ and $u_\ew=1$.

\paragraph{Proof of \cref{thm:A} over the coefficient ring.}
Let $B$ be a commutative domain in which every ideal is principal, $\varphi\colon B\to K$ its
fraction field and $T$ one of $\SB BX$, $\DB BX$.

\paragraph{Step 1: integral descent.} For injective $U\in\Mat{\SB KX}mr$, a common denominator
$0\ne t\in B$ of the entries of the values of $g$ on unit vectors in \cref{lem:finite-observation}(b) satisfies
\[
y\in\SB BX^m,\ \ \mapc y\varphi=Uu\ \Longrightarrow\ \varphi(t)\,u_\ew\in\varphi(B)^r .
\]
Let $A\in\Mat{\SB BX}mn$ and $\mapc A\varphi=UV$ of width $r=\irk{\SB KX}{\mapc A\varphi}$,
\cref{sec:facts}(c); $U$ is injective by \cref{lem:field-complement}(c). The preimages
$\beta\in B^r$ of the vectors $\varphi(t)u_\ew$ for all such pairs $(y,u)$ form a submodule of $B^r$,
free since $B$ is principal; lift a basis of $l\le r$ elements to pairs $(y^j,u^j)$, the columns
$y^j$ forming $U'$. For a pair $(y,u)$ whose $\beta$ has coordinates $c\in B^l$, $u'=u-\sum_ju^jc_j$
has $\varphi(t)u'_\ew=0$, so $u'_\ew=0$, $(y-U'c)_\ew=0$ as $\varphi$ is injective, and $\mapc{(\rqt x(y-U'c))}\varphi=U\,\rqt xu'$ by
\cref{lem:generation}(a); by \cref{lem:generation}(b) with $Q=B^l$ every column of $A$ is a
combination of the $y^j$, so $\irk{\SB BX}A\le r$. With \cref{sec:facts}(d),
$\irk{\SB BX}A=\irk{\SB KX}{\mapc A\varphi}$, and $\Sylv(\SB BX)$ follows from
\cref{lem:field-complement}(b). For $A$ over $\DB BX$ the same construction with the pairs $(y,u)$
with $y\in\DB BX^m$ gives, as $\DB BX$ is closed under right quotients, a factorization
$\mapc Ai=U'V'$ of width at most $r$ with $U'$ over $\DB BX$.

\paragraph{Step 2: the degreewise ring.} Let $U$ over $\DB BX$ detect constants on a finite $F$ and
let $Uf$ be over $\DB BX$; then $f$ is over $\DB BX$. Suppose inductively that the
homogeneous parts of $f$ of degrees less than $n$ have finite support, and subtract their sum from
$f$. The new output is still degreewise finite, since $U$ and the subtracted sum are over $\DB BX$. For a word $w$ of
length $n$, define $g_t=f_{tw}$. The cut formula gives $(Ug)_z=(Uf)_{zw}$, because the omitted cuts
have input suffix of length less than $n$. Hence, as $g_\ew=f_w$ and $U$ detects constants on $F$,
$f_w\ne0$ implies $(Uf)_{zw}\ne0$ for some $z\in F$. For each fixed $z$ there are finitely many
such $w$, and $F$ is finite. Detection
descends along the injective map $\varphi$, holds on $\{\ew\}$ if $U_\ew$ is injective, and holds on
some finite set for every injective $U$ over $\SB KX$ by \cref{lem:finite-observation}(b).

For $A$ over $\DB BX$ and $\mapc Ai=UV$ as at the end of Step 1, the width is at most
$\irk{\SB BX}{\mapc Ai}=\irk{\SB KX}{\mapc U\varphi\mapc V\varphi}$, so $\mapc U\varphi$ is injective
(\cref{lem:field-complement}(c)), $U$ detects constants, $V$ is over $\DB BX$ and, with
\cref{sec:facts}(d), $\irk{\DB BX}A=\irk{\SB BX}{\mapc Ai}$. This equality over $B$ and over $K$
gives $\irk{\DB BX}A=\irk{\DB KX}{\mapc A\varphi}=\irk{\SB KX}{\mapc{(\mapc Ai)}\varphi}$ and
$\Sylv(\DB BX)$. The proof of \cref{prop:kernel-basis}(a) over $\DB BX$ gives a generating $U$ over $\DB BX$ with
$U_\ew$ injective; detection on $\{\ew\}$ puts the coefficients in $\DB BX$, so $\FFK(\DB BX)$, and
$\FFK(\op{\DB BX})$ by reversal.
Forgetting independence, both rings and their opposites are right coherent.

\paragraph{Step 3: weak global dimension.} If $X=\varnothing$, then $\DB BX=\SB BX\cong B$ by
$f\mapsto f_\ew$, \cref{sec:facts}(e); a field satisfies $\W0$, $B$ satisfies $\W1$ (a basis $E=AU$ of
the column space gives $A=EG$ and the pair $U$, $GZ$), and a nonzero nonunit $a$ refutes
$ada=a$. If $x\in X$, $\W0$ fails, as the coefficient at $x$ of $xDx$ vanishes. If $B$ is a field,
$\W1$ holds for $\SB BX$ by \cref{lem:field-complement}(b), and for $\DB BX$: a kernel basis $U$ as
above and a constant $H$ with $HU_\ew=1$ give, by \cref{lem:generation}(d) and Step 2, $N$ over
$\DB BX$ with $HUN=H$, hence $NU=1$ by \cref{lem:generation}(c), and $1$, $(1-UN)Z$ solve the column
test, since $ZR=UG$ for some $G$ over $\DB BX$. If $B$ is not a field, $\W2$ follows from
\cref{prop:kernel-basis}(b). Against $\W1$ let $a$ be a nonzero nonunit, $A=[a,x]$, $Z=1$,
$R=[x,-a]^{\top}$, and suppose $A=AUD$ and $DR=0$; let $u_k$ be the first row of $U$ and $p_k,q_k$
the $k$-th row of $D$. At the word $x$, $p_kx=q_ka$ gives $(p_k)_\ew=(q_k)_xa$, and the constant of
the first entry of $A=AUD$ is $a=a^2\sum_k(u_k)_\ew(q_k)_x\in a^2B$, so $a$ is a unit. This works in
both rings, and $\Dim(T,d)$ follows in all four cases.

%% file: sections/field.tex
Minimal factors of the restrictions of a matrix to different finite subalphabets, or of its images
over different fields, are compared through spaces of constant relations; this completes the proof of
\cref{thm:A}.

Let $K$ be a field, $X$ a set, $A\in\Mat{\SB KX}ab$ and $r\in\N$. A \emph{width-$r$ left factor} of
$A$ is a $P\in\Mat{\SB KX}ar$ with $A=PQ$ for some $Q$; a column $y$ is \emph{$r$-factored} by $A$ if
$y=Pf$ for such a $P$ and a column $f$. For $Y\in\Mat{\SB KX}al$, $E_r(A,Y)$ is the set of $d\in K^l$,
viewed as a column of constants, with $Yd=Pf$ for such a $P$ and a column $f$ with $f_\ew=0$.

\begin{lemma}\label{lem:relations}
Let $K$ be a field, $X$ a set and $r\in\N$.\label{lem:tails}
\begin{enumerate}[label=(\alph*)]
\item Let $A\in\Mat{\SB KX}ab$ and $Y\in\Mat{\SB KX}al$. Clauses (i) to (iii) assume
$\irk{\SB KX}A=r$.
\begin{enumerate}[label=(\roman*)]
\item Any two width-$r$ left factors $P,Q$ of $A$ have a common width-$r$ left factor $U$, that is,
$P=UM$ and $Q=UN$.
\item If finitely many columns are $r$-factored by $A$, one width-$r$ left factor of $A$ has all of
them in its column space.
\item $E_r(A,Y)$ is a subspace of $K^l$, and $E_r(A,Y)\ne0$ if $l>r$ and every column of $Y$ is
$r$-factored by $A$.
\item If $d\in E_r(A,Y)$, then $(Yd)_\ew=0$ and $\rqt x(Yd)$ is $r$-factored by $A$ for every $x\in X$.
\end{enumerate}
\item Let $a\in\N$ and let $M,T$ be sets of columns in $\Mat{\SB KX}a1$ such that $yc\in T$ for $y\in T$ and $c\in K$;
every $y\in T$ has $y_\ew=0$ and $\rqt xy\in M$ for all $x\in X$; and for every $l>r$ and
$y_1,\dots,y_l\in M$ some $0\ne c\in K^l$ has $\sum_jy_jc_j\in T$. Then there are $l\le r$ and
$U\in\Mat{\SB KX}al$ such that every $y\in M$ equals $Uf$ for some column $f$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) (i) If $A=PB=QD$, then $[P,Q]\,[B;-D]=0$. Factoring either matrix through its rank factors $A$
through the same width, so both ranks are at least $r$, hence equal to $r$ by the Sylvester property
of $\SB KX$ (\cref{lem:field-complement}(b)); a width-$r$ factorization of $[P,Q]$ gives $U$.
(ii) Induct with (i). (iii) Sums pass to a common factor by (i), and $(Yd)c=P(fc)$ for $c\in K$. If
$Y=PF$ by (ii), some $d\ne0$ has $F_\ew d=0$ since $l>r$, and $d\in E_r(A,Y)$. (iv) $(Pf)_\ew=P_\ew
f_\ew$, and $\rqt x(Pf)=P\,\rqt xf$ by \cref{lem:generation}(a), as $f_\ew=0$. (b) Take
$u_1,\dots,u_l\in M$ with $l$ largest (so $l\le r$, and $l=0$ is admissible) such that no nontrivial
combination lies in $T$. For $z\in M$ a nontrivial combination of $z,u_1,\dots,u_l$ in $T$ has
nonzero coefficient at $z$; normalizing it gives $z-Ud\in T$, so $z_\ew=U_\ew d$ and
$\rqt x(z-Ud)\in M$, and \cref{lem:generation}(b) applies with $Q=K^l$.
\end{proof}

\begin{proposition}\label{prop:finite-subalphabet}
Let $K$ be a field, $X$ a set and $P\in\Mat{\SB KX}ab$. Then
$\irk{\SB KJ}{\restr PJ}=\irk{\SB KX}P$ for some finite $J\subseteq X$.
\end{proposition}

\begin{proof}
For finite $J\subseteq J'$, keeping the words in $J$ is a ring map $\SB K{J'}\to\SB KJ$ compatible with
restriction from $X$; it carries width-$r$ left factors, $r$-factored columns and elements of $E_r$ to
the same objects on $J$, and by \cref{sec:facts}(d) the rank of $\restr PJ$ is at most that of
$\restr P{J'}$. These ranks are at most $b$ (\cref{sec:facts}(c)); let $J_0$ attain their maximum $r$.
Then $\restr PJ$ has rank $r$ for all $J\supseteq J_0$, and $r\le\irk{\SB KX}P$ by
\cref{sec:facts}(d). Let $M$ be the set of columns $y$ over $\SB KX$ with $\restr yJ$ $r$-factored by
$\restr PJ$ for every finite $J$, and $T$ the set of $y$ with $y_\ew=0$ and $\rqt xy\in M$ for all $x$.
The columns of $P$ lie in $M$ (they are $r$-factored by $\restr P{J_0\cup J}$; restrict to $J$), and
$T$ is closed under right multiplication by constants.

Let $Y$ have $l>r$ columns in $M$, and put $E_J=E_r(\restr PJ,\restr YJ)$ for $J\supseteq J_0$. These
are subspaces with $E_{J'}\subseteq E_J$ for $J\subseteq J'$. Choose $J_1\supseteq J_0$ with $\dim E_{J_1}$ least
and $0\ne d\in E_{J_1}$ (\cref{lem:relations}(a)(iii)). For finite $I$, $E_{J_1\cup I}=E_{J_1}$ by
dimension, so $d\in E_{J_1\cup I}$ and, restricting, $d\in E_r(\restr PI,\restr YI)$. Put $z=Yd$; then
$z_\ew=0$ by \cref{lem:relations}(a)(iv) on $J_0$. For $x\in X$ and finite $J$, \cref{lem:relations}(a)(iv) on
$J\cup\{x\}$ shows that the quotient by $x$ of $\restr z{J\cup\{x\}}$ is $r$-factored, and its
restriction to $J$ is $\restr{(\rqt xz)}J$. Thus $z\in T$, and \cref{lem:relations}(b) gives $P=UF$ with $U$
of width at most $r$, so $\irk{\SB KX}P\le r=\irk{\SB K{J_0}}{\restr P{J_0}}$.
\end{proof}

\begin{theorem}\label{thm:field-extension}
Let $k$ and $K$ be fields, $\psi\colon k\to K$ a ring map and $X$ a set. For all $a,b\in\N$,
$\irk{\SB kX}A=\irk{\SB KX}{\mapc A\psi}$ for every $A\in\Mat{\SB kX}ab$, and
$\irk{\DB kX}A=\irk{\DB KX}{\mapc A\psi}$ for every $A\in\Mat{\DB kX}ab$.
\end{theorem}

Souza states, for completed group algebras of finitely generated pro-$p$ groups over finite fields,
that the inclusion of an open subgroup and a finite extension of the coefficient field preserve
inner rank whenever the smaller ring is a Sylvester domain, by the regular representation
\cite[Example~4.3.2, pp.~129--130]{Souza2026}, and that it is open whether
$\mathcal O\langle\!\langle X\rangle\!\rangle$ is a Sylvester domain for the ring of integers
$\mathcal O$ of a finite extension of $\mathbb Q_p$ \cite[p.~84]{Souza2026}.

\begin{proof}
The inequality $\irk{\SB KX}{\mapc A\psi}\le\irk{\SB kX}A$ is \cref{sec:facts}(d). The assertion over
$\DB kX$ follows from that over $\SB kX$, since the inclusions $\DB kX\to\SB kX$ and
$\DB KX\to\SB KX$ preserve inner rank (\cref{sec:pid}, Step~2, for the fields $k$ and $K$) and commute
with $\psi$. Below, $\irk{}{\cdot}$ is the inner rank over the unrestricted series ring of the
coefficient field at hand, and for a field $F$ with a given map from $k$, $\mapc AF$ is the image of
$A$ over $\SB FX$.

\paragraph{Step 1: finite extensions.} First, for a field $k$, $n,m\in\N$ and $P_i\in\Mat{\SB kX}am$,
$Q_i\in\Mat{\SB kX}mb$ ($i\in\nset n$) with $P_iQ_i=A$ and $P_iQ_j=0$ for $i\ne j$, we have
$n\,\irk{}A\le m$. For $n=0$ this is immediate. For $n>0$, \cref{lem:field-complement}(a) for $P_0$
gives $l+k'=m$, a generator $U$ of the kernel of $P_0$ of width $l$, and $W$ of width $k'$ and $Y$
with $P_0=P_0WY$. Then $A=P_0W(YQ_0)$ gives $\irk{}A\le k'$, and for $j\ne0$ the columns of $Q_j$
lie in the kernel of $P_0$, so $Q_j=UD_j$. The matrices $P_iU$ and $D_j$ for $i,j\in\nset n$ different
from $0$ have the common width $l$ and satisfy $(P_iU)D_i=A$ and $(P_iU)D_j=0$ for $i\ne j$, so
$(n-1)\irk{}A\le l$ by induction, and $n\,\irk{}A\le k'+l=m$.

Now let $K$ have finite dimension $n>0$ over $\psi(k)$. A basis of $K$ over $\psi(k)$ gives the
regular representation $c\mapsto[c]\in\Mat knn$, a ring map with $[\psi(a)]=a1_n$, and, coefficientwise
(the cut product is bilinear), an additive map $f\mapsto[f]$ from $\SB KX$ to $\Mat{\SB kX}nn$ with
$[fg]=[f][g]$ and $[\mapc f\psi]=f1_n$. Let $\mapc A\psi=PQ$ with $P$ of width
$r=\irk{}{\mapc A\psi}$ (\cref{sec:facts}(c)), let $P^{(i)}\in\Mat{\SB kX}a{rn}$ collect the $i$-th
rows of the blocks $[P_{sp}]$ and $Q^{(j)}\in\Mat{\SB kX}{rn}b$ the $j$-th columns of the blocks
$[Q_{pt}]$. Then $(P^{(i)}Q^{(j)})_{st}=[\mapc{(A_{st})}\psi]_{ij}=\delta_{ij}A_{st}$, and the first
assertion with $m=rn$ gives $n\,\irk{}A\le rn$, so $\irk{}A\le r$.

\paragraph{Step 2: algebraic extensions.} Let $K$ be algebraic over $\psi(k)$, $\mapc A\psi=PQ$
with $P$ of width $r=\irk{}{\mapc A\psi}$ and $Pu=0$ only for $u=0$ (\cref{sec:facts}(c),
\cref{lem:field-complement}(c)), and take $F$ and $g$ for $P$ as in
\cref{lem:finite-observation}(b). The subfield $E\subseteq K$ generated by $\psi(k)$ and the finitely
many entries of the values of $g$ on unit vectors has finite dimension over $\psi(k)$, and
$f_\ew\in E^r$ whenever $Pf$ is the image of a column over $\SB EX$.
Apply \cref{lem:relations}(b) over $E$, with $M$ the set of columns $y$ over $\SB EX$ whose image over
$\SB KX$ is $Pf$ for some $f$, and $T$ the set of those for which some such $f$ has $f_\ew=0$. The set
$T$ is closed under right multiplication by constants. For $y\in T$,
$y_\ew=P_\ew f_\ew=0$, and $\rqt xy$ has image $P\,\rqt xf$ by \cref{lem:generation}(a), so
$\rqt xy\in M$. For $l>r$ columns $y_1,\dots,y_l\in M$ with images $Pf_1,\dots,Pf_l$, the vectors
$(f_j)_\ew\in E^r$ are linearly dependent over $E$, say $\sum_j(f_j)_\ew c_j=0$ with $0\ne c\in E^l$,
and $\sum_jy_jc_j$ has image $P\bigl(\sum_jf_jc_j\bigr)$ with constant $0$, so it lies in $T$. The
columns of $\mapc AE$ lie in $M$, since their images are the columns of $PQ$. So \cref{lem:relations}(b)
gives $\irk{}{\mapc AE}\le r$, and Step~1 for $k\to E$ gives $\irk{}A=\irk{}{\mapc AE}\le r$.

\paragraph{Step 3: fixed fields.} Suppose that every $x\in K$ with $\sigma(x)=x$ for all ring maps
$\sigma\colon K\to K$ with $\sigma\circ\psi=\psi$ lies in $\psi(k)$. Put $r=\irk{}{\mapc A\psi}$ and
apply \cref{lem:relations}(b) over $k$, with $M$ the set of columns $y$ over $\SB kX$ such that
$\mapc y\psi$ is $r$-factored by $\mapc A\psi$, and $T$ the set of $y$ with $y_\ew=0$ and $\rqt xy\in
M$ for all $x\in X$; $T$ is closed under right multiplication by constants. For $Y$ with $l>r$
columns in $M$, $S=E_r(\mapc A\psi,\mapc Y\psi)$ is a nonzero subspace of $K^l$
(\cref{lem:relations}(a)(iii)), and $\sigma\circ d\in S$ for $d\in S$ and $\sigma$ as above, since
$\sigma$ applied coefficientwise to the witnesses $P,Q,f$ of $d$ fixes $\mapc A\psi$ and
$\mapc Y\psi$. A $c\ne0$ in $S$ with the fewest nonzero coordinates, one of them equal to $1$, gives
$\sigma\circ c-c\in S$ with fewer nonzero coordinates, so $\sigma\circ c=c$ for every $\sigma$ and
$c=\psi\circ e$ for some $0\ne e\in k^l$. Then $z=Ye$ has $\mapc z\psi=\mapc Y\psi c$, so $z_\ew=0$, as $\psi$ is injective,
and $\mapc{(\rqt xz)}\psi$ is $r$-factored by $\mapc A\psi$ (\cref{lem:relations}(a)(iv)), that is,
$z\in T$. The columns of $A$ lie in $M$ (\cref{sec:facts}(c)), and \cref{lem:relations}(b) gives
$\irk{}A\le r$.

\paragraph{Step 4: algebraically closed fields and the general case.} If $k$ and $K$ are algebraically
closed, the hypothesis of Step~3 holds: an $x\in K$ outside $\psi(k)$ is transcendental over
$\psi(k)$, and for a transcendence basis $s\ni x$ of $K$ over $\psi(k)$ the substitution $t\mapsto
t+1$ for $t\in s$ is an automorphism of the polynomial ring $\psi(k)[s]$ fixing $\psi(k)$, which
extends to its fraction field and to the algebraic closure $K$ of that field, as a $\sigma$ with
$\sigma\circ\psi=\psi$ and $\sigma(x)=x+1\ne x$.

In general, let $E$ and $L$ be algebraic closures of $k$ and $K$, and $\psi'\colon E\to L$ a ring
map extending $\psi$ followed by $K\subseteq L$; it exists as $E$ is algebraic over $k$ and $L$ is
algebraically closed. By Step~2, Steps~3 and~4 for $\psi'$, and \cref{sec:facts}(d),
$\irk{}A=\irk{}{\mapc AE}=\irk{}{\mapc{(\mapc AE)}{\psi'}}=\irk{}{\mapc{(\mapc A\psi)}L}\le
\irk{}{\mapc A\psi}$.
\end{proof}

\paragraph{Proof of \cref{thm:A}, completed.}
Let $A$ be a matrix over $\SB BX$ and $P=\mapc A\varphi$. By \cref{sec:pid},
$\irk{\SB KX}P=\irk{\SB BX}A$; restriction to a finite $J\subseteq X$ is a ring map, so
$\irk{\SB KJ}{\restr PJ}\le\irk{\SB BX}A$ for every finite $J\subseteq X$ by \cref{sec:facts}(a),
(d); and equality holds for some finite $J$ by \cref{prop:finite-subalphabet}. For $A$ over $\DB BX$
apply this to $\mapc Ai$, which has the inner rank of $A$ (\cref{sec:pid}). With \cref{sec:pid} this
proves all assertions of \cref{thm:A} except those on the ring map $f\colon K\to L$. For these,
\cref{sec:pid} gives
$\irk{\SB BX}A=\irk{\SB KX}{\mapc A\varphi}$ and $\irk{\DB BX}A=\irk{\DB KX}{\mapc A\varphi}$, and
\cref{thm:field-extension} for $f\colon K\to L$ gives the rest.\qed

For a commutative ring $B$, ring maps $\varphi\colon B\to K$ and $f\colon K\to L$ to fields, a set
$X$ and a matrix $A$ over $\DB BX$, let $\hat A$ be the image of $A$ over $\SB KX$ under the inclusion
followed by $\varphi$. Then
\[
\irk{\SB KX}{\hat A}=\irk{\DB KX}{\mapc A\varphi}=\irk{\SB LX}{\mapc{\hat A}f}
=\irk{\DB LX}{\mapc A{f\circ\varphi}}.
\]
Indeed, $\hat A$ is the image of $\mapc A\varphi$ under $\DB KX\subseteq\SB KX$, and $\mapc{\hat A}f$
that of $\mapc A{f\circ\varphi}$ under $\DB LX\subseteq\SB LX$, since both apply the coefficient maps
word by word; these inclusions preserve inner rank (\cref{sec:pid}, Step~2, for the fields $K$ and
$L$), and \cref{thm:field-extension} for $f$ gives the middle equality. So the target $\SB KX$ of the
rank comparisons in \cref{thm:F} may be replaced by $\DB KX$, $\SB LX$ or $\DB LX$.

%% file: sections/bezout.tex
This section proves \cref{thm:F}. Throughout, $B$, $K$, $X$, $D=\DB BX$ and $A_K$ are as in \cref{thm:F}, and words and
the cut formula are those of \cref{def:series}.

\subsection{A block construction}

For matrices we write blocks with respect to the splitting of an index set $\nset{r+1}$ into its
first $r$ indices and the last one, and $1_r$ for the identity matrix of size $r$. A scalar
$a\in K$ also stands for the constant series $a$ (\cref{def:series}); over a commutative coefficient
ring constant series commute with every series, whereas the entries of the matrices below need not
commute with each other, so the order of the factors in every product is kept.

\begin{proposition}\label{prop:block}
Let $K$ be a field, $X$ a set, $S$ a ring and $\iota\colon S\to\SB KX$ an injective ring map, and let
$r\in\N$, $a\in K$ with $a\ne0$, $F\in\Mat{\SB KX}1r$ and $G\in\Mat{\SB KX}r1$. Let
$T\in\Mat S1{r+1}$, $Z\in\Mat S{r+1}{r+1}$ and $R\in\Mat S{r+1}1$ satisfy, in blocks indexed by the
first $r$ indices and the last one,
\[
\mapc T\iota=\begin{pmatrix}-aF&a\end{pmatrix},\qquad
\mapc Z\iota=\begin{pmatrix}a1_r&G\\ aF&FG\end{pmatrix},\qquad
\mapc R\iota=\begin{pmatrix}-G\\ a\end{pmatrix}.
\]
\begin{enumerate}[label=(\alph*)]
\item Let $l\in\N$, $U\in\Mat S{r+1}l$ and $D\in\Mat Sl{r+1}$, and write
$U=\binom{U_{\mathrm{top}}}{U_{\mathrm{bot}}}$ and $D=(D_{\mathrm{left}}\ D_{\mathrm{right}})$
with $U_{\mathrm{top}}$ of $r$ rows and $D_{\mathrm{left}}$ of $r$ columns. If $TU=0$, then
$F\,\mapc{U_{\mathrm{top}}}\iota=\mapc{U_{\mathrm{bot}}}\iota$; if $DR=0$, then
$\mapc{D_{\mathrm{left}}}\iota G=a\,\mapc{D_{\mathrm{right}}}\iota$; if $Z=UD$, then
$\mapc{U_{\mathrm{top}}}\iota\,\mapc{D_{\mathrm{left}}}\iota=a1_r$.
\item If there are no $l\in\N$, $U\in\Mat S{r+1}l$ and $D\in\Mat Sl{r+1}$ with $TU=0$, $Z=UD$ and
$DR=0$, then $TZ=0$, $\irk SZ=r+1$, $\irk{\SB KX}{\mapc Z\iota}=r$, $\irk ST=1$, $\FlatKer(T)$
fails, $S$ is not a Sylvester domain and $S$ does not satisfy $\W2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The entries of $T U$ have the images
$-aF\mapc{U_{\mathrm{top}}}\iota+a\mapc{U_{\mathrm{bot}}}\iota$; if they vanish, left
multiplication by the constant $a^{-1}$ gives the first identity. The entries of $DR$ have the
images $-\mapc{D_{\mathrm{left}}}\iota G+\mapc{D_{\mathrm{right}}}\iota a$, and $a$ is central. The
upper left block of $\mapc Z\iota=\mapc U\iota\mapc D\iota$ is the third identity.

(b) If $P,Q\in\Mat{\SB KX}rr$ satisfy $PQ=a1_r$, then $QP=a1_r$: by the cut formula a square
matrix $N$ with $N^2=N$ and constant $N_\ew=0$ is zero, and $E=QPa^{-1}$ is idempotent, as is
$1_r-E$, whose constant is $0$ since $P_\ew Q_\ew=a1_r$ over the field $K$; so $E=1_r$.
Multiplying the blocks gives $\mapc T\iota\mapc Z\iota=0$ and $\mapc Z\iota\mapc R\iota=0$, so
$TZ=0$ and $ZR=0$ as $\iota$ is injective, and $\mapc Z\iota=\binom{1_r}F(a1_r\ \ G)$ factors
through width $r$. If $\mapc Z\iota=PQ$ through a width $s\le r$, with blocks as in (a), the
constant of the upper left block $P_{\mathrm{top}}Q_{\mathrm{left}}=a1_r$ gives $s=r$, the step
gives $Q_{\mathrm{left}}P_{\mathrm{top}}=a1_r$, and the lower left and upper right blocks
$P_{\mathrm{bot}}Q_{\mathrm{left}}=aF$, $P_{\mathrm{top}}Q_{\mathrm{right}}=G$ then give
$\mapc T\iota P=0$ and $Q\mapc R\iota=0$; so $\irk{\SB KX}{\mapc Z\iota}=r$, and a factorization
$Z=UD$ over $S$ through width at most $r$ would give $TU=0$, $Z=UD$ and $DR=0$, which the
hypothesis excludes, so $\irk SZ=r+1$ (\cref{sec:facts}(c)). The last entry of $T$ has image
$a\ne0$, so $\irk ST=1$, and $TZ=0$ with $\irk ST+\irk SZ=r+2$ shows that $S$ is not a Sylvester
domain; $\FlatKer(T)$, applied to $TZ=0$ and $ZR=0$, would give such $U$ and $D$, so it fails, and
$S$ does not satisfy $\W2$.
\end{proof}

\subsection{Word series and two encodings}

For a set $I$, an injective map $W\colon I\to\words X$, $i\mapsto W_i$, and a map $c\colon I\to B$
into a ring $B$, we write $\sum_ic_iW_i$ for the series over $B$ with coefficient $c_i$ at $W_i$
for every $i\in I$ and $0$ at every word outside $\{W_i:i\in I\}$. It lies in $\DB BX$ if
$\{i\in I:\abs{W_i}=n,\ c_i\ne0\}$ is finite for every $n\in\N$. Coefficientwise,
$\mapc{(\sum_ic_iW_i)}\varphi=\sum_i\varphi(c_i)W_i$ for every map $\varphi\colon B\to C$ with
$\varphi(0)=0$, $b\sum_ic_iW_i=\sum_i(bc_i)W_i$ for $b\in B$, and sums over the same family are
formed termwise. Let $V\colon J\to\words X$ be a second injective map and $d\colon J\to B$. If
$(i,j)\mapsto W_iV_j$ is injective, then
$(\sum_ic_iW_i)(\sum_jd_jV_j)=\sum_{(i,j)}c_id_j\,W_iV_j$: by the cut formula a cut $pq$ of a word
contributes only if $p=W_i$ and $q=V_j$, and at most one pair has $W_iV_j$ equal to the word. For
$f\in\SB BX$, if $W_i$ is the only word of the family $W$ that is a prefix of $W_iu$, then
$\bigl((\sum_{i'}c_{i'}W_{i'})f\bigr)_{W_iu}=c_if_u$, since only the cut after $W_i$ contributes;
if $V_j$ is the only word of the family $V$ that is a suffix of $V_j$, then
$\bigl(f\sum_{j'}d_{j'}V_{j'}\bigr)_{V_j}=f_\ew d_j$, and
$\bigl(f\sum_{j'}d_{j'}V_{j'}\bigr)_w=0$ for every word $w$ of which no $V_{j'}$ is a suffix.

Let $s,t\in X$ with $s\ne t$, and put $w_n=s^nt$ and $v_m=ts^m$, of lengths $n+1$ and $m+1$. The
words $w_n$ form a prefix-free encoding: in every word $w_nu$ the first occurrence of $t$ is at
position $n$, counting from $0$, so $w_{n'}$ is a prefix of $w_n$ or of $w_ny$ for a letter $y$
only if $n'=n$. Reversal of
words sends $v_m$ to $w_m$ and suffixes to prefixes, so the words $v_m$ form a suffix-free
encoding: $v_{m'}$ is a suffix of $v_m$ only if $m'=m$. Moreover no word $yv_{m'}$ with
$y\in X\setminus\{s,t\}$ is a suffix of $v_m$, as the suffixes of $v_m$ of length at least $2$ are
$s^k$ and $v_m$. In $w_nv_m$ the first occurrence of $t$ determines $n$ and then the length
determines $m$. Let further $x\colon\N\to X$ be injective. If $w_{n'}x_{j'}$ is a prefix of
$w_nx_j$, comparison of the first occurrence of $t$ gives $n'=n$. The next letters give
$x_{j'}=x_j$, whence $j'=j$. In the same way $w_nx_jv_m$ determines $n$, then $j$ by the following
letter, and then $m$ by its length.

\subsection{Proof of \texorpdfstring{\cref{thm:F}}{Theorem F}}

Let $\varphi\colon B\to K$ be the canonical map, through which we identify $B$ with a subring of
$K$. The map $\iota\colon D\to\SB KX$, $f\mapsto f_K$, the inclusion $D\subseteq\SB BX$ followed by
the coefficient map $\varphi$, is an injective ring map, it sends the constant series $b\in B$ to the
constant $b\in K$, and $\mapc A\iota=A_K$ for every matrix $A$ over $D$; we apply
\cref{prop:block} to it. Matrices $U$ with $r+1$ rows and $Y$ with $r+1$ columns over $D$ are split
into $U_{\mathrm{top}}$, $U_{\mathrm{bot}}$ and $Y_{\mathrm{left}}$, $Y_{\mathrm{right}}$ as in
\cref{prop:block}(a), and their entries are indexed from $0$. For $p_0,\dots,p_{l-1}\in B$, since
$B$ is a Bézout domain, the ideal $\sum_kp_kB$ equals $cB$ for some $c=\sum_k\beta_kp_k$ with
$\beta_k\in B$; here $c$ divides every $p_k$, and $c=0$ if $l=0$ or all $p_k$ vanish. For
elements $a,b$ of a commutative domain, $b$ is a \emph{proper divisor} of $a$ if $b\ne0$ and $a=bs$
for a nonunit $s$; a relation on a set is \emph{well founded} if every nonempty subset has a minimal
element.

\begin{proof}[Proof of \cref{thm:F}\textup{(i)}]
Since scalar interpolation fails, there are $\ell\colon\N\to K$, $u\colon\N\to B$ and $a\in B$ with
$a\ne0$, $a\ell_i\in B$ and $\ell_iu_j\in B$ for all $i,j$, such that no $c\in B$ has $\ell_ic\in B$
for all $i$ and $c\mid u_j$ for all $j$. Let $s\ne t$ be letters of $X$, and let $w_n=s^nt$ and
$v_m=ts^m$ be the two encodings above. Put $F=\sum_i\ell_iw_i$ and $G=\sum_ju_jv_j$ over $K$, and
\[
f=\sum_i(a\ell_i)w_i,\qquad g=\sum_ju_jv_j,\qquad h=\sum_{(i,j)}(\ell_iu_j)\,w_iv_j
\]
over $B$. For every length there are only finitely many words $w_i$, $v_j$ or $w_iv_j$ of that
length, since $\abs{w_iv_j}=i+j+2$, so $f,g,h\in D$, and $f_K=aF$, $g_K=G$ and $h_K=FG$ by the
rules for word series, the product rule applying as $(i,j)\mapsto w_iv_j$ is injective. Put
\[
T=\begin{pmatrix}-f&a\end{pmatrix},\qquad Z=\begin{pmatrix}a&g\\ f&h\end{pmatrix},\qquad
R=\begin{pmatrix}-g\\ a\end{pmatrix}
\]
over $D$. These satisfy the hypotheses of \cref{prop:block} with $r=1$.

We claim: if $l\in\N$, $U\in\Mat D2l$ and $TU=0$, and $p_k=(U_{0k})_\ew$ for $k\in\nset l$, then
some $u_j$ does not lie in $\sum_kp_kB$. By \cref{prop:block}(a),
$F(U_{\mathrm{top}})_K=(U_{\mathrm{bot}})_K$. As the encoding $(w_{i'})$ is prefix-free, the
coefficient at $w_i$ of the $k$-th entry of the left side is $\ell_ip_k$; hence
$\ell_ip_k=(U_{1k})_{w_i}\in B$. Let $\sum_kp_kB=cB$ with $c=\sum_k\beta_kp_k$. Then
$\ell_ic=\sum_k\beta_k\ell_ip_k\in B$ for every $i$, so $c$ does not divide every $u_j$, and some
$u_j$ lies outside $cB$.

Now let $l\in\N$, $U\in\Mat D2l$ and $Y\in\Mat Dl2$ satisfy $TU=0$, $Z=UY$ and $YR=0$, and put
$p_k=(U_{0k})_\ew$ and $q_k=(Y_{k0})_\ew$. By \cref{prop:block}(a),
$(Y_{\mathrm{left}})_KG=a(Y_{\mathrm{right}})_K$; as the encoding $(v_{j'})$ is suffix-free, the
coefficient at $v_j$ gives $q_ku_j=a(Y_{k1})_{v_j}$. The constant of
$(U_{\mathrm{top}})_K(Y_{\mathrm{left}})_K=a$ gives
$\sum_kp_kq_k=a$. Hence $au_j=\sum_kp_kq_ku_j=a\sum_kp_k(Y_{k1})_{v_j}$, and since $B$ is a domain,
$u_j=\sum_kp_k(Y_{k1})_{v_j}\in\sum_kp_kB$ for every $j$, against the claim. So no such $l$, $U$,
$Y$ exist, and \cref{prop:block}(b) gives $TZ=0$, $\irk DZ=2$, $\irk{\SB KX}{Z_K}=1$, that
$\FlatKer(T)$ fails, and moreover that $D$ is not a Sylvester domain and does not satisfy $\W2$.

Suppose that $\RCoh(D)$ holds, and let $l\in\N$ and $U\in\Mat D2l$ satisfy $\Spans(T,U)$
(\cref{def:coherent}); in particular $TU=0$. For $j\in\N$ let $h_j=\sum_i(\ell_iu_j)w_i\in D$, so that
$(h_j)_K=Fu_j$, and let $y_j$ be the column with entries $u_j$ and $h_j$. The image of $Ty_j$ is
$-aFu_j+aFu_j=0$, so $Ty_j=0$ and $y_j=Ud$ for a column $d$ over $D$. The constant of the first
entry gives $u_j=\sum_kp_k(d_k)_\ew$ with $p_k=(U_{0k})_\ew$. As this holds for every $j$, it
contradicts the claim, so $\RCoh(D)$ fails. By \cref{sec:facts}(b), reversal of words is a ring
isomorphism $D\to\op D$, so $\RCoh(\op D)$ fails by \cref{sec:facts}(e).
\end{proof}

\begin{proof}[Proof of \cref{thm:F}\textup{(ii)}]\leavevmode
\paragraph{Selection of divisors.} Call $d\colon\N\to B$ a \emph{strict divisor chain} if $d_n\ne0$,
$d_{n+1}\mid d_n$ and $d_n\nmid d_{n+1}$ for every $n$. Then $d_n\mid d_j$ for $j\le n$, and no
$d_n$ is a unit, since a unit $d_n$ would divide $d_{n+1}$. We show that there is a strict divisor
chain $b$ with
\begin{equation*}\tag{$\dagger$}\label{eq:escape}
\text{for every }J\in\N\text{ there are }n>J\text{ and }m\in\N\text{ with }b_J\nmid b_nb_m .
\end{equation*}

First, a strict divisor chain exists. In a Bézout domain in which proper divisibility is well
founded every ideal is principal: a nonzero ideal $I$ has a nonzero element $a$ with no proper
divisor in $I$, and for $b\in I$ a generator $g$ of $aB+bB$ lies in $I$ and divides $a$, so $g$ and
$a$ are associates and $a\mid b$. As $B$ is not a principal ideal domain, proper divisibility on
$B$ is not well founded, so there is a sequence $(e_n)$ in which every $e_{n+1}$ is a proper divisor
of $e_n$, that is, $e_{n+1}\ne0$ and $e_n=e_{n+1}x_n$ with a nonunit $x_n$. Put
$d_n=e_{n+1}$; if $d_n\mid d_{n+1}$, say $d_{n+1}=d_ny$, then $d_{n+1}=d_{n+1}x_{n+1}y$, so
$x_{n+1}y=1$, which is impossible. So $d$ is a strict divisor chain.

Second, let $d$ be a strict divisor chain and $J\in\N$ such that $d_J\mid d_nd_m$ for all $n>J$
and all $m$; we construct a strict divisor chain $q$ with $q_0^2\mid d_0$. Apply scalar interpolation
to $\ell_i=d_{J+1+i}/d_J$ and $u_j=d_j$: the single denominator $d_J\ne0$ has $d_J\ell_i\in B$, and
$\ell_iu_j=d_{J+1+i}d_j/d_J\in B$ by the choice of $J$. This gives $c\in B$ with $c\mid d_j$ for all
$j$ and $\ell_ic\in B$, that is, $d_J\mid d_nc$ for all $n>J$. Then $c\ne0$, since $c$ divides
$d_0\ne0$. Write $d_J=cc'$. For $n>J$, $cc'\mid d_nc$ gives $c'\mid d_n$, and $c\mid d_n$. Since a Bézout domain is a
greatest common divisor domain, $c$ and $c'$ have a least common multiple $e$; it divides $d_n$ for
every $n>J$, it is nonzero since it divides $d_{J+1}$, and $d_J=cc'\mid e^2$. Write
$d_{J+1+k}=eq_k$. Cancelling $e$ shows that $q$ is a strict divisor chain, and
$e^2q_0^2=d_{J+1}^2\mid d_J^2\mid d_Je^2$ gives $q_0^2\mid d_J\mid d_0$.

Third, suppose that no strict divisor chain satisfies \eqref{eq:escape}. Then every strict divisor
chain $d$ has some $J$ as in the second step; choose for every strict divisor chain $d$ a chain
$q(d)$ given by that step, and let $d^{(0)}$ be a strict divisor chain and
$d^{(k+1)}=q(d^{(k)})$. The elements $E_k=d^{(k)}_0$ are nonzero nonunits with $E_{k+1}^2\mid E_k$.
If $E_k\mid E_{k+1}$, then $E_{k+1}^2\mid E_{k+1}$, so $E_{k+1}\mid1$, which is impossible; hence $E$
is a strict divisor chain. If $E_J\mid E_{J+1}E_{J+2}$ for some $J$, then
$E_{J+1}^2\mid E_J\mid E_{J+1}E_{J+2}$, so $E_{J+1}\mid E_{J+2}$, which is impossible. So $E$
satisfies \eqref{eq:escape} with $n=J+1$ and $m=J+2$, a contradiction. This gives the chain $b$.

\paragraph{Three columns.} Let $b$ be a strict divisor chain with \eqref{eq:escape}, put $a=b_0$
and write $a=b_jc_j$ with $c_j\in B$. As $X$ is infinite, there are an injective map $\N\to X$ and
hence letters $s\ne t$ and an injective $x\colon\N\to X$ with $x_j\notin\{s,t\}$ for all $j$. Let
$w_n=s^nt$ and $v_m=ts^m$, and over $K$ put
\[
H_n=\sum_{j<n}c_jx_j,\qquad
F=\sum_{n\ge0}\frac{b_n}a\,w_n\begin{pmatrix}-H_n&1\end{pmatrix},\qquad
G=\sum_{m\ge0}\begin{pmatrix}1\\ H_m\end{pmatrix}b_m\,v_m ,
\]
a row and a column of length two. As $c_j/a=1/b_j$, their entries are
\[
\begin{aligned}
F_1&=-\sum_{n\ge0}\sum_{j<n}(b_n/b_j)\,w_nx_j,&
F_2&=\sum_{n\ge0}(b_n/a)\,w_n,\\
G_1&=\sum_{m\ge0}b_m\,v_m,&
G_2&=\sum_{m\ge0}\sum_{j<m}c_jb_m\,x_jv_m,
\end{aligned}
\]
sums over the injective families of words $w_nx_j$, $w_n$, $v_m$ and $x_jv_m$ (the word $x_jv_m$
determines $j$ by its first letter and then $m$ by its length). The series
\[
\begin{aligned}
f_1&=-\sum_{n\ge0}\sum_{j<n}c_jb_n\,w_nx_j,&
f_2&=\sum_{n\ge0}b_n\,w_n,\\
g_1&=\sum_{m\ge0}b_m\,v_m,&
g_2&=\sum_{m\ge0}\sum_{j<m}c_jb_m\,x_jv_m
\end{aligned}
\]
over $B$ lie in $D$: the words $w_nx_j$ have length $n+2$ and carry a nonzero coefficient only if
$j<n$, and the words $x_jv_m$ have length $m+2$ and carry one only if $j<m$. They satisfy
$(f_k)_K=aF_k$ and $(g_k)_K=G_k$.

By the product rule for word series, both products $F_1G_1$ and $F_2G_2$ are sums over the words
$w_nx_jv_m$, which are pairwise distinct, and $FG=F_1G_1+F_2G_2$ has coefficient
\[
h_{njm}=-\ind{j<n}\frac{b_nb_m}{b_j}+\ind{j<m}\frac{b_nc_jb_m}a
=\bigl(\ind{j<m}-\ind{j<n}\bigr)\frac{b_nb_m}{b_j}
\]
at $w_nx_jv_m$. If $j<n$ and $j<m$, the two terms cancel, and if $j\ge n$ and $j\ge m$ both vanish;
so $h_{njm}\ne0$ only if $j$ lies between $n$ and $m$, that is, $m\le j<n$ or $n\le j<m$. In the
first case $b_j\mid b_m$ and in the second $b_j\mid b_n$, so every $h_{njm}$ lies in $B$. The
cancellation for $j<\min(n,m)$ is what makes $FG$ integral: for $J$, $n$ and $m$ as in
\eqref{eq:escape} one has $m>J$, since $b_J\mid b_m$ for $m\le J$, and $b_nb_m/b_J\notin B$. As
$w_nx_jv_m$ has length $n+m+3$ and $h_{njm}\ne0$ forces $j<n$ or $j<m$, the series
$h=\sum_{(n,j,m)}h_{njm}\,w_nx_jv_m$ lies in $D$, with $h_K=FG$. For fixed $m$ the same
computation without the factor $v_m$ shows that $F\binom1{H_m}b_m=F_1b_m+F_2H_mb_m$ has coefficient
$h_{njm}$ at $w_nx_j$ and $0$ at every other word, so it is $(k_m)_K$ for the series
$k_m=\sum_{(n,j)}h_{njm}\,w_nx_j$, which lies in $D$ since $h_{njm}\ne0$ forces $j<n+m$. Finally
$H_mb_m=(\sum_{j<m}c_jb_m\,x_j)_K$ with a finite sum.

\paragraph{The obstruction.} Over $D$ put
\[
T=\begin{pmatrix}-f_1&-f_2&a\end{pmatrix},\qquad
Z=\begin{pmatrix}a&0&g_1\\0&a&g_2\\ f_1&f_2&h\end{pmatrix},\qquad
R=\begin{pmatrix}-g_1\\-g_2\\ a\end{pmatrix}.
\]
With $F=(F_1\ F_2)$ and $G=\binom{G_1}{G_2}$ these satisfy the hypotheses of \cref{prop:block} with
$r=2$.

We claim: if $l\in\N$, $U\in\Mat D3l$ and $TU=0$, and $p_k=(U_{0k})_\ew$ for $k\in\nset l$, then
some $b_m$ does not lie in $\sum_kp_kB$. The finitely many series $U_{1k}$ lie in $D$, so each has
only finitely many words of length one with a nonzero coefficient, and as $x$ is injective there is
a single $J\in\N$, chosen after $U$ is given, with $(U_{1k})_{x_J}=0$ for every $k$. By
\eqref{eq:escape} take $n>J$ and $m$ with $b_J\nmid b_nb_m$. By \cref{prop:block}(a),
$F(U_{\mathrm{top}})_K=(U_{\mathrm{bot}})_K$, so for every $k$ the coefficient of
$F_1(U_{0k})_K+F_2(U_{1k})_K$ at $w_nx_J$ is $(U_{2k})_{w_nx_J}\in B$. Among the words
$w_{n'}x_{j'}$ only $w_nx_J$ is a prefix of $w_nx_J$, and among the words $w_{n'}$ only $w_n$ is a
prefix of $w_nx_J$; by the prefix rule for word series with $u=\ew$ and $u=x_J$ this coefficient is
\[
-\frac{b_n}{b_J}\,p_k+\frac{b_n}a\,(U_{1k})_{x_J}=-\frac{b_n}{b_J}\,p_k ,
\]
since $J<n$. Hence $b_J\mid b_np_k$ for every $k$. Let $\sum_kp_kB=cB$ with $c=\sum_k\beta_kp_k$;
then $b_J\mid b_nc$. If every $b_m$ lay in $cB$, then $b_J\mid b_nc\mid b_nb_m$ for the chosen $m$,
a contradiction.

Let $l\in\N$, $U\in\Mat D3l$ and $Y\in\Mat Dl3$ satisfy $TU=0$, $Z=UY$ and $YR=0$, and put
$p_k=(U_{0k})_\ew$ and $d_k=(Y_{k0})_\ew$. By \cref{prop:block}(a),
$(Y_{\mathrm{left}})_KG=a(Y_{\mathrm{right}})_K$, whose $k$-th entry is
$(Y_{k0})_KG_1+(Y_{k1})_KG_2=a(Y_{k2})_K$. At the word $v_m$, only $v_m$ is a suffix of $v_m$ among
the $v_{m'}$, and no word $x_jv_{m'}$ is a suffix of $v_m$ since $x_j\notin\{s,t\}$; so the suffix
rule for word series gives $d_kb_m=a(Y_{k2})_{v_m}$. The constant of the upper left entry of
$(U_{\mathrm{top}})_K(Y_{\mathrm{left}})_K=a1_2$ gives $\sum_kp_kd_k=a$. As in (i),
$ab_m=a\sum_kp_k(Y_{k2})_{v_m}$, so $b_m\in\sum_kp_kB$ for every $m$, against the claim. Hence
\cref{prop:block}(b) applies: $TZ=0$, $\irk DZ=3$, $\irk{\SB KX}{Z_K}=2$, $\FlatKer(T)$ fails, and
$D$ is not a Sylvester domain and does not satisfy $\W2$.

Suppose that $\RCoh(D)$ holds, and let $l\in\N$ and $U\in\Mat D3l$ satisfy $\Spans(T,U)$. For
$m\in\N$ let $y_m$ be the column with entries $b_m$, $\sum_{j<m}c_jb_m\,x_j$ and $k_m$, whose images
are $b_m$, $H_mb_m$ and $F\binom1{H_m}b_m$. The image of $Ty_m$ is
$-aF_1b_m-aF_2H_mb_m+a(F_1b_m+F_2H_mb_m)=0$, so $Ty_m=0$ and $y_m=Ud$ for a column $d$ over $D$.
The constant of the first entry gives $b_m=\sum_kp_k(d_k)_\ew$ with $p_k=(U_{0k})_\ew$. As this holds
for every $m$, it contradicts the claim, so $\RCoh(D)$ fails, and $\RCoh(\op D)$ fails by reversal as
in (i).
\end{proof}

\begin{proof}[Proof of \cref{thm:F}\textup{(iii)}]
Let $B$ be a principal ideal domain; here $X$ may be any set. By \cref{thm:A} for $S=D$, the ring $D$
is a Sylvester domain, $\FFK(D)$ and $\FFK(\op D)$ hold, and $\irk DA=\irk{\SB KX}{A_K}$ for every
matrix $A$ over $D$, since $A_K$ is the image of $A$ over $\SB KX$. Forgetting the independence in
$\FFK$ gives $\RCoh(D)$ and $\RCoh(\op D)$, and $\W2$ holds for $D$ by \cref{prop:kernel-basis}(b).

Suppose that $B$ is not a principal ideal domain and that $X$ is infinite. If $B$ has scalar
interpolation, the proof of (ii) shows that $D$ is not a Sylvester domain, does not satisfy $\W2$
and is neither right nor left coherent, and its matrix $Z$ has $\irk DZ=3\ne2=\irk{\SB KX}{Z_K}$. Otherwise $X$
contains two distinct letters, and the proof of (i) gives the same with $\irk DZ=2\ne1$. So each of
the five statements holds exactly when $B$ is a principal ideal domain.
\end{proof}

\begin{lemma}\label{lem:discrete}
Let $v$ be an additive valuation of a field $K$, with values in $\Gamma\cup\{\infty\}$ and valuation
ring $V$.
\begin{enumerate}[label=(\alph*)]
\item For all $a,b\in V$, $a$ divides $b$ or $b$ divides $a$; hence $V$ is a Bézout domain, and $K$
is a fraction field of $V$ with the inclusion as canonical map.
\item If $v$ is onto $\Gamma$ and $\Gamma$ is nontrivial, then $V$ is not a field, and $V$ is a
principal ideal domain if and only if there is an isomorphism of ordered groups $\Gamma\to\Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $a,b\in V$. If $v(a)\le v(b)$ and $a\ne0$, then $v(b/a)\ge0$, so $a\mid b$ in $V$; if
$v(a)\le v(b)$ and $a=0$, then $b=0$; the case $v(b)\le v(a)$ is symmetric. A nonempty finite family
has a member dividing every other member, and hence generates a principal ideal. The empty family
generates $(0)$. For $z\in K$ with $z\ne0$ one has $v(z)+v(z^{-1})=0$, so $z\in V$ or
$z^{-1}\in V$, and $z$ is a quotient of elements of $V$.

(b) An element of value $0$ is a unit, and if $v(b)<v(a)<\infty$, then $a=bs$ with $v(s)>0$, so
$b$ is a proper divisor of $a$; an element of positive value, which exists as $\Gamma\ne0$ and $v$
is onto, is a nonzero nonunit, so $V$ is not a field. If $e\colon\Gamma\to\Z$ is an isomorphism of
ordered groups, $e\circ v$ decreases strictly along proper divisors in $\N\cup\{\infty\}$, so proper
divisibility is well founded and $V$ is a principal ideal domain by the first step of the proof of
\cref{thm:F}(ii). Conversely, in a principal ideal domain proper divisibility is well founded, by
the ascending chain condition on principal ideals. As $v$ is onto, the value $g$ of an element
$a_0$ minimal among those of finite positive value is the least positive element of $\Gamma$, since
an element of value strictly between $0$ and $g$ would be a proper divisor of $a_0$; and if
$\gamma>ng$ for all $n\in\N$, an element $a_2$ minimal among those of value $\gamma-ng$ for some
$n$ would have a proper divisor of value $v(a_2)-g$ in that set. So the multiples of $g$ are
cofinal, and the archimedean group $\Gamma$ with least positive element $g$ is isomorphic to $\Z$
by $n\mapsto ng$.
\end{proof}

\begin{proof}[Proof of \cref{thm:F}\textup{(iv)}]
By \cref{lem:discrete}(a), $V$ is a Bézout domain with fraction field $K$ and the inclusion as
canonical map, so (iii) applies to $B=V$, with $A_K$ the image of $A$ under the inclusion followed by
$V\subseteq K$. By \cref{lem:discrete}(b), $V$ is a principal ideal domain exactly when there is an
isomorphism of ordered groups $\Gamma\to\Z$.
\end{proof}

\subsection{The completion, dimensions and finite tests}

\begin{proof}[Proof of \cref{thm:F}\textup{(v)}]
Let $\theta\colon D\to\Compl BX$ be the isomorphism of \cref{prop:completion}. Applying $\theta$
or $\theta^{-1}$ entrywise preserves products, zero matrices and, by \cref{sec:facts}(d), inner
ranks, and $A\mapsto\mapc A{\theta^{-1}}$ is a bijection between the matrices over $\Compl BX$ and
over $D$; so $\Sylv$ and the rank statements pass between $D$ and $\Compl BX$, and by
\cref{sec:facts}(e) for $\theta$, $\theta^{-1}$ and $\op\theta$ so do $\W2$ and right coherence of
the ring and of its opposite. Hence each of the five statements for $\Compl BX$ is equivalent to the
corresponding statement of (iii) for $D$, for every set $X$, and (iii) gives the criterion for
infinite $X$. If $B$ is a principal ideal domain, the first paragraph of the proof of (iii) and the
transport give the five statements for $\DB BX$ and $\Compl BX$ for every set $X$; conversely, a
statement that holds for every set holds for an infinite one. For the valuation ring $V$ of (iv),
$K$ is a fraction field of $V$ by \cref{lem:discrete}(a), and (iv) with the transport gives the
criterion by an isomorphism $\Gamma\to\Z$.
\end{proof}

If $X$ is infinite, each of $\FFK(\DB BX)$, $\FFK(\op{\DB BX})$, $\FFK(\Compl BX)$ and
$\FFK(\op{\Compl BX})$ is equivalent to $B$ being a principal ideal domain. For $V$ and $\Gamma$ as
in \cref{thm:F}(iv) and infinite $X$, $\Dim(\DB VX,2)$ and $\Dim(\Compl VX,2)$ are each equivalent to
the existence of an isomorphism of ordered groups $\Gamma\to\Z$. Indeed, finite free kernels give
coherence, so the first assertion follows from \cref{thm:A} for a principal ideal domain,
transported by $\theta$ and $\op\theta$ (\cref{sec:facts}(e)), and from \cref{thm:F}(iii), (v)
otherwise. For the second, an isomorphism $\Gamma\to\Z$ makes $V$ a principal ideal domain that is
not a field (\cref{lem:discrete}(b)), so \cref{thm:A} with $X\ne\varnothing$ and its transport by
$\theta$ give $\Dim(\cdot,2)$; conversely $\Dim(\cdot,2)$ includes $\W2$, which gives the
isomorphism by \cref{thm:F}(iv), (v).

\paragraph{The two-letter statement after \cref{thm:F}.} Let $B$ fail scalar interpolation and let
$X$ contain two distinct letters. The proof of (i) shows that $D$ is not a Sylvester domain, does
not satisfy $\W2$ and is neither right nor left coherent, and that its matrix $Z$ has
$\irk DZ=2\ne1=\irk{\SB KX}{Z_K}$. The transport in the proof of (v), which does not use that $X$
is infinite, gives the same failures for $\Compl BX$. If $X$ is finite, the inclusion
$i\colon D\to\SB BX$ is a ring isomorphism by \cref{sec:facts}(f), so the Sylvester property,
$\W2$ and both coherences fail for $\SB BX$ by \cref{sec:facts}(e) and the argument for $\Sylv$ in
that transport, and $A=\mapc Zi$ has $\irk{\SB BX}A=\irk DZ=2$ by \cref{sec:facts}(d), while
$\mapc A\varphi=Z_K$ has inner rank $1$ over $\SB KX$.

Let $X$ be infinite. Each of the following three statements is equivalent to $B$ being a principal
ideal domain: $\FlatKer(T)$ for every $T\in\Mat D13$; $\irk DT+\irk DZ\le3$ for all $T\in\Mat D13$
and $Z\in\Mat D33$ with $TZ=0$; $\irk DZ=\irk{\SB KX}{Z_K}$ for every $Z\in\Mat D33$. If $B$ is a
principal ideal domain, all three hold by \cref{thm:F}(iii). Otherwise \cref{thm:F}(i) or (ii), the
first since $X$ contains two distinct letters, gives for $q=2$ or $q=3$ matrices $T\in\Mat D1q$
and $Z\in\Mat Dqq$ with $TZ=0$, $\FlatKer(T)$ false, $\irk DZ=q$ and $\irk{\SB KX}{Z_K}=q-1$. The row
$T$ is nonzero, since the zero row has a flat kernel (take $U=1_q$ in \cref{def:flat}), so
$\irk DT=1$ by \cref{sec:facts}(c). For $q=3$ all three statements fail. For $q=2$ let
$E\in\Mat D23$ and $F\in\Mat D32$ be the first two rows and the first two columns of $1_3$, and
$C\in\Mat D33$ the matrix whose only nonzero entry is $C_{22}=1$. A flat factorization for $TE$
multiplied by $E$ gives one for $T$, so $\FlatKer(TE)$ fails, $(TE)(FZE+C)=0$ and $\irk D{TE}=1$;
as $E(FYE)F=Y$, the map $Y\mapsto FYE$ keeps inner ranks, so $FZE$ violates the third statement.
If $FZE+C=PQ$ through width $2$, the last row $p$ of $P$ and the last column $c$ of $Q$ satisfy
$pc=1$ and $pQF=0$; after a constant change of coordinates the first entry of $p$ has constant
term $1$ and a left inverse in $D$, so $QF$ factors through width one and $\irk DZ\le1$. Hence
$\irk D{FZE+C}\ge3$, as $Z=(EP)(QF)$ excludes width at most one.

%% file: sections/tests.tex
This section proves that, for $v$ onto $\Gamma$, $\Fr1$ implies $\Ip\N$ and $\Fr2$ implies
$\Nv v$, turns every failure of $\Fr r$ into one row and one square matrix over $\ps Vz$
(\cref{prop:obstruction}), and derives \cref{thm:C}(i) and the negative implications of
\cref{thm:B}(i); the positive implications are proved in \cref{sec:lift} and \cref{sec:order}, and
\cref{thm:B}(ii) in \cref{sec:order}. Throughout, $v$ is an additive valuation of a field $K$
with valuation ring $V$, $\Gamma$ and $P$ are as in \cref{thm:B} where they occur, and $A_K$ is as
in \cref{sec:defs}.

For every additive valuation $v$ of a field $K$ with valuation ring $V$, which is a Bézout domain with
fraction field $K$ by \cref{lem:discrete}(a), $V$ has scalar interpolation (\cref{sec:intro}) if
and only if $\Fr1$ holds; if $v$ is onto $\Gamma$, then $\Fr1$ holds if and only if $\Ip\N$ holds.

Indeed, the data of \cref{def:fgi} for $r=1$ and those of scalar interpolation for $B=V$ are the
same: $\ell_i\in K$ and $u_j\in V$ for $i,j\in\N$, and $a\in V$ with $a\ne0$, $a\ell_i\in V$ and
$\ell_iu_j\in V$ for all $i,j$. If $c$ is given by scalar interpolation, the single column $c$
satisfies the conclusion of \cref{def:fgi}. If $C_0,\dots,C_{m-1}\in V$ are given by $\Fr1$, the ideal
they generate is generated by some $c=\sum_lC_l\lambda_l$ with all $\lambda_l\in V$; then
$\ell_ic=\sum_l(\ell_iC_l)\lambda_l\in V$, and $c$ divides every $C_l$, hence every $u_j=\sum_lC_ld_l$.
If $v$ is onto $\Gamma$, $\Fr1$ implies $\Ip\N$ by the first necessity proof below. Conversely, for
data as above put $\alpha_i=\max(0,-v(\ell_i))$ if $\ell_i\ne0$ and $\alpha_i=0$ otherwise, and
$\beta_j=v(u_j)$ if $u_j\ne0$ and $\beta_j=v(a)$ otherwise. Then $\alpha_i\le\beta_j$, since
$\beta_j\ge0$ and, for $\ell_i\ne0$, $v(\ell_i)+\beta_j$ is $v(\ell_iu_j)\ge0$ or $v(a\ell_i)\ge0$.
Let $\gamma$ be given by $\Ip\N$ and $c\in K$ with $v(c)=\gamma$. Then $c\in V$, $\ell_ic\in V$ and
$u_j=c\,(u_j/c)$ with $u_j/c\in V$ when $u_j\ne0$, so the single column $c$ satisfies the conclusion
of $\Fr1$.

\subsection{The two interpolation conditions are necessary}

In the next two proofs $v$ is onto $\Gamma$.

\begin{proof}[Proof that $\Fr1$ implies $\Ip\N$]
Let $\alpha,\beta\colon\N\to\Gamma$ with $\alpha_i\le\beta_j$ for all $i,j$. Put
$\alpha'_i=\max(\alpha_i,\alpha_0)-\alpha_0$ and $\beta'_j=\beta_j-\alpha_0\ge0$, so that
$\alpha'_i\le\beta'_j$, and choose $y_i,z_j\in K$ with $v(y_i)=\alpha'_i$, $v(z_j)=\beta'_j$. The
rows $\ell_i=y_i^{-1}$ and columns $u_j=z_j$ of $K^1$ satisfy (i) to (iii) of \cref{def:fgi} with
$a=z_0$, since $v(z_jy_i^{-1})=\beta'_j-\alpha'_i\ge0$. Let $C_0,\dots,C_{m-1}$ be given by $\Fr1$.
As $z_0=\sum_lC_ld_l\ne0$, some $C_l\ne0$; choose $l$ with $\pi=v(C_l)$ least. Then
$y_i^{-1}C_l\in V$ gives $\alpha'_i\le\pi$, and $z_j=\sum_lC_ld_l$ with $d_l\in V$ gives
$\pi\le\beta'_j$. So $\gamma=\pi+\alpha_0$ satisfies $\alpha_i\le\gamma\le\beta_j$ for all $i,j$.
\end{proof}

\begin{proof}[Proof that $\Fr2$ implies $\Nv v$]
Let $c\colon\N\to K$ and $\rho\colon\N\to\Gamma$ be as in \cref{def:balls}(c), with $\rho_n\le\beta$
for all $n$. For $i\le j$ we have $c_j\in\ball{c_j}{\rho_j}\subseteq\ball{c_i}{\rho_i}$, so
$v(c_j-c_i)\ge\rho_i$. Then $\rho$ is nondecreasing: if $\rho_j<\rho_i$ for some $i\le j$, take $t$
with $v(t)=\rho_j$; then $c_j+t\in\ball{c_i}{\rho_i}$ and $v(t)=v((c_j+t-c_i)-(c_j-c_i))\ge\rho_i$.
No $\rho_n$ is largest, for otherwise $c_n$ would lie in every ball. Let
\[
D=\{\gamma\in\Gamma:\ \text{for every }n\text{ there is }m\text{ with }\abs\gamma<\rho_m-\rho_n\}.
\]
It is a convex subgroup: $\abs{x+y}<(\rho_m-\rho_n)+(\rho_{m'}-\rho_m)$ when $m$ serves $x$ at $n$
and $m'$ serves $y$ at $m$, and $x\le z\le y$ gives $\abs z\le\max(\abs x,\abs y)$. If some $N$ has
$\rho_n-\rho_N\in D$ for all $n\ge N$, then $\eta=\rho_N$ and $N$ satisfy the conclusion of
$\Nv v$: for $d\in D$ choose $m$ with $\abs d<\rho_m-\rho_N$; then $m\ge N$ by monotonicity and
$\eta+d\le\rho_m$.

Otherwise each $N$ has $n(N)\ge N$ with $\delta_N=\rho_{n(N)}-\rho_N\notin D$, so $\delta_N\ge0$ and
some $M(N)$ has $\rho_m-\rho_{M(N)}\le\delta_N$ for every $m$. Choose $e,b_i,a,t_N\in K$ with
$v(e)=-\rho_0$, $v(b_i)=\rho_i-\rho_0$, $v(a)=\beta-\rho_0$ and $v(t_N)=\delta_N$, and put
$c'_i=(c_i-c_0)e\in V$, so that $v(c'_j-c'_i)\ge\rho_i-\rho_0$ for $i\le j$. Take
\[
\ell_i=b_i^{-1}(-c'_i,\ 1),\qquad u_N=(t_N,\ c'_{M(N)}t_N)^{\mathsf T}.
\]
For $w\in K^2$, $\ell_iw\in V$ if and only if $v(w_1-c'_iw_0)\ge\rho_i-\rho_0$. The $u_N$ are
integral, $a\ell_i$ is integral because $v(b_i)\le v(a)$, and $\ell_iu_N\in V$ because
$v((c'_{M(N)}-c'_i)t_N)$ is at least $\rho_i-\rho_0$ if $i\le M(N)$ and at least
$\rho_{M(N)}-\rho_0+\delta_N\ge\rho_i-\rho_0$ if $i>M(N)$. Let $C_l=(p_l,q_l)^{\mathsf T}$ be given by
$\Fr2$.

If $p_l\ne0$ and $\pi=v(p_l)$, some $n_0$ has $\rho_j-\rho_{n_0}\le\pi$ for all $j$. Otherwise for
each $i$ some $j$ has $\rho_j>\rho_i+\pi$, so $j\ge i$ as $\pi\ge0$ ($C_l$ is integral), and
$x=c_0+q_l/(p_le)$ satisfies
\[
(x-c_i)p_le=(q_l-c'_jp_l)+(c'_j-c'_i)p_l,
\]
whose value is at least $\min(\rho_j-\rho_0,\ \rho_i-\rho_0+\pi)\ge\rho_i-\rho_0+\pi$ because
$\ell_jC_l\in V$; as $v(p_le)=\pi-\rho_0$, $x$ lies in every ball, which is impossible. Since
$t_0=\sum_lp_ld_l\ne0$, some $p_l\ne0$; take one with $\pi=v(p_l)$ least, and $n_0$ as above. From
$t_{n_0}=\sum_lp_ld_l$ with $d_l\in V$ we get $\delta_{n_0}\ge\pi$, so
$\rho_m\le\rho_{n_0}+\pi\le\rho_{n(n_0)}$ for every $m$, and $\rho_{n(n_0)}$ is largest, a
contradiction.
\end{proof}

The least-upper-bound property of $\R$ gives $\Ip J$ in $\R$ for every set $J$ (take $\gamma=0$
if $J$ is empty and the supremum of the $\alpha_i$ otherwise), and hence, by the equivalence of
$\Fr1$ and $\Ip\N$ at the beginning of this section, $\Fr1$ for every additive valuation of a field
onto $\R$.\label{lem:real-one}

\subsection{Two lattice chains and the zero product}

We write $f=\sum_nf_nz^n$ for power series and for matrices of power series. A matrix over $K$ is
\emph{integral} if its entries lie in $V$, and a matrix $h$ over $\ps Kz$ is integral if each
coefficient matrix $h_n$ is; an integral matrix over $\ps Kz$ is the image of a unique matrix over
$\ps Vz$, denoted by the same letter. For $B\in\Mat Kr{s}$ and a row $w\in K^s$ we write
$\binom Bw\in\Mat K{r+1}s$ for $B$ with $w$ appended as last row.

Let $r\in\N$ and let $\ell_0,\ell_1,\ldots\in K^r$ be rows. A \emph{lattice chain} for them
consists of matrices $B_i\in\Mat Krr$ and $T_i\in\Mat V{r+1}{r+1}$, $i\in\N$, such that $B_0=1_r$,
each $T_i$ is invertible over $V$, and
\[
T_i\binom{B_{i+1}}0=\binom{B_i}{\ell_i}\qquad(i\in\N).
\]
Its series are defined by $N_i=2^{i+1}$, $M_0=1$,
$M_{i+1}=M_i\operatorname{diag}(1_r,z^{N_i})T_i\in\Mat{\ps Vz}{r+1}{r+1}$ and
$F_i=M_i\binom{B_i}0$; and $F\in\Mat{\ps Kz}{r+1}r$ is the matrix whose coefficient of $z^n$ is
that of $F_n$, for every $n$.

\begin{lemma}\label{lem:lattice}
Every sequence of rows $\ell_0,\ell_1,\ldots\in K^r$ has a lattice chain. For every lattice chain,
the constant of $F$ is $\binom{1_r}0$, and for all $s\in\N$:
\begin{enumerate}[label=(\alph*)]
\item if $y\in\Mat Krs$, $i\in\N$ and $B_iy$ is integral, then $y$ and $\ell_ky$ for $k<i$ are
integral;
\item if $y\in\Mat Krs$ and $y$ and every $\ell_ky$ are integral, then every $B_iy$ is integral;
\item if $h\in\Mat{\ps Kz}rs$ and $B_ih_n$ is integral for all $i,n\in\N$, then $Fh$ is integral;
\item if $U\in\Mat{\ps Kz}rs$ and $FU$ is integral, then $B_iU_0$ is integral for every $i\in\N$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $B_0=1_r$, and let $B_i$ be given. Choose a nonzero relation $\lambda$ on the $r+1$ rows of
$\binom{B_i}{\ell_i}$, and choose $p$ minimizing $v(\lambda_p)$ among its coordinates. Then
$\lambda_p\ne0$ and $\lambda_s/\lambda_p\in V$ for every $s$. Move row $p$ to the end and add
$\lambda_s/\lambda_p$ times row $s$ to it for every $s\ne p$; use the original row indices when
performing the indicated additions after the permutation. The matrix $E_i$ performing these
operations is integral with integral inverse $T_i=E_i^{-1}$, and $E_i\binom{B_i}{\ell_i}=\binom{B_{i+1}}0$
for some $B_{i+1}$, since the new last row is $0$. This gives a lattice chain.

Now fix a lattice chain, and let $E_i=T_i^{-1}$. For $y\in\Mat Krs$ we have
$\binom{B_{i+1}y}0=E_i\binom{B_iy}{\ell_iy}$ and $\binom{B_iy}{\ell_iy}=T_i\binom{B_{i+1}y}0$, so
induction on $i$ gives (a) and (b). Since $\operatorname{diag}(1_r,z^N)\binom Bw=\binom B0+z^N\binom0w$,
\[
F_{i+1}=F_i+z^{N_i}M_i\binom0{\ell_i},\qquad \det M_i=\epsilon_iz^{N_i-2}\ (\epsilon_i\in V^\times),
\]
the second because $\det T_i$ is a unit and $(N_i-2)+N_i=N_{i+1}-2$. Hence $F_j\equiv F_i$ modulo
$z^{N_i}$ for $j\ge i$, so $F\equiv F_i$ modulo $z^{N_i}$ for every $i$, as $n<N_{\min(n,i)}$ for
$n<N_i$. In particular the constant of $F$ is that of $F_0=\binom{1_r}0$.
(c) $F_0h$ is integral, $\ell_ih_n$ is the last row of $T_i\binom{B_{i+1}h_n}0$, so each increment
$z^{N_i}M_i\binom0{\ell_ih}$ is integral, and the coefficient of $z^n$ in $Fh$ is that in $F_nh$
since $n<N_n$.
(d) With $J=(1_r\ 0)$ and the integral matrix $W=J\operatorname{adj}(M_i)$ we have
$WF_i=\det(M_i)B_i$, so writing $F=F_i+z^{N_i}Y_i$ with $Y_i$ over $\ps Kz$,
\[
WFU=\epsilon_iz^{N_i-2}B_iU+z^{N_i}WY_iU;
\]
the left side is integral, and the second term has no coefficient below $z^{N_i}$ whatever the
coefficients of $U$ in $K$ are, so the coefficient of $z^{N_i-2}$ of the left side is
$\epsilon_iB_iU_0$, and $\epsilon_i$ is a unit of $V$.
\end{proof}

\begin{proposition}\label{prop:obstruction}
Let $K$ be a field, $v$ an additive valuation of $K$ with valuation ring $V$, and $r\in\N$ such that
$\Fr r$ fails. Then there are
$C\in\Mat{\ps Vz}1{r+1}$ and $A\in\Mat{\ps Vz}{r+1}{r+1}$ with $CA=0$ such that for every set $X$
and every $x\in X$
\[
\irk{\SB VX}{C_x}=1,\qquad \irk{\SB VX}{A_x}=r+1,\qquad
\irk{\SB KX}{(A_x)_K}=r,\qquad\text{not }\FlatKer(C_x).
\]
\end{proposition}

\begin{proof}
\textit{The matrices.} Let $\ell_i\in K^r$, $u_j\in V^r$ and $a\in V\setminus\{0\}$ satisfy (i) to
(iii) of \cref{def:fgi} while its conclusion fails; (a) to (d) below refer to \cref{lem:lattice}.
Take lattice chains $(B_i,T_i)$ for the rows $\ell_i$ and $(B'_i,T'_i)$ for the rows
$a^{-1}u_j^{\mathsf T}$, with series $F$ and $F'$, and put $G=a(F')^{\mathsf T}$. By (b) and (c),
$aF$, $aF'$ and $G$ are integral, and so is $FG$, since by (c) and (b) it suffices that every
$\ell_kG=\bigl(F'(a\ell_k^{\mathsf T})\bigr)^{\mathsf T}$ is integral, which (b) and (c) for the
second chain give as $a^{-1}u_j^{\mathsf T}\,a\ell_k^{\mathsf T}=\ell_ku_j\in V$. Let
$A\in\Mat{\ps Vz}{r+1}{r+1}$ have the image $FG$ over $\ps Kz$; as $\ps Vz\to\ps Kz$ is
injective, we denote a matrix over $\ps Vz$ and its image by the same letter.

\textit{An annihilating row.} For $E$ equal to $F$ or $F'$ let $M$ be $aE$ with the column
$(0,\dots,0,1)^{\mathsf T}$ appended. Its constant is the diagonal matrix with entries
$a,\dots,a,1$, so $M$ is invertible over $\ps Kz$, the last row $c_E$ of $\operatorname{adj}M$ is a
nonzero row over $\ps Vz$ with $c_EE=0$, $a$ times the first $r$ rows of $M^{-1}$ is a left
inverse $N_E$ of $E$, and every $U$ over $\ps Kz$ with $c_EU=0$ is $EP'$ for some $P'$, as
$M^{-1}U$ then has last row $0$. Put $C=c_F$ and $R=c_{F'}^{\mathsf T}$; then $CA=0$ and $AR=0$.

\textit{No flat factorization.} If $U$, $D$ over $\ps Vz$ satisfy $CU=0$, $A=UD$ and $DR=0$, then
$U=FP'$ and, as $c_{F'}D^{\mathsf T}=(DR)^{\mathsf T}=0$, $D^{\mathsf T}=F'(Q')^{\mathsf T}$ over
$\ps Kz$, $P'Q'=a1_r$ by $N_F$ and $N_{F'}$, and
(d) and (a) for both chains show that $P'_0$, every $\ell_kP'_0$ and every
$d_j=a^{-1}Q'_0u_j\in V^l$ are integral; as $P'_0d_j=u_j$, the columns of $P'_0$ satisfy the
conclusion of \cref{def:fgi}, which is false.

\textit{Ranks.} Let $A=UD$ through width $s\le r$, with $U_1$ the first $r$ rows of $U$ and $D_1$
the first $r$ columns of $D$. The upper left block $H=U_1D_1$ of $FG$ has constant $a1_r$, so
ranks over $K$ give $s=r$, and $H$ is invertible over the commutative ring $\ps Kz$, where $U_1D_1H^{-1}=1_r$ gives
$D_1H^{-1}U_1=1_r$. With $L$ equal to $D_1H^{-1}$ followed by a zero column and $Q$ to $H^{-1}U_1$
followed by a zero row, $LU=1_r=DQ$, so $CU=CAQ=0$ and $DR=LAR=0$, which the previous step excludes.
So $\irk{\ps Vz}A=r+1$ and $\irk{\ps Vz}C=1$ by \cref{sec:facts}(c).

\textit{Passage to an alphabet.} Let $X$ be a set and $x\in X$. As $\tolt x\circ\ofps x=\mathrm{id}$
(\cref{sec:facts}(a)), \cref{sec:facts}(d) gives $C_x$ and $A_x$ the inner ranks $1$ and $r+1$, and
a flat factorization for $C_x$, applied to $A_x$ and $R_x$, would give one over $\ps Vz$ through
$\tolt x$. Finally $(A_x)_K=\ofps x(FG)$ factors through width $r$, and the constant map
$\SB KX\to K$ sends it to a matrix with upper left block $a1_r$, so $\irk{\SB KX}{(A_x)_K}=r$ by
\cref{sec:facts}(c), (d).
\end{proof}

For $r\in\N$, a square matrix over $\SB VX$ whose inner rank exceeds $r$ has order at least $r+1$ by
\cref{sec:facts}(c), so the order $r+1$ in \cref{prop:obstruction} is the least possible for a
square matrix $Z$ with $\irk{\SB KX}{Z_K}=r<\irk{\SB VX}Z$.

Aouichaoui, Jones and Wang give two principal ideals of $\ps Vz$ whose intersection is not flat,
for a rank-one valuation whose value group is a proper dense subgroup of $\R$ \cite[v2,
Proposition~4.2 and Lemma~4.3, pp.~11--12]{AJW2026}, and for the valuation ring of a complete, not
spherically complete field with value group $\R$ \cite[v2, Theorem~5.5, p.~16]{AJW2026}.

\begin{proof}[Proof of \cref{thm:C}(i) and of the negative implications of \cref{thm:B}(i)]
If $P$ fails, then $\Fr2$ fails by the two necessity proofs, as $\Fr2$ implies $\Fr1$ (the paragraph
after \cref{def:fgi}), and \cref{prop:obstruction} for $r=2$ gives $C$ and $A$ with $CA=0$ and the
four properties of \cref{thm:C}(i), chosen before $X$ and $x$. For nonempty $X$ and $x\in X$, the
pair $T=C_x$, $Z=A_x$ has $TZ=\ofps x(CA)=0$, and as $\FlatKer(T)$ fails, $1+3>3$ and $3\ne2$,
the ring $\SB VX$ does not satisfy $\W2$, is not a Sylvester domain and fails $\Pres(v,X)$, and the
pair violates the three matrix tests of \cref{thm:B}(i). Conversely, if $\SB VX$ satisfies $\W2$
for a nonempty set $X$, then every $\Fr r$ holds, since otherwise \cref{prop:obstruction} would
give $C$ with $\FlatKer(C_x)$ failing for $x\in X$.
\end{proof}

\subsection{A rational example and indexed witnesses}

\Cref{rem:rational} specifies the coefficients of a $2\times2$ example in one variable, and
\cref{cor:explicit-witness} writes every failure of $\Fr r(I)$ into one row and one square matrix of
order $r+1$ over $\SB VX$.

\begin{remark}\label{rem:rational}
Let $K$ be a field, $v$ an additive valuation of $K$ with values in $\Q\cup\{\infty\}$ and valuation
ring $V$, $t\in V$ with $v(t)=1$, $\alpha$ an irrational real number with $0<\alpha<1$, and
$r,s\colon\N\to\R$ nonincreasing sequences with $r_n\to\alpha$ and $s_n\to1-\alpha$. Let
$f,g\in\ps Vz$ be such that for every $n$ there are $q,q'\in\Q$ with $v(f_n)=q$, $q=r_n$,
$v(g_n)=q'$ and $q'=s_n$. Then there is $h\in\ps Vz$ with $th=fg$ such that for every set $X$ and
every $x\in X$ the matrices
\[
A=\begin{pmatrix}\ofps x(t)&\ofps x(f)\\ \ofps x(g)&\ofps x(h)\end{pmatrix}\in\Mat{\SB VX}22,
\qquad
y=\begin{pmatrix}-\ofps x(f)\\ \ofps x(t)\end{pmatrix}\in\Mat{\SB VX}21
\]
satisfy $\irk{\SB VX}A=2$, $y\ne0$, $Ay=0$ and $\irk{\SB KX}{A_K}=1$.
\end{remark}

\begin{proof}
As $v(f_ig_j)\ge\alpha+(1-\alpha)=v(t)$, the series $h$ with $h_n=(fg)_n/t$ lies in $\ps Vz$. If
$a,b\in\ps Vz$ and $ab=t$, then $v(a_0)\le v(a_i)$ for all $i$: otherwise, for
$\varepsilon=(v(a_0)-v(a_i))/(i+1)$, the first indices $i_a$, $j_b$ minimizing $v(a_j)+\varepsilon j$
and $v(b_j)+\varepsilon j$, weights which tend to $\infty$, satisfy $i_a\ne0$, and $a_{i_a}b_{j_b}$ is the only summand of least value
in $(ab)_{i_a+j_b}=0$, since any other summand of equal weight would minimize both weights and one of
its two indices would precede the corresponding first minimizing index, their sum being fixed. Let
$\widetilde A=\bigl(\begin{smallmatrix}t&f\\g&h\end{smallmatrix}\bigr)$ over $\ps Vz$; a factorization
through width one gives $t=ab$, $f=ab'$, $g=a'b$, and with $p=v(a_0)$, $q=v(b_0)$
this claim for $ab$ and $ba$ gives $p+q=1$, $p\le v(f_n)=r_n$ and $q\le v(g_n)=s_n$ for all
$n$, so $\alpha=p\in\Q$, while width $0$ gives $t=0$. Hence $\irk{\ps Vz}{\widetilde A}=2$, and over
$\ps Kz$ we have $\widetilde A=\bigl(\begin{smallmatrix}1\\g/t\end{smallmatrix}\bigr)(t\ \ f)$ and
$\widetilde A(-f,t)^{\mathsf T}=0$. As in the last step of the proof of \cref{prop:obstruction},
$\tolt x\circ\ofps x=\mathrm{id}$ and $(\ofps x(c))_K=\ofps x(c)$ for every matrix $c$ over
$\ps Vz$, read over $\ps Kz$ on the right (\cref{sec:facts}(a)), with \cref{sec:facts}(d), applied
over $V$ and over $K$, carry both ranks to $\SB VX$ and $\SB KX$, and $y\ne0$ since $\ofps x$ is
injective.
\end{proof}

Jones's proof of \cite[Theorem~3.1, p.~8]{Jones2025} uses, for a rank-one valuation with proper dense
value group, a series whose coefficient valuations decrease to a real number outside the value group,
together with a constant whose value exceeds that real number, and Section~4 of the work of Aouichaoui, Jones and Wang
uses two reals outside the value group with sum in it and two series whose coefficient valuations
decrease to them \cite[v2, (11)--(14), p.~11]{AJW2026}.

\begin{corollary}\label{cor:explicit-witness}
Let $v$ be an additive valuation of a field $K$ with valuation ring $V$, let $X$ and $I$ be sets
with an injective map $I\to X$, and put $S=\SB VX$.
\begin{enumerate}[label=(\alph*)]
\item If $r\in\N$ and $\Fr r(I)$ fails, then $S$ does not satisfy $\W2$, $S$ is not a Sylvester
domain, $\Pres(v,X)$ fails, and there are $T\in\Mat S1{r+1}$ and $Z\in\Mat S{r+1}{r+1}$ such that
every entry $h$ of $T$ has $h_w=0$ for all words $w$ with $\abs w>1$, every entry $h$ of $Z$ has
$h_w=0$ for all words $w$ with $\abs w>2$, $TZ=0$, $\irk ST=1$, $\FlatKer(T)$ fails,
$\irk SZ=r+1$ and $\irk{\SB KX}{Z_K}=r$.
\item If $v$ is onto a totally ordered abelian group $\Gamma$, $I$ is nonempty and $\Ip I$ fails,
then $\Fr1(I)$ fails, so the conclusions of (a) hold with $r=1$, for $T\in\Mat S12$ and $Z\in\Mat S22$ with
$\irk SZ=2$ and $\irk{\SB KX}{Z_K}=1$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Write $x_i$ for the image of $i\in I$ in $X$. Let $\ell_i\in K^r$, $u_j\in V^r$ ($i,j\in I$) and
$a\in V$ with $a\ne0$ satisfy (i) to (iii) of \cref{def:fgi} for families indexed by $I$ while its
conclusion fails. Let $F\in\Mat{\SB KX}1r$ and $G\in\Mat{\SB KX}r1$ have the entries $F_k$ and $G_k$
with coefficient $\ell_{ik}$, respectively $u_{ik}$, at the one-letter word $x_i$ for every $i\in I$
and $0$ at all other words; as $i\mapsto x_i$ is injective, this defines them, and no finiteness
condition is involved. Their constants are $0$, and the entries of $aF$ and $G$ have all coefficients
in $V$. In $FG=\sum_kF_kG_k$ the cut formula gives a nonzero coefficient only at words $x_ix_j$, from
the cut between the two letters, and there it is $\sum_k\ell_{ik}u_{jk}=\ell_iu_j\in V$. So the
matrices
\[
\begin{pmatrix}-aF&a\end{pmatrix},\qquad
\begin{pmatrix}a1_r&G\\ aF&FG\end{pmatrix},\qquad
\begin{pmatrix}-G\\ a\end{pmatrix}
\]
over $\SB KX$ are $T_K$, $Z_K$ and $R_K$ for matrices $T$, $Z$ and $R$ over $S$; we apply
\cref{prop:block} to the injective ring map $S\to\SB KX$, $f\mapsto f_K$ (\cref{sec:facts}(a)).
Let $U\in\Mat S{r+1}l$ and $D\in\Mat Sl{r+1}$ satisfy $TU=0$, $Z=UD$ and $DR=0$, with
$U_{\mathrm{top}}$, $U_{\mathrm{bot}}$, $D_{\mathrm{left}}$, $D_{\mathrm{right}}$ as in
\cref{prop:block}(a), and let $P_0\in\Mat Vrl$ and $Q_0\in\Mat Vlr$ be the constants of
$U_{\mathrm{top}}$ and $D_{\mathrm{left}}$. By \cref{prop:block}(a),
$F(U_{\mathrm{top}})_K=(U_{\mathrm{bot}})_K$, $(D_{\mathrm{left}})_KG=a(D_{\mathrm{right}})_K$ and
$(U_{\mathrm{top}})_K(D_{\mathrm{left}})_K=a1_r$. As the constants of $F$ and $G$ vanish, the same
letters carry both families: the coefficient of the first identity at the word $x_i$ is
$\ell_iP_0=(U_{\mathrm{bot}})_{x_i}$, that of the second at $x_j$ is
$Q_0u_j=a(D_{\mathrm{right}})_{x_j}$, and the constant of the third is $P_0Q_0=a1_r$. Hence the
columns of $P_0$ lie in $V^r$, every $\ell_iP_0$ is integral, and
$u_j=a^{-1}P_0Q_0u_j=P_0(D_{\mathrm{right}})_{x_j}$ with $(D_{\mathrm{right}})_{x_j}\in V^l$: the
conclusion of \cref{def:fgi} holds for these families, which is false. So \cref{prop:block}(b)
applies: $TZ=0$, $\irk SZ=r+1$, $\irk{\SB KX}{Z_K}=r$, $\irk ST=1$, $\FlatKer(T)$ fails, and $S$ is
not a Sylvester domain and does not satisfy $\W2$; as $\irk SZ\ne\irk{\SB KX}{Z_K}$, $\Pres(v,X)$
fails. The entries of $T_K$ are $-aF_k$ and $a$, with no nonzero coefficient at words of length
greater than $1$, and those of $Z_K$ are $a$, $0$, $G_k$, $aF_k$ and $FG$, with none at words of
length greater than $2$; an entry of $T$ or $Z$ has the same zero coefficients as its image.

(b) Let $\alpha,\beta\colon I\to\Gamma$ have $\alpha_i\le\beta_j$ for all $i,j$ and no
$\gamma\in\Gamma$ between them, fix $o\in I$ and, $v$ being onto, choose $\ell_i,u_j,a\in K$ of
values $\alpha_o-\alpha_i$, $\beta_j-\alpha_o$ and $\beta_o-\alpha_o$. Then $a\ne0$, and $a$, $u_j$,
$\ell_iu_j$ and $a\ell_i$ have the values $\beta_o-\alpha_o$, $\beta_j-\alpha_o$, $\beta_j-\alpha_i$
and $\beta_o-\alpha_i$, all at least $0$, so these are data of \cref{def:fgi} for $r=1$ over $I$. If
$C_0,\dots,C_{m-1}\in V$ satisfied its conclusion, with $u_j=\sum_lC_ld_l$, some $C_l$ would be
nonzero as $u_o\ne0$, and for $C_{l_0}$ of least value, $\gamma=v(C_{l_0})+\alpha_o$ would satisfy
$\alpha_i\le\gamma\le\beta_j$ for all $i,j$. So $\Fr1(I)$ fails, and (a) applies with $r=1$.
\end{proof}

Consequently, if $v$ is an additive valuation of a field $K$ with valuation ring $V$ and $X$ is a set
such that $\SB VX$ satisfies $\W2$ or is a Sylvester domain or $\Pres(v,X)$ holds, then $\Fr r(I)$
holds for every set $I$ with an injective map $I\to X$ and every $r\in\N$, by
\cref{cor:explicit-witness}(a).

%% file: sections/lift.tex
Throughout this section $v$ is an additive valuation of a field $K$ with value group $\Gamma$ and
valuation ring $V$, $X$ is a set, and $A_K$ is as in \cref{sec:defs}. A series over $K$ is
\emph{integral} if its coefficients lie in $V$; integral matrices over $\SB KX$ are the images of
unique matrices over $\SB VX$ under the injective ring map $f\mapsto f_K$.
A column $u\in\SB KX^r=\Mat{\SB KX}r1$ has coefficient vectors $u_w\in K^r$, constant $u_{\ew}$ and,
for $a\in K$, the right multiple $ua$ with entries $u_ia$; for $\delta\in\Gamma$ a column $y$ over
$\SB KX$ is \emph{$\delta$-bounded} if every coefficient of every entry of $y$ has value at least
$\delta$. A matrix $P_*\in\Mat{\SB KX}mr$ is
\emph{injective} if $P_*u=0$ implies $u=0$, and $M(P_*)=\{u\in\SB KX^r:P_*u\text{ is integral}\}$.

\begin{proposition}\label{prop:factorization-criterion}
Say that $v$ \emph{admits integral factorization over} $X$ if for all $m,r,n\in\N$, every injective
$P_*\in\Mat{\SB KX}mr$ and all $h_0,\dots,h_{n-1}\in M(P_*)$ there are $G\in\Mat{\SB KX}rr$ and
$D_0,\dots,D_{n-1}\in\SB KX^r$ such that every column of $G$ lies in $M(P_*)$, $h_k=GD_k$ and every
entry $D_{kj}$ of $D_k$ is integral, and for every $g\in\SB KX^r$
\begin{equation*}\tag{$*$}\label{eq:star}
Gg=0\ \text{and}\ \bigl(g_j=0\text{ for every }j\in\nset r\text{ with }D_{kj}=0\text{ for all }k\bigr)
\ \Longrightarrow\ g=0.
\end{equation*}
\begin{enumerate}[label=(\alph*)]
\item If $v$ admits integral factorization over $X$, then $\Pres(v,X)$ and $\Sylv(\SB VX)$ hold and
$\SB VX$ satisfies $\W2$.
\item If $X\ne\varnothing$, $\Gamma\ne0$, $v$ is onto $\Gamma$ and $\SB VX$ satisfies $\W2$, then
$\Dim(\SB VX,2)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $A\in\Mat{\SB VX}ab$ and $\rho=\irk{\SB KX}{A_K}$, so $\rho\le\irk{\SB VX}A$ by
\cref{sec:facts}(d). By \cref{sec:facts}(c) and \cref{lem:field-complement}(c), $A_K=UW$ with $U$ injective of width
$\rho$, and the columns $h_t$ of $W$ lie in $M(U)$. For $G,D$ as above and $D'$ with the columns
$D_t$, $A_K=(UG)D'$ with integral factors, whose lifts factor $A$ through width $\rho$. This
is $\Pres(v,X)$, and with $1\ne0$ in $\SB VX$ and $\Sylv(\SB KX)$ (\cref{lem:field-complement}(b)) it
gives $\Sylv(\SB VX)$. For $\W2$ let $AZ=0$ and $ZR=0$. \Cref{prop:kernel-basis} over $K$ gives $U$
with $A_K U=0$, generating the kernel of $A_K$, with $U_{\ew}d=0\Rightarrow d=0$; so
$U$ is injective (\cref{lem:generation}(c)) and the columns of $Z_K$ are $Uf_t$ with
$f_t\in M(U)$. Take $G,D$ for $(f_t)$. From $ZR=0$, $UGD'\,R_K=0$, so $GD'\,R_K=0$ as $U$ is
injective; the columns of $D'\,R_K$ vanish in the rows where all $D_t$ vanish, so $D'\,R_K=0$ by
\eqref{eq:star}, and the lifts $U',D''$ of $UG,D'$ satisfy $AU'=0$, $Z=U'D''$ and $D''R=0$.

(b) Some $t\in K$ has $0<v(t)<\infty$; it is a nonzero nonunit of $V$, as $ts=1$ with $s\in V$ gives
$0=v(t)+v(s)>0$. For $x\in X$ the argument against $\W1$ in the paragraph on weak global dimension
in the proof of \cref{thm:A}, with $a=t$ and $A=[\,t\ \ x\,]$, uses only that $V$ is a commutative
domain; so $\W1$ fails, and $\W2$ gives $\Dim(\SB VX,2)$.
\end{proof}

\begin{lemma}\label{lem:leading}
Let $P_*\in\Mat{\SB KX}mr$, $j\in\nset r$ and $\delta\in\Gamma$. Let $H_j(\delta)$ be the set of the
$(u_j)_{\ew}$ over all $u\in\SB KX^r$ with $(u_i)_{\ew}=0$ for $i<j$ and $P_*u$ $\delta$-bounded; let $L_j$ be the set of the $(u_j)_{\ew}$ over all $u\in M(P_*)$ with
$(u_i)_{\ew}=0$ for $i<j$; and let $T_j=\{\delta\in\Gamma:v(a)=-\delta\text{ for some }a\in L_j\}$.
\begin{enumerate}[label=(\alph*)]
\item $H_j(\delta)$ is an additive subgroup of $K$, and $az\in H_j(\delta')$ for all $a\in K$,
$z\in H_j(\delta)$ and $\delta'\in\Gamma$ with $\delta'\le\delta+v(a)$.
\item If $P_*$ is injective, there are a finite set $F\subseteq\words X\times\nset m$ and $d\in K$,
$d\ne0$, such that $d(u_i)_{\ew}\in V$ for all $i\in\nset r$ and every $u\in\SB KX^r$ for which the
coefficient of $(P_*u)_l$ at $w$ lies in $V$ for all $(w,l)\in F$.
\item If $P_*$ is injective, $T_j$ is bounded above in $\Gamma$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Witnesses add, and if $u$ witnesses $z$, then $ua$ witnesses $az$.
(b) By \cref{lem:finite-observation}(b), $u_{\ew}=g(c)$ with $g$ $K$-linear and $c$ the coefficients of $P_*u$
at a finite $F$; let $d\ne0$ make every coordinate of every $d\,g(e_p)$ integral: take $d=1$ if
every coordinate is integral, including when there are no coordinates, and otherwise the inverse of
a coordinate of least value. (c) By (b), $v\ge-v(d)$ on $L_j$.
\end{proof}

\begin{lemma}\label{lem:simultaneous-lift}
Let $P_*\in\Mat{\SB KX}mr$ and $T\subseteq\Gamma$. The \emph{constant cosets over $T$ intersect} if for every $j\in\nset r$ and every $c\colon T\to K$ with
$c_\varepsilon-c_\delta\in H_j(\delta)$ whenever $\delta\le\varepsilon$ some $z\in K$ has
$z-c_\delta\in H_j(\delta)$ for all $\delta\in T$. For $y\in\SB KX^m$, $k\in\N$ and $d\in K^r$,
$(y,k,d)$ is \emph{approximable over $T$} if for every $\delta\in T$ some $u\in\SB KX^r$ has $y+P_*u$
$\delta$-bounded and $(u_i)_{\ew}=d_i$ for all $i\in\nset r$ with $i<k$.
\begin{enumerate}[label=(\alph*)]
\item If the constant cosets over $T$ intersect, $(y,k,d)$ is approximable over $T$ and $k\le r$,
then $(y,r,d')$ is approximable over $T$ for some $d'\in K^r$ with $d'_i=d_i$ for all $i<k$.
\item If the constant cosets over $T$ intersect and $(y,r,d)$ is approximable over $T$, then some
$u\in\SB KX^r$ has $u_{\ew}=d$ and $y+P_*u$ $\delta$-bounded for every $\delta\in T$.
\item If $j\in\nset r$ and the constant cosets over $T_j$ intersect, then some $\sigma\in\SB KX^r$ has
$(\sigma_i)_{\ew}=0$ for $i<j$, $(\sigma_j)_{\ew}=1$ and $\sigma a\in M(P_*)$ for every $a\in L_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) It suffices to pass from $k<r$ to $k+1$. For witnesses $u^\delta$ and $c_\delta=(u^\delta_k)_{\ew}$,
the column $u^\varepsilon-u^\delta$ shows $c_\varepsilon-c_\delta\in H_k(\delta)$ for
$\delta\le\varepsilon$. For a common point $z$ and witnesses $a^\delta$ of $z-c_\delta\in
H_k(\delta)$, the $u^\delta+a^\delta$ are witnesses with constant $z$ at $k$.
(b) For $x\in X$ and an approximable $(y,r,d)$ put $y^x=\rqt xy+(\rqt xP_*)\,d$. If $u_{\ew}=d$,
the quotient rule of \cref{lem:generation} gives $\rqt x(y+P_*u)=y^x+P_*\rqt xu$; so $(y^x,0,0)$ is
approximable with the witnesses $\rqt xu^\delta$, and by (a) so is $(y^x,r,d^x)$ for some $d^x\in K^r$,
chosen once for each approximable state and each letter. Let $u_w$ be the constants of the state
reached from $(y,d)$ by following these choices along the letters of $w$ from right to left. Then
$u_{\ew}=d$, the column so built at $(y^x,d^x)$ is $\rqt xu$, and induction on $\abs w$ with the
quotient identity reduces every coefficient of $y+P_*u$ to a constant $y'_{\ew}+(P_*)_{\ew}d'$ at an
approximable state $(y',d')$, which equals $(y'+P_*u^\delta)_{\ew}$ for every witness $u^\delta$ and
so has value at least $\delta$ for every $\delta\in T$.
(c) For $\delta\in T_j$, a witness of $a\in L_j$ with $v(a)=-\delta$, times $a^{-1}$, shows that
$(0,j+1,e_j)$ is approximable over $T_j$; (a) and (b) give $\sigma$, and $(P_*\sigma)a$ is integral
since $-v(a)\in T_j$ for $a\ne0$.
\end{proof}

\begin{lemma}\label{lem:bounded-cosets}
Assume $\Hv v$.
\begin{enumerate}[label=(\alph*)]
\item Let $J$ be a set, $c\colon J\to K$, and for each $j\in J$ let $H_j$ be an additive subgroup of
$K$ with $aH_j\subseteq H_j$ for all $a\in V$. If $c_j+H_j$ and $c_{j'}+H_{j'}$ meet for all
$j,j'\in J$, and either $H_j=0$ for all $j$ or some $a\ne0$ lies in every $H_j$, then some $z\in K$
has $z-c_j\in H_j$ for all $j\in J$.
\item If $v$ is onto $\Gamma$ and $T\subseteq\Gamma$ is bounded above, then the constant cosets over
$T$ intersect, for every $P_*\in\Mat{\SB KX}mr$.
\item If $v$ is onto $\Gamma$ and $P_*\in\Mat{\SB KX}mr$ is injective, then for every $j\in\nset r$ some
$\sigma$ has the three properties of \cref{lem:simultaneous-lift}(c).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Such subgroups are totally ordered, since $b\in H\setminus H'$ forces $v>v(b)$ on $H'$, and
meeting cosets are nested accordingly. Take $z=c_i$ if $H_i$ is least, and $z=0$ if
$J=\varnothing$. Otherwise a common $a\ne0$ exists and each $i$ has some $H_{j(i)}\subsetneq H_i$;
for $b_i\in H_i\setminus H_{j(i)}$ the ball $\ball{c_{j(i)}}{v(b_i)}$ contains $c_{j(i)}+H_{j(i)}$,
lies in $c_i+H_i$, and $v(b_i)<v(a)$. Any two of these balls share a point of their cosets, so they
form a chain, and $\Hv v$ gives a common point. (b) Apply (a) to the $H_j(\delta)$
(\cref{lem:leading}(a)): $c_{\max(\delta,\varepsilon)}$ lies in two cosets, and $bz$ lies in all
$H_j(\delta)$ if $0\ne z\in H_j(\delta_0)$, $\beta$ bounds $T$ and $v(b)=\beta-\delta_0$.
(c) Apply \cref{lem:leading}(c), part (b) and \cref{lem:simultaneous-lift}(c), in that order.
\end{proof}

We use two facts on cardinalities. For every $m\in\N$ the set $(\nset m\times\words X)\sqcup\{\ast\}$
is the image of a map from $\N\sqcup X$, since pairs can be coded by words over the infinite set
$\N\sqcup X$, which has as many words as letters. If $X$ is countable, then $\Ip\N$ implies $\IX$, by
pulling back along a surjection $\N\to\N\sqcup X$.

\begin{lemma}\label{lem:intermediate}
\begin{enumerate}[label=(\alph*)]
\item Assume that $v$ is onto $\Gamma$. Let $A,B$ be sets, $A_\ast=A\sqcup\{\ast\}$, $B_\ast=B\sqcup\{\ast\}$, and assume that for all
$\alpha\colon A_\ast\to\Gamma$ and $\beta\colon B_\ast\to\Gamma$ with $\alpha_s\le\beta_t$ for all
$s,t$ some $\gamma\in\Gamma$ has $\alpha_s\le\gamma\le\beta_t$ for all $s,t$. Let $p\colon A\to K$,
$f\colon B\to K$, $\lambda\in\Gamma$ and $g\in K$, $g\ne0$, be such that for every
$b\in\{g\}\cup f(B)$ we have $\lambda\le v(b)$ and $p_ib\in V$ for every $i\in A$. Then some $a\in K$, $a\ne0$,
has $p_ia\in V$ for all $i\in A$ and $v(a)\le v(f_t)$ for all $t\in B$.
\item Assume that $v$ is onto $\Gamma$ and $\IX$, let $P_*\in\Mat{\SB KX}mr$ be injective, $j\in\nset r$ with $L_j\ne\{0\}$, $\sigma$
with the three properties of \cref{lem:simultaneous-lift}(c), $n\in\N$ and
$f\colon\nset n\times\words X\to L_j$. Then some $a\in L_j$, $a\ne0$, has $v(a)\le v(f_t)$ for all
$t$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Interpolate between $\alpha_i=-v(p_i)$ ($p_i\ne0$), $\alpha_i=\lambda$ (otherwise, and at $\ast$)
and $\beta_t=v(f_t)$ ($f_t\ne0$), $\beta_t=v(g)$ (otherwise, and at $\ast$), and take $a$ with
$v(a)=\gamma$. (b) By the facts on cardinalities before the lemma, $(\nset m\times\words X)_\ast$ and
$(\nset n\times\words X)_\ast$ are images of $\N\sqcup X$, so $\IX$ gives the hypothesis of (a). Apply (a)
to the coefficients $p_{(l,w)}$ of $(P_*\sigma)_l$, to $f$, to $0\ne g\in L_j$ and to a lower bound
$\lambda$ of $v$ on $L_j$ (\cref{lem:leading}(b)), using $\sigma b\in M(P_*)$ for $b\in L_j$; then
$\sigma a\in M(P_*)$ gives $a\in L_j$.
\end{proof}

\begin{proposition}\label{prop:bounded-factorization}
If $\Hv v$ and $\IX$ hold and $v$ is onto $\Gamma$, then $v$ admits integral factorization over $X$.
\end{proposition}

\begin{proof}
Let $P_*$ be injective and $h_k\in M(P_*)$. Choose $\sigma_j$ by \cref{lem:bounded-cosets}(c) and let $S$
have the columns $\sigma_j$; $S_{\ew}$ is lower triangular with diagonal $1$. For $y\in M(P_*)$, subtracting
successively $\sigma_jb_j$, with $b_j\in L_j$ the current $j$-th constant, leaves $y-Sd\in M(P_*)$ with
zero constant, so $\rqt x(y-Sd)\in M(P_*)$ by \cref{lem:generation}(a). \Cref{lem:generation}(b) with
$Q=L_0\times\dots\times L_{r-1}$ then gives $h_k=Sf_k$ with every coefficient of $f_{kj}$ in $L_j$. If
$L_j\ne\{0\}$, \cref{lem:intermediate}(b) gives $0\ne a_j\in L_j$ of value at most that of every
coefficient of the $f_{kj}$; if $L_j=\{0\}$, then $f_{kj}=0$ and $a_j=0$. Let $G$ have the columns
$\sigma_ja_j\in M(P_*)$ and $D_{kj}=f_{kj}a_j^{-1}$, or $0$ if $a_j=0$; then $h_k=GD_k$ with integral
$D_{kj}$. If $Gg=0$, the column $(a_jg_j)_j$ is killed by $S$, hence zero by \cref{lem:generation}(c)
as $\det S_{\ew}=1$; so $g_j=0$ if $a_j\ne0$, and the support hypothesis gives $g_j=0$ if $a_j=0$.
\end{proof}

%% file: sections/residue.tex
Throughout, $K$ is a field with an additive valuation $v$ into $\Gamma$ and valuation ring $V$, $X$
is a set, $P_*\in\Mat{\SB KX}mr$, and $M$, $H_j(\delta)$, $L_j$, $T_j$ are formed from $P_*$ as in
\cref{lem:leading}. For a column $g$ of series, $v(g)\ge\delta$ means that all coefficients of
its entries have value at least $\delta$. A \emph{normalized lift} of $L_j$ is a column
$\sigma\in\Mat{\SB KX}r1$ with $(\sigma_i)_{\ew}=0$ for $i<j$, $(\sigma_j)_{\ew}=1$ and $\sigma a\in M$
for all $a\in L_j$.

\begin{lemma}\label{lem:residue-detection}
Let $W$ be a subring of $K$, $k$ a field and $\psi\colon W\to k$ a ring map. A series over $K$ is
\emph{$W$-integral} if its coefficients lie in $W$; for such a series $g$ let $\bar g$ be the series
over $k$ with coefficients $\psi(g_w)$, and apply both entrywise to columns. Let $M'$ be the set of
the $\overline{P_*y}$ over all $y\in\SB KX^r$ with $P_*y$ $W$-integral, and $T'$ the set of $h\in M'$
with $h_{\ew}=0$ and $\rqt xh\in M'$ for all $x\in X$.
\begin{enumerate}[label=(\alph*)]
\item If $V\subseteq W$ and $\psi$ is surjective, there is a finite $F\subseteq\words X$ such that
every $h\in M'$ with $h_w=0$ for all $w\in F$ lies in $T'$.
\item Every $h\in T'$ is $\overline{P_*y}$ for some $y\in\SB KX^r$ with $y_{\ew}=0$ and $P_*y$
$W$-integral.
\end{enumerate}
\end{lemma}

\begin{proof}
(b) Choose $y^x$ with $\overline{P_*y^x}=\rqt xh$, and let $y_{\ew}=0$ and $(y_i)_{wx}=(y^x_i)_w$,
so $\rqt xy=y^x$. The quotient rule of \cref{lem:generation} gives
$\rqt x(P_*y)=P_*\rqt xy+\rqt x(P_*)y_{\ew}=P_*y^x$, so $P_*y$ is $W$-integral, and $\overline{P_*y}$
and $h$ agree in the constant and all right quotients.

(a) Reduction commutes with sums and products of $W$-integral series, and every series over $k$
is some $\bar g$. So $M'$ is closed under sums and right multiplication by series over $k$, $T'$
under sums and right multiplication by $k$, and $\overline{P_*y}\in T'$ if $y_{\ew}=0$, by the quotient
rule. First, if $h_1,\dots,h_l\in M'$ with $l>r$, lift them to $y^t$ and take
$\sum_t\mu_ty^t_{\ew}=0$ with $\mu\ne0$, divided by a $\mu_{t_1}$ of least value so that $\mu_t\in V$
and $\mu_{t_1}=1$; then $\sum_th_t\psi(\mu_t)=\overline{P_*\sum_ty^t\mu_t}\in T'$. Second, call
$u_1,\dots,u_l\in M'$ independent modulo $T'$ if $\sum_tu_tc_t\in T'$ with $c\in k^l$ forces $c=0$; by
the first step $l\le r$, so take such a family with $l$ maximal, as columns of $U\in\Mat{\SB kX}ml$.
For $z\in M'$ maximality gives $(e,c)\ne0$ in $k\times k^l$ with $ze+\sum_tu_tc_t\in T'$, and
$e\ne0$ by independence; for $d_t=-c_t/e$ we get $z-Ud\in T'$, so $z_{\ew}=U_{\ew}d$ and
$\rqt x(z-Ud)\in M'$, and the recursion of \cref{lem:generation} writes $z=Uf$. Third, if
$g_{\ew}=0$ then $Ug\in M'$, $(Ug)_{\ew}=0$ and $\rqt x(Ug)=U\rqt xg$, so $Ug\in T'$. If $Uf=0$, then
$Uf_{\ew}=U(f_{\ew}-f)\in T'$ gives $f_{\ew}=0$, then $U\rqt xf=0$, and by induction on length $f=0$.
By \cref{lem:finite-observation}(b) some finite $F$ has $f_{\ew}=0$ whenever $Uf$ vanishes on $F$; if
$h=Uf\in M'$ vanishes on $F$, then $h\in T'$ by the third step.
\end{proof}

\begin{lemma}\label{lem:coarsening}
Let $D\le\Gamma$ be a subgroup containing some $d>0$, let $j\in\nset r$ and $a\in K$. Suppose that
for every $\delta\in D$ there is $u\in\Mat{\SB KX}r1$ with $v(P_*u)\ge\delta$, $(u_i)_{\ew}=0$ for
$i<j$ and $(u_j)_{\ew}=a$. Then some $u$ with these constants has $v(P_*u)\ge\delta$ for every
$\delta\in D$.
\end{lemma}
\begin{proof}
\textit{The coarsening.} Let $W$ be the set of $x\in K$ with $v(x)\ge\delta$ for some
$\delta\in D$, and $\mathfrak m$ the set of $x\in W$ with $v(x)>\delta$ for all $\delta\in D$. Then $W$
is a subring containing $V$ and $\mathfrak m$ is an ideal: $v(x)\ge\gamma\in D$ and
$v(y)>\delta-\gamma$ give $v(xy)>\delta$. It is maximal, since $x\in W\setminus\mathfrak m$ has
$v(x)\le\delta\in D$, so $x^{-1}\in W$. Let $\psi\colon W\to k=W/\mathfrak m$ be the quotient map, and
form $M'$, $T'$ as in \cref{lem:residue-detection}.

\par\smallskip\noindent\textit{Finitely many coefficients.} Call $u$ \emph{admissible} if $(u_i)_{\ew}=0$
for $i<j$ and $(u_j)_{\ew}=a$; $(P_*u)_p$ is the coefficient at $w$ of entry $i$, for $p=(i,w)$.
By induction on finite $E\subseteq\nset m\times\words X$: for every $\delta\in D$ some admissible
$u$ has $v(P_*u)\ge\delta$ and $v((P_*u)_p)\ge\gamma$ for all $p\in E$, $\gamma\in D$. For
$E=\varnothing$ this is the hypothesis. Let $u$ serve for $E$ and $\delta$, and let $p\notin E$. If the
coefficient $x=(P_*u)_p$ already satisfies $v(x)\ge\gamma$ for every $\gamma\in D$, retain $u$.
Otherwise choose $\gamma\in D$ with $v(x)<\gamma$; then $\delta<\gamma$. Take $y$ for $E$ and $\gamma$
and $b=(P_*y)_p$, so $v(x)<v(b)$, hence $x-b\ne0$ and $c=-b/(x-b)\in V$. Then $z=y+(u-y)c$ is
admissible, has $(P_*z)_p=b+(x-b)c=0$, and each coefficient $b'+(a'-b')c$ of $P_*z$ has value at least
$\varepsilon$ when $v(a'),v(b')\ge\varepsilon$; so $z$ serves for $E\cup\{p\}$ and $\delta$.

\par\smallskip\noindent\textit{Conclusion.} Take $F$ from \cref{lem:residue-detection}(a), and $u$
from the previous step for $E=\nset m\times F$ and $\delta=0$. Then $P_*u$ is $W$-integral, and on $F$
its coefficients have values at least $\delta+d>\delta$ for every $\delta\in D$, so
$h=\overline{P_*u}$ vanishes on $F$ and lies in $T'$. With $y$ from
\cref{lem:residue-detection}(b), $u-y$ is admissible and the coefficients of $P_*(u-y)$ lie in $W$
with residue $0$, hence in $\mathfrak m$.
\end{proof}

\begin{proposition}\label{prop:countable-cofinal}
Let $v$ be onto $\Gamma$ and $j\in\nset r$.\label{cor:coset-lift}
\begin{enumerate}[label=(\alph*)]
\item If there are a subgroup $D\le\Gamma$ and $\eta\in\Gamma$ such that for every $\delta\in D$ some
$t\in T_j$ has $\eta+\delta\le t$, and every $t\in T_j$ has $t\le\eta+\delta$ for some $\delta\in D$,
then $L_j$ has a normalized lift.
\item If $\Ip\N$ and $\Nv v$ hold, $P_*u=0$ implies $u=0$ for every $u\in\Mat{\SB KX}r1$, and
$s\colon\N\to T_j$ is such that every $t\in T_j$ has $t\le s_n$ for some $n$, then $L_j$ has a
normalized lift.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Choose $\tau\in K^\times$ with $v(\tau)=-\eta$. For $\delta\in D$ choose $t\in T_j$ with
$\eta+\delta\le t$, so that some $b\in L_j$ has $v(b)=-t\le-\eta-\delta$, and a witness $y\in M$ of
$b$, with $(y_i)_\ew=0$ for $i<j$ and $(y_j)_\ew=b$. The input $u=y\tau b^{-1}$ has $(u_i)_\ew=0$ for
$i<j$ and $(u_j)_\ew=\tau$, while $v(P_*u)\ge v(\tau b^{-1})\ge\delta$, as $P_*y$ is integral.
\Cref{lem:coarsening} gives one such input $u$ with $v(P_*u)\ge\delta$ for every $\delta\in D$ when
$D\ne0$, since then $D$ contains some $d>0$; for $D=0$ the input for $\delta=0$ serves. Put
$\sigma=u\tau^{-1}$, which has $(\sigma_i)_\ew=0$ for $i<j$ and $(\sigma_j)_\ew=1$. For
$a\in L_j\setminus\{0\}$ choose $\delta\in D$ with $-v(a)\le\eta+\delta$. Then
$v(P_*\sigma a)\ge\delta+\eta+v(a)\ge0$, so $\sigma a\in M$, as required; for $a=0$ this is clear.

(b) If the cosets of \cref{lem:simultaneous-lift} intersect for $T=T_j$, that lemma applies. Otherwise,
as $T$ is bounded above by \cref{lem:leading}(c), we verify the hypothesis of (a). Take $i$ and $c\colon T\to K$ with
$c_\varepsilon-c_\delta\in H_i(\delta)$ for $\delta\le\varepsilon$ and no $z$ with
$z-c_\delta\in H_i(\delta)$ for all $\delta$. Each $H_i(\delta)$ is a $V$-submodule, decreasing in
$\delta$; for such $H$, $y\in H\not\ni x$ implies $v(x)<v(y)$.

For $\delta\in T$ and $n$ there is $\varepsilon\ge\delta,s_n$ in $T$ with
$c_\delta-c_\varepsilon\notin H_i(\varepsilon)$: as $c_\delta$ is not a common point, some $\beta$ has $c_\delta-c_\beta\notin H_i(\beta)$; take
$\varepsilon=\max(\delta,s_n,\beta)$ and use $H_i(\varepsilon)\subseteq H_i(\beta)$ and
$c_\varepsilon-c_\beta\in H_i(\beta)$. Iterating from $t_0=s_0$ gives a nondecreasing cofinal $t_n$
with $z_n=c_{t_n}$ and $z_n-z_{n+1}\in H_i(t_n)\setminus H_i(t_{n+1})$; let
$\rho_n=v(z_n-z_{n+1})\in\Gamma$. If $x\notin H_i(\delta)$, $y\in H_i(\varepsilon)$ and
$v(b)=\delta-\varepsilon$, then $by\in H_i(\delta)$ by \cref{lem:leading}, so
$v(x)-\delta<v(y)-\varepsilon$. Hence $\rho_n-t_{n+1}<\rho_m-t_m$ for all $n,m$, and $\Ip\N$ gives
$\gamma$ with
\[
t_n+\gamma\le\rho_n\le t_{n+1}+\gamma\qquad(n\in\N).
\]
The balls $\ball{z_n}{\rho_n}$ lie in $z_n+H_i(t_n)$ and contain $z_{n+1}+H_i(t_{n+1})$, so they
decrease; a common point $x$ would have $x-c_\delta\in H_i(\delta)$ for all $\delta$ (pass through
$t_n\ge\delta$), and the thresholds are bounded above as $T$ is. So $\Nv v$ gives $D$, $\eta$, $N$.
For $d\in D$ some $n$ has $\eta+d\le\rho_n\le t_{n+1}+\gamma$, so $(\eta-\gamma)+d\le t_{n+1}$. For $t\in T$ take $n$ with $t\le t_n$ and put
$n'=\max(n,N)$; as $\rho$ is nondecreasing, $t\le\rho_{n'}-\gamma$ with $\rho_{n'}-\eta\in D$. So
$\eta-\gamma$ and $D$ satisfy the hypothesis of (a).
\end{proof}

\begin{corollary}\label{lem:common-divisor}
Let $X$ be countable and $v$ onto $\Gamma$, assume $\Ip\N$ and $\Nv v$, suppose that $P_*u=0$
implies $u=0$ for every $u\in\Mat{\SB KX}r1$, and let $j\in\nset r$ with $L_j\ne\{0\}$, $n\in\N$ and
let $f\colon\nset n\times\words X\to K$ take values in $L_j$. Then some $a\in L_j$ with $a\ne0$ has
$v(a)\le v(f_t)$ for every $t$.
\end{corollary}
\begin{proof}
Otherwise every $0\ne a\in L_j$ has some $f_t$ with $v(f_t)<v(a)$, so the countably many $-v(f_t)$
with $f_t\ne0$, padded by $-v(g)$ for a fixed $0\ne g\in L_j$, are cofinal in $T_j$, and
\cref{prop:countable-cofinal}(b) gives a normalized lift. As $X$ is countable, $\Ip\N$ gives $\IX$ by the
facts on cardinalities before \cref{lem:intermediate}, and part (b) of that lemma gives a nonzero
common divisor in $L_j$, a contradiction.
\end{proof}

%% file: sections/order.tex
This subsection closes the proof of \cref{thm:B}. Without $\Hv v$ the constant left by the
elimination of \cref{prop:bounded-factorization} depends on the lift chosen, so every use of a lift
gets its own time, and the times are identified at the end.

\paragraph{Lifts and their order.}
Fix a field $K$ with an additive valuation $v$ and valuation ring $V$, a set $X$ and
$P_*\in\Mat{\SB KX}mr$, with $M$, $L_j$, $T_j$ as in \cref{lem:leading}. A column $s\in\SB KX^r$
is \emph{normalized at $j$} if $(s_i)_\ew=0$ for $i<j$ and $(s_j)_\ew=1$; it \emph{lifts} $a\in K$
at $j$ if moreover $sa\in M$; and $j$ has a \emph{common lift} if some $s$ normalized at $j$ has
$sa\in M$ for all $a\in L_j$. A lift of $a\ne0$ lifts every $b$ with $v(a)\le v(b)$, as $b/a\in V$;
a nonzero $a\in L_j$ witnessed by $u\in M$ is lifted by $ua^{-1}$; if $L_j=\{0\}$, the $j$-th unit
column is a common lift, so an index without common lift has $L_j\ne\{0\}$. For $T\subseteq\Gamma$
let $\tau(T)=\{\gamma:T+\gamma\subseteq T\}$ be the monoid of translations preserving $T$ by
inclusion; its group of invertible elements is $\tau(T)\cap-\tau(T)$. Put $j\preceq i$ if
$\tau(T_j)\subseteq\tau(T_i)$. If $v$ is onto $\Gamma$, the $T_j$ and hence the $\tau(T_j)$ are
lower sets, as $L_j$ is a $V$-module, so $\preceq$ is a total preorder.

\paragraph{Lift families and eventual properties.}
A \emph{lift family} is a family $x=(x_i(n))$ of columns indexed by $i\in\nset r$ and times
$n\in\N$; $x[i\mapsto s]$ replaces $x_i$ by a sequence $s$. Given columns $b_i$, a list $l$ of
indices and a property $p$ of lift families, $E_l\,p$ is defined recursively: $E_\varnothing\,p$ if
$p$ holds at $x_i(n)=b_i$, and $E_{i::l}\,p$ if some nonzero $a\in L_i$ has
$E_l\,(x\mapsto p(x[i\mapsto s]))$ for every sequence $s$ of lifts of $a$ at $i$.

For two distinct indices, $E_{(i,k)}\,p$ says: some nonzero $a\in L_i$ has the property that for every
sequence $s$ of lifts of $a$ at $i$ some nonzero $a'\in L_k$, which may depend on $s$, has the
property that for every sequence $s'$ of lifts of $a'$ at $k$ the property $p$ holds at the family
with $x_i=s$, $x_k=s'$ and $x_j(n)=b_j$ for $j\ne i,k$. So the quantifiers alternate along the list,
the witness at a later index is chosen after the whole sequence at every earlier index is fixed, and
a sequence of lifts may change with the time.

\begin{lemma}\label{lem:iterated-choice}
\begin{enumerate}[label=(\alph*)]
\item If $v$ is onto $\Gamma$, there are columns $b_i$ normalized at $i$ and a list $l$ of indices
without common lift, with $i\preceq k$ whenever $i$ precedes $k$ in $l$, such that for every $i$
and $a\in L_i$, $b_ia\in M$ or $i\in l$.
\item If $E_l\,p$ and $p$ implies $q$, then $E_l\,q$; if $E_l\,p$ and $E_l\,q$, then
$E_l\,(p\wedge q)$.
\item If no index in $l$ has a common lift, then $E_l\,p$ for every $p$ that holds at all lift
families, and, if each $b_j$ is normalized at $j$, $E_l$ holds for the property that every
$x_j(n)$ is normalized at $j$.
\item Let $v$ be onto $\Gamma$ with $\Ip\N$ and $\Nv v$, let $X$ be countable and nonempty, let
$P_*u=0$ imply $u=0$, and let $(p_\iota)_{\iota\in I}$ be properties with $I$ countable and
nonempty and $E_l\,p_\iota$ for every $\iota$. Then there are columns $\sigma_j$ such that every
$p_\iota$ holds at $x_j(n)=\sigma_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For each $i$ take as $b_i$ a common lift if $i$ has one, and otherwise a lift of a nonzero
element of $L_i$. Let $l$ list exactly the indices at which no common lift exists, in increasing
preorder. If $a\in L_i$ and $i\notin l$, then $b_ia\in M$.

(b) Induction on $l$; for $l$ empty both assertions hold at the base family. At a head $i$ the first
assertion keeps the witness and applies the induction hypothesis for each sequence $s$. For the
second, let $a$ and $a'$ be the witnesses for $p$ and $q$ and take the one of smaller value, say $a$;
every sequence of lifts of $a$ is a sequence of lifts of $a'$, so the induction hypothesis applies to
$p(x[i\mapsto s])$ and $q(x[i\mapsto s])$ on the tail.

(c) Induction on $l$, taking at the head $i$ any nonzero element $a$ of $L_i$, which exists as $i$
has no common lift. Lifts of $a$ at $i$ are normalized at $i$, and the columns at the other indices
are normalized by the induction hypothesis.

(d) Induction on $l$, for all countable families of properties at once; for $l$ empty take
$\sigma_j=b_j$. At a head $i$ with tail $l'$ choose for each $\iota$ a witness $a_\iota$ and a
surjection $s\colon\N\to I$. \Cref{lem:common-divisor}, applied to $(0,w)\mapsto a_{s(\abs w)}$ on
$\nset1\times\words X$, gives a nonzero $b\in L_i$ with $v(b)\le v(a_{s(\abs w)})$ for all $w$, so,
using the words $y^n$ for a letter $y\in X$, $v(b)\le v(a_\iota)$ for every $\iota$. A lift $z$ of $b$
at $i$ lifts every $a_\iota$, so the constant sequence $z$ gives $E_{l'}$ for every property
$p_\iota(x[i\mapsto z])$. The induction hypothesis gives columns at which all of them hold; replace
the column at $i$ by $z$.
\end{proof}

A function $f$ from lift families to $K$ is \emph{separately affine below $N\in\N$} if $f(x)=f(y)$
whenever $x_i(n)=y_i(n)$ for all $i$ and $n<N$, and
$f(x[i\mapsto s+c(t-s)])=f(x[i\mapsto s])+c\bigl(f(x[i\mapsto t])-f(x[i\mapsto s])\bigr)$ for all
$i$, $x$, $c\in K$ and sequences $s,t$ that agree at all times but one. Constants are separately
affine below every $N$, differences of separately affine functions are separately affine, a function
separately affine below $N$ is so below $N+1$, and it stays so when one sequence $x_i$ is replaced
by a fixed sequence. If $f$ is separately affine below $N$, then so is the product of a coefficient
of $x_j(N)$ with $f$ below $N+1$: a change at the time $N$ changes only the first factor, affinely,
and a change at a time $n<N$ changes only $f$.

\begin{proposition}\label{prop:uniform-bound}
Let $v$ be onto $\Gamma$, let $b_i$ be columns, $l$ a list of indices none of which has a common
lift, $f$ separately affine below some $N$, and $j$ an index with $E_l\,(f(x)\in L_j)$.
\begin{enumerate}[label=(\alph*)]
\item If $j$ has no common lift and $j\preceq i$ for all $i$ in $l$, then some nonzero $d\in L_j$
has $E_l\,(v(d)\le v(f(x)))$.
\item If $i\preceq k$ whenever $i$ precedes $k$ in $l$, and $b_ja\in M$ or $j\in l$ for every
$a\in L_j$, then $E_l\,(x_j(n)f(x)\in M)$ for every $n\in\N$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Induction on $l$. For $l$ empty take $d=f(x)$ at the base family if this is nonzero, and
otherwise any nonzero element of $L_j$, which exists as $j$ has no common lift. Let $l=i::l'$ with head witness $a$.

First, some nonzero $b\in L_i$ and $d_1\in L_j$ have $v(b)\le v(a)$ and $v(d_1)\le v((a/b)y)$ for
all $y\in L_j$. Indeed, as $i$ has no common lift, by \cref{prop:countable-cofinal}(a) no subgroup
$D$ and $\eta\in\Gamma$ satisfy its hypothesis for $T_i$. The set $\tau(T_i)$ contains $0$, is
closed under addition and, $T_i$ being a lower set, contains every nonpositive element of $\Gamma$;
so $D=\tau(T_i)\cap-\tau(T_i)$ is a subgroup of $\Gamma$ that contains every nonnegative element of
$\tau(T_i)$. Put $\eta=-v(a)\in T_i$. If every $\beta\in T_i$ with $\beta\ge\eta$ had
$\beta-\eta\in\tau(T_i)$, then these differences would lie in $D$, and $\eta$ and $D$ would satisfy
that hypothesis: $\eta+\delta\in T_i$ for $\delta\in D$, and every $\beta\in T_i$ is at most $\eta$
or equal to $\eta+(\beta-\eta)$ with $\beta-\eta\in D$. So
some such $\beta=-v(b)$ has $\gamma=v(a/b)\notin\tau(T_i)\supseteq\tau(T_j)$, that is,
$t+\gamma\notin T_j$ for some $t=-v(d_1)\in T_j$; as $T_j$ is a lower set containing $-v(y)$ for
$0\ne y\in L_j$, $v((a/b)y)<v(d_1)$ is impossible.

Let $z$ lift $b$ at $i$. The constant sequence $s=z$ lifts $a$, the function $x\mapsto
f(x[i\mapsto s])$ is separately affine below $N$, and the induction hypothesis for it on $l'$ gives
a nonzero $d_2\in L_j$ with $E_{l'}\,(v(d_2)\le v(f(x[i\mapsto s])))$. Let $d$ be the one of
$d_1,d_2$ of smaller value; we prove the head condition with witness $b$. Let $t$ be a sequence of
lifts of $b$, and let $z_k$ agree with $t$ below time $k$ and with $s$ elsewhere. We show
$E_{l'}\,(v(d)\le v(f(x[i\mapsto z_k])))$ by induction on $k\le N$; for $k=0$ this is the choice
of $d_2$. The sequence $u=z_k+(b/a)(z_{k+1}-z_k)$ is normalized at $i$ at every time, as $z_k$ and
$z_{k+1}$ are, and lifts $a$, as $ua=(z_kb)(a/b)+(z_{k+1}-z_k)b$; so does $z_k$. The functions
substituted with $u$ and $z_k$ lie in $L_j$ eventually on $l'$, together by
\cref{lem:iterated-choice}(b), and so does their difference, which by separate affinity is
$(b/a)\bigl(f(x[i\mapsto z_{k+1}])-f(x[i\mapsto z_k])\bigr)$. So the choice of $d_1$ bounds the
valuation of the unscaled difference below by $v(d_1)\ge v(d)$ eventually on $l'$, and with the
bound for $z_k$ this is the case $k+1$. Finally $z_N$ agrees with $t$ below $N$, so
$f(x[i\mapsto z_N])=f(x[i\mapsto t])$.

(b) Induction on $l$. For $l$ empty, $j\notin l$ and $x_j(n)=b_j$, so $b_jf(x)\in M$. At a head
$i\ne j$ keep the witness $a$ of the hypothesis. For each permitted sequence $s$ at $i$, apply the
induction hypothesis to $f(x[i\mapsto s])$ on the tail; fixing the $i$-th sequence preserves
separate affinity, and as $i\ne j$ the column $x_j(n)$ and the hypothesis on $b_j$ are unchanged.
At the head $j$, which has no common lift and
precedes the whole list, (a) gives a nonzero $d\in L_j$ with $E_l\,(v(d)\le v(f(x)))$, with some
head witness $a$; let $b$ be the one of $a,d$ of smaller value. Every sequence $t$ of lifts of $b$
lifts $a$, so eventually on the tail $v(b)\le v(d)\le v(f(x))$, and then $f(x)/b\in V$ and
$x_j(n)f(x)=(t(n)b)(f(x)/b)\in M$.
\end{proof}

\begin{theorem}\label{thm:countable-factorization}
Let $v$ be onto $\Gamma$ with $\Ip\N$ and $\Nv v$, and let $X$ be nonempty and countable. Let
$m,r,q\in\N$, let $P_*\in\Mat{\SB KX}mr$ have $P_*u=0$ only for $u=0$, and let
$h_0,\dots,h_{q-1}\in M$, formed with this $P_*$. Then there are $G\in\Mat{\SB KX}rr$ with columns in $M$ and
$D_0,\dots,D_{q-1}\in\SB KX^r$ with coefficients in $V$ such that $h_k=GD_k$ for every $k$ and
every $g\in\SB KX^r$ with $Gg=0$ and $g_j=0$ for each $j$ with $D_{kj}=0$ for all $k$ is zero, as
in \eqref{eq:star}.
\end{theorem}

\begin{proof}
Fix $b_i$ and $l$ as in \cref{lem:iterated-choice}(a); all eventual statements below refer to them.

\par\smallskip\noindent\textit{Step 1: elimination of one column.} For a lift family $x$,
$n\in\N$ and $y\in\SB KX^r$ put $y^{(0)}=y$ and $y^{(k+1)}=y^{(k)}-x_k(n+k)\,(y^{(k)}_k)_\ew$ for
$k<r$, so that coordinate $k$ uses the time $n+k$. Say that $x$ \emph{eliminates $y$ from $n$ to
$k$} if $y^{(k)}\in M$, $(y^{(k)}_i)_\ew=0$ for $i<k$, and $y^{(k)}=y-\sum_jx_j(n+j)d_j$ with
$d_j\in L_j$, $x_j(n+j)d_j\in M$ for all $j$ and $d_j=0$ for $j\ge k$. Let $y=y(x)$ depend on the
lift family. If the coefficients of $y(x)$ are separately affine below $n$, those of $y^{(k)}$ are
separately affine below $n+k$: by induction on $k$, the constant $(y^{(k)}_k)_\ew$ is separately
affine below $n+k$, its product with a coefficient of $x_k(n+k)$ is separately affine below
$n+k+1$, and so is the difference $y^{(k+1)}$. If moreover $E_l\,(y(x)\in M)$, then $E_l$ holds for
``$x$ eliminates $y(x)$ from $n$ to $k$'' for all $k\le r$, by induction on $k$. For $k=0$ take all
$d_j=0$. Given the case $k<r$, the constant $c(x)=(y^{(k)}_k)_\ew$ lies eventually in $L_k$, as
$y^{(k)}\in M$ has zero constants at the coordinates $i<k$, so \cref{prop:uniform-bound}(b), for
$f=c$, the index $k$ and the time $n+k$, gives $E_l\,(x_k(n+k)c(x)\in M)$; by
\cref{lem:iterated-choice}(c), $x_k(n+k)$ is eventually normalized at $k$. By
\cref{lem:iterated-choice}(b) both hold eventually together, and then subtracting $x_k(n+k)c(x)$
keeps $M$, keeps the zero constants at $i<k$, kills the constant at $k$ and replaces $d_k=0$ by
$c(x)$.

\par\smallskip\noindent\textit{Step 2: residuals along words.} For $y\in M$ put $R_\ew(x)=y$, and
let $R_{aw}(x)$ be $\rqt a$ of the $r$-fold elimination of $R_w(x)$ from the time $r\abs w$. By
induction on $w$ the coefficients of $R_w(x)$ are separately affine below $r\abs w$, by Step 1 and
since $\rqt a$ acts on coefficients, and $E_l$ holds for ``$x$ eliminates $R_w(x)$ from $r\abs w$
to $r$'': for $w=\ew$ by Step 1, as $E_l\,(y\in M)$ by \cref{lem:iterated-choice}(c), and for
$aw$ by Step 1 and \cref{lem:iterated-choice}(b), since
eventually the eliminated column $u$ has zero constants, so $\rqt a(P_*u)=P_*\rqt au$ by
\cref{lem:generation}(a), and $R_{aw}(x)\in M$.

\par\smallskip\noindent\textit{Step 3: diagonal selection.} Apply \cref{lem:iterated-choice}(d) to
the property that every $x_j(n)$ is normalized at $j$ and to the properties of Step 2 for $y=h_k$,
$k\in\nset q$, $w\in\words X$; there are countably many, as $X$ is countable. This gives columns
$\sigma_j$ normalized at $j$ such that the family $x_j(n)=\sigma_j$, constant in time, completes
all these eliminations. With $S$ the matrix of columns $\sigma_j$, each elimination gives $d$ with
$d_j\in L_j$ and $\sigma_jd_j\in M$ for all $j$, $(R_w)_\ew=S_\ew d$ and $\rqt a(R_w-Sd)=R_{aw}$.
\Cref{lem:generation}(b), applied with the single matrix $U=S$ to the set of all residual columns
$R_w$, for all $h_k$ with $k\in\nset q$ and all words $w\in\words X$, and to
\[
Q=\{d\in K^r:\ d_j\in L_j,\ \sigma_jd_j\in M\text{ for all }j\},
\]
yields $h_k=Sf_k$ where every coefficient $c$ of $f_{kj}$ lies in $L_j$ and has $\sigma_jc\in M$.

\par\smallskip\noindent\textit{Step 4: scaling.} Scale as in the proof of
\cref{prop:bounded-factorization}, with \cref{lem:intermediate}(a) in place of (b). If some
coefficient $g$ of some $f_{kj}$ is nonzero, apply \cref{lem:intermediate}(a) to the coefficients
of the entries of $P_*\sigma_j$, to the coefficients of the $f_{kj}$, $k\in\nset q$, to $g$ and to a
lower bound $\lambda$ of $v$ on $L_j$ (\cref{lem:leading}(c)); its hypothesis follows from $\Ip\N$
by pulling back along surjections from $\N$ onto the countable sets $(\nset m\times\words X)_\ast$
and $(\nset q\times\words X)_\ast$. This gives $a_j\ne0$ with $\sigma_ja_j\in M$ and $v(a_j)\le
v(c)$ for all coefficients $c$ of all $f_{kj}$; otherwise put $a_j=0$. Let $G$ have the columns
$\sigma_ja_j$ and put $D_{kj}=f_{kj}a_j^{-1}$, or $0$ if $a_j=0$. The cancellation there uses only
that $S_\ew$ is lower unitriangular, which holds as each $\sigma_j$ is normalized at $j$.
\end{proof}

\paragraph{Proof of \cref{thm:B}.}
Let $v$ be onto the nontrivial group $\Gamma$, let $X$ be nonempty and countable, and let
$S=\SB VX$. Under $P$ the conclusion of \cref{thm:countable-factorization} holds for $X$, so $P$
implies $\Pres(v,X)$, $\Sylv(S)$ and $\W2$ for $S$ by \cref{prop:factorization-criterion}(a), and
$\Dim(S,2)$ by \cref{prop:factorization-criterion}(b). If $P$ fails, \cref{sec:tests} shows, from
the two necessity proofs, the paragraph after \cref{def:fgi} and \cref{prop:obstruction} alone,
that the pair $T=C_x\in\Mat S13$, $Z=A_x\in\Mat S33$ of \cref{thm:C}(i) on a letter $x\in X$ has
$TZ=0$ and defeats $\W2$, hence $\Dim(S,2)$, the Sylvester property and $\Pres(v,X)$. This proves
the first four equivalences of \cref{thm:B}(i). The three matrix tests of \cref{thm:B}(i) are,
under $P$, instances of $\W2$, of $\Sylv(S)$ for rows with $3$ columns and of $\Pres(v,X)$; if $P$
fails, the pair $T=C_x$, $Z=A_x$ violates all three, as $\FlatKer(T)$ fails, $1+3>3$ and $3\ne2$.

For \cref{thm:B}(ii), if every $\Fr r$ holds, then $\Fr1$ and $\Fr2$ give $\Ip\N$ and $\Nv v$ by the
two necessity proofs in \cref{sec:tests}. Conversely assume $P$ and fix a letter $x$. By
\cref{thm:B}(i) for the alphabet $\{x\}$, $\SB V{\{x\}}$ satisfies $\W2$. If $\Fr r$ failed for some
$r\in\N$, \cref{prop:obstruction} would give $C$ and $A$ over $\ps Vz$ such that $\FlatKer(C_x)$
fails over $\SB V{\{x\}}$, contrary to $\W2$; so every $\Fr r$ holds. Let $r\ge2$. By the paragraph
after \cref{def:fgi}, $\Fr r$ implies $\Fr2$ and $\Fr2$ implies $\Fr1$, so $\Fr r$ gives $P$ by the
two necessity proofs, and conversely $P$ gives $\Fr r$. The case $r=2$ is the first assertion of
\cref{thm:B}(ii).\qed

%% file: sections/real.tex
This subsection completes \cref{thm:C} and proves \cref{thm:D}. Throughout, $K$, $\Gamma$, $v$, $V$
and $P=\Ip\N\wedge\Nv v$ are as in \cref{thm:B}, and integral series and $M(P_*)$ are as in
\cref{sec:lift}.

\paragraph{Proof of items (ii) and (iii) of \cref{thm:C}.}
Let $X$ be nonempty and let $\IX$ fail. If $X$ is finite, $\Ip\N$ implies $\IX$ through a
surjection $\N\to\N\sqcup X$, so $P$ fails, and the negative implications proved in
\cref{sec:tests} give the three failures. If $X$ is infinite, choose one injection $\N\sqcup
X\to X$ (it exists as $X\sqcup X$ and $\N$ embed into $X$); \cref{cor:explicit-witness}(b) with
$I=\N\sqcup X$, which is nonempty and for which $\Ip I=\IX$ fails, gives the three failures,
proving (ii). Under $\Hv v$ and $\IX$,
\cref{prop:bounded-factorization,prop:factorization-criterion} give $\Pres(v,X)$, $\Sylv(\SB VX)$
and $\Dim(\SB VX,2)$, which with (ii) gives (iii).\qed

\begin{proof}[Proof of \cref{thm:D}]
Let $K$, $\Gamma$, $v$, $V$, $X$ and $Q$ be as in \cref{thm:D}, and $S=\SB VX$.

\par\smallskip\noindent\textit{Discrete case.} If $d$ is a least positive element, every $g\in\Gamma$ is
$\lfloor g/d\rfloor d$, as otherwise $0<g-\lfloor g/d\rfloor d<d$. So a nonzero ideal of $V$ has an
element of least value, which divides every other; $V$ is a principal ideal domain with fraction
field $K$, as $z\notin V$ gives $z^{-1}\in V$. By \cref{thm:A}, $\FFK(S)$ and $\Pres(v,X)$ hold.

\par\smallskip\noindent\textit{Full real group.} Let $\Gamma=\R$ and $\Hv v$. Let
$P_*\in\Mat{\SB KX}mr$ be injective, with $H_j(\delta)$, $L_j$ as in \cref{lem:leading}. If
$L_j\ne\{0\}$, the values of its nonzero elements are bounded below (\cref{lem:leading}(c)); let
$a_j\in K$ have their infimum as value. For $\delta<0$ some $b\in L_j$, $b\ne0$, has
$v(b)<v(a_j)-\delta$, and \cref{lem:leading}(a) gives $a_j=(a_jb^{-1})b\in H_j(\delta)$. By
\cref{lem:bounded-cosets}(b) for $T=\{\delta<0\}$ and \cref{lem:simultaneous-lift}(a), (b), one $u$
has $(u_i)_\ew=0$ for $i<j$, $(u_j)_\ew=a_j$ and $P_*u$ $\delta$-bounded for all $\delta<0$, hence
integral (a value $c<0$ violates the bound at some $\delta\in(c,0)$); so $a_j\in L_j$ has least
value in $L_j$. Put $\sigma_j=ua_j^{-1}$, and $\sigma_j=0$, $a_j=1$ if $L_j=\{0\}$; then
$\sigma_jg\in M(P_*)$ for $g\in L_j$, $(\sigma_{ji})_\ew=0$ for $i<j$, and $(\sigma_{jj})_\ew=1$ if
$L_j\ne\{0\}$. Let $E$ and $G$ have the columns $\sigma_j$ and $\sigma_ja_j\in M(P_*)$. For
$z\in M(P_*)$ the elimination in the proof of \cref{prop:bounded-factorization} and
\cref{lem:generation}(b) with the set $L_0\times\dots\times L_{r-1}$ in place of $Q$ give $z=Ef$ with all coefficients of $f_j$ in $L_j$, so
$z=GD$ with $D_j=f_ja_j^{-1}$ integral. Let $U_K=P_*G$ with $U$ over $S$. Then every $A$
over $S$ such that the columns of $A_K$ lie in $P_*\,\SB KX^r$ is $UD'$ with $D'$ over $S$. With
$A_K=P_*W$, $P_*$ injective of width $\irk{\SB KX}{A_K}$
(\cref{lem:field-complement}(c)), this and \cref{sec:facts}(d) give $\Pres(v,X)$. With $P_*$ an
injective generator of the right kernel of $A_K$ (\cref{prop:kernel-basis}(a) for $B=K$
and \cref{lem:generation}(c)), it gives $AU=0$ and $\Spans(A,U)$; so $\RCoh(S)$.

\par\smallskip\noindent\textit{Free kernels from coherence.} For $N\in\Mat Vbl$ there are $s\in\N$
and $t\in\Mat Vls$ with $Nt$ injective and $NV^l=NtV^s$, by induction on $b$; for zero rows or
columns use the corresponding empty matrix. If the first row of $N$ is zero, take $t$ for the
remaining rows. Otherwise choose a pivot $k_0$ of least value in the first row and write
$N_{0k}=N_{0k_0}q_k$ with $q_k\in V$. Form the matrix $H$ with columns $e_k-q_ke_{k_0}$ for
$k\ne k_0$, apply the induction hypothesis to the remaining rows of $NH$, obtaining $t'$, and put
$t=[e_{k_0},Ht']$. The first row of $Nt$ is $N_{0k_0}\ne0$ followed by zeros, so $Nt\,(c,d')=0$
gives $c=0$ and then $NHt'd'=0$, whence $d'=0$ by the choice of $t'$; and
$NV^l=Ne_{k_0}V+NHV^{l-1}$, as $e_k=(e_k-q_ke_{k_0})+q_ke_{k_0}$, where the first row of $NH$
vanishes, so $NHV^{l-1}=NHt'V^{s-1}$. If $\Spans(A,U)$ over $S$, put $W=Ut$ for
$N=U_\ew$. Then $AW=0$, $W$ is injective by \cref{lem:generation}(c), and for $Az=0$, $z=Uf$ and
some $d$ has $z_\ew=U_\ew f_\ew=U_\ew td$, so $z-Wd$ is a solution with zero constant, and
\cref{lem:generation}(a), (b) for the set of solutions give $z\in WS^s$. So
$\RCoh(S)\Rightarrow\FFK(S)$, and by reversal (\cref{sec:facts}(b), (e))
$\RCoh(\op S)\Rightarrow\FFK(\op S)$.

\par\smallskip\noindent\textit{Necessity.} Assume $\Ip\N\wedge\Nv v$. If $\Hv v$ holds and $Q$
fails, $\Gamma\ne\R$ has no least positive element; $0<\min(g',g-g')\le g/2$ for $0<g'<g$ gives
positive elements below every $\varepsilon>0$. For $\tau\in\R\setminus\Gamma$ and $0<h<1/(n+1)$ in
$\Gamma$, $\alpha_n=\lfloor\tau/h\rfloor h$ and $\beta_n=\alpha_n+h$ satisfy
$\tau-1/(n+1)<\alpha_n<\tau<\beta_n<\tau+1/(n+1)$, so an interpolant given by $\Ip\N$ equals
$\tau\notin\Gamma$. If $\Hv v$ fails for a chain $T$ with thresholds bounded above,
$T\ne\varnothing$, and as $\rho\le\rho'$ implies $\ball{c'}{\rho'}\subseteq\ball c\rho$ in a chain,
no threshold is largest (its centre would be a common point). With $s$ the supremum of the
thresholds choose $(c_n,\rho_n)\in T$ with $\rho_{n+1}>\max(\rho_n,s-1/(n+1))$; these balls
decrease and have empty intersection, since a point outside $\ball c\rho$, $(c,\rho)\in T$, is
outside every $\ball{c_n}{\rho_n}$ with $\rho_n\ge\rho$. Take $D$, $\eta$, $N$ from $\Nv v$. Then
$e=\rho_{N+1}-\rho_N\in D$, $e>0$, and for $ke>s-\eta$ some $n$ has $\eta+ke\le\rho_n<s$, a
contradiction. So $\Ip\N\wedge\Nv v$ implies $Q$, and if $Q$ fails, \cref{sec:tests} gives the
three failures on $S$.

\par\smallskip\noindent\textit{Conclusion.} $Q$ implies $\FFK(S)$ and $\Pres(v,X)$. $\FFK(S)$
implies $\W2$ (\cref{prop:kernel-basis}(b)), hence $\Ip\N\wedge\Nv v$ by \cref{sec:tests} and $Q$,
and $\W2$ gives $\Dim(S,2)$ by \cref{prop:factorization-criterion}(b). $\Pres(v,X)$ gives $\Sylv(S)$
as in the proof of \cref{prop:factorization-criterion}(a); with the necessity this proves the
assertions on $\Dim(S,2)$, $\Sylv(S)$, $\Pres(v,X)$ and $\W2$. Finally
$\RCoh(S)\Rightarrow\FFK(S)\Rightarrow Q\Rightarrow\FFK(S)\Rightarrow\RCoh(S)$, and
$\RCoh(\op S)\Rightarrow\FFK(\op S)\Rightarrow\FFK(S)\Rightarrow Q$, while $Q$ gives
$\FFK(\op S)$ and $\RCoh(\op S)$ by reversal.
\end{proof}

In the situation of \cref{thm:D}, $\FFK(\SB VX)$ and $\FFK(\op{\SB VX})$ are each equivalent to
$Q$, as finite free kernels give coherence. If $X$ is also finite, the isomorphism
$\DB VX\to\SB VX$ of \cref{sec:facts}(f) and \cref{sec:facts}(d), (e) for it and its inverse show
that each of $\Dim(\DB VX,2)$, $\Sylv(\DB VX)$,
$\irk{\DB VX}A=\irk{\SB KX}{A_K}$ for all matrices $A$ over $\DB VX$, right and
left coherence of $\DB VX$, $\FFK(\DB VX)$ and $\FFK(\op{\DB VX})$ is equivalent to $Q$, and if $Q$
fails, $\DB VX$ does not satisfy $\W2$.

For every additive valuation $v$ of a field $K$ with valuation ring $V$ and every set $X$ such that
$\RCoh(\SB VX)$ holds, every $A\in\Mat{\SB VX}ab$ has $s\le b$ and $W\in\Mat{\SB VX}bs$ with
$\Spans(A,W)$ such that $Wd=0$ implies $d=0$ for every column $d$: in the step on free kernels above,
$W=Ut$ with $U_\ew t$ injective from $V^s$ to $V^b$, so $s\le b$. In particular this holds in the
situation of \cref{thm:D} when $Q$ holds. For a valuation $v$ onto a
nontrivial additive subgroup $\Gamma$ of $\R$, \cref{thm:D} for a one-letter alphabet and the
isomorphism $\SB V{\{\ast\}}\to\ps Vz$ of \cref{sec:facts}(b), (e) show that $\ps Vz$ is right
coherent if and only if $Q$ holds.

%% file: sections/hahn.tex
\begin{definition}\label{def:hahn}
Let $k$ be a field. The \emph{Hahn series field} $\Hahn k\Gamma$ consists of the maps
$f\colon\Gamma\to k$ whose support $\{\gamma:f(\gamma)\ne0\}$ is well ordered, with pointwise
addition and the product $(fg)(\gamma)=\sum_{\alpha+\beta=\gamma}f(\alpha)g(\beta)$. Its
\emph{Hahn valuation} sends $f\ne0$ to the least element of its support and $0$ to $\infty$; for
$\gamma\in\Gamma$ we write $t^\gamma$ for the series with coefficient $1$ at $\gamma$ and $0$ elsewhere.
For an ultrafilter $\mathcal U$ on $\N$, $\Germ(\mathcal U,\Z)$ is the set of maps $\N\to\Z$ modulo
agreement on a member of $\mathcal U$, with the operations and the order induced from $\Z$
coordinatewise on members of $\mathcal U$; it is a totally ordered abelian group.
\end{definition}

\begin{proof}[Proof of \cref{thm:E}\textup{(i)}]
Let $K$, $v$, $V$, $a$, $c$ and $X$ be as in \cref{thm:E}(i), and put $\delta=v(c)$. The case $n=1$
gives $\delta<v(a)$, so $\delta\in\Gamma$ and $c\ne0$, and the case $n=0$ gives $a\in V$. Say that $b\in K$ \emph{satisfies all bounds} if $m\delta\le v(b)$ for
every $m\in\N$. Such $b$ has $bc^{-k^2}\in V$ for every $k\in\N$, because
$v(c^{k^2})=k^2\delta\le v(b)$; in particular for $b=a$. Fix $x\in X$ and put
\[
E=\ofps x\Bigl(\sum_{k\ge0}ac^{-k^2}z^k\Bigr)\in\SB VX,\qquad T=[\,E,\ -a\,]\in\Mat{\SB VX}12 .
\]
We write the columns of $\SB VX^2$ as $y=(g,h)^{\top}$ and $g_\ew$ for the constant of $g$.

First, if $g,h\in\SB VX$ and $Eg=ah$, then $g_\ew$ satisfies all bounds. Let $m\in\N$ and $n=m+1$.
The cuts of $x^n$ are $x^i\cdot x^{n-i}$ and $E$ vanishes off the powers of $x$, so the coefficient
of $Eg=ah$ at $x^n$ reads $\sum_{i=0}^{n}ac^{-i^2}g_{x^{n-i}}=ah_{x^n}$, where $g_{x^0}=g_\ew$.
Dividing by $a$ and multiplying by $c^{n^2}$ gives
\[
g_\ew+\sum_{i=0}^{m}c^{\,n^2-i^2}g_{x^{n-i}}=c^{\,n^2}h_{x^n}.
\]
For $i\le m$ we have $n^2-i^2\ge2m+1$, so the sum has value at least $(2m+1)\delta\ge m\delta$. If
$v(g_\ew)<m\delta$, the left side would have value $v(g_\ew)$, while the right side has value at
least $n^2\delta\ge m\delta$; hence $m\delta\le v(g_\ew)$.

Second, every $b\in V$ satisfying all bounds is $g_\ew$ for some solution $y=(g,h)^{\top}$ of
$Ty=0$: take $g=b$ and $h=\ofps x(\sum_kbc^{-k^2}z^k)$, which is integral as $b$ satisfies all
bounds; the coefficients of $Eg$ and of $ah$ at $x^k$ are both $abc^{-k^2}$, and both vanish at all
other words.

Suppose now that $\Spans(T,U)$ for some $l$ and $U\in\Mat{\SB VX}2l$. As $TU=0$, the first step
applied to the columns of $U$ shows that the constants $u_k=(U_{0k})_\ew$ satisfy all bounds. By the
second step, every $b\in V$ satisfying all bounds is $g_\ew$ for some solution $(g,h)^{\top}=Ud$,
hence $b=\sum_ku_k(d_k)_\ew$. For $b=a\ne0$ some $u_k$ is nonzero; choose $k_0$ with
$v(u_{k_0})$ least among the nonzero $u_k$. Then $v(u_{k_0})\le v(b)$ for every such $b$, and
$v(u_{k_0})\le v(a)<\infty$. Since $(m+1)\delta\le v(u_{k_0})$ for all $m$, the element
$u_{k_0}c^{-1}\in V$ also satisfies all bounds, so $v(u_{k_0})\le v(u_{k_0})-\delta$, contradicting
$\delta>0$. Thus $\SB VX$ is not right coherent. Reversal is a ring isomorphism
$\SB VX\to\op{\SB VX}$ and the one-letter map is a ring isomorphism $\SB V{\{\ast\}}\to\ps Vz$
(\cref{sec:facts}(b)); by \cref{sec:facts}(e) neither $\op{\SB VX}$ nor $\ps Vz$ is right coherent.
\end{proof}

\paragraph{The coefficient ring.} For every additive valuation $v$ of a field with valuation ring
$V$, $V$ is a valuation ring, $\RCoh(V)$ and $\W1$ hold for $V$, and $\Dim(V,1)$ holds if
$0<v(t)<\infty$ for some $t$. Of two elements of $V$ one of least value divides the other, so a
nonzero row $r$ with an entry $r_p$ of least value is $r_ps$ with $s$ over $V$, and $1-e_ps$
generates the kernel of $r$; adding the rows of a matrix one at a time, with a generator $U''$ of
the kernel of $rU'$ after a generator $U'$ for the earlier rows, and taking the identity for a zero
row, gives $\RCoh(V)$. Dually, a nonzero column $r=sr_p$ has $Er=0$ for $E=1-se_p^{\top}$, and
$Z'E=Z'$ whenever $Z'r=0$; given $AZR=0$, put $Z'=AZ$, start from $D=1$ and replace $D$ by $ED$,
with $E$ formed for the column $Dr$ (the identity if $Dr=0$), for the columns $r$ of $R$ one after
another, which ends with $AZD=AZ$ and $DR=0$, that is, $\FlatCol(A)$ with $U=Z$. Finally $tdt=t$
with $d\in V$ would give $v(d)=-v(t)<0$, so $\W0$ fails.

\paragraph{Hahn fields and integer germs.} For every $\Gamma$ and $k$ the Hahn valuation is onto,
as $v(t^\gamma)=\gamma$, and $\SphC(v)$ holds. Indeed $x\in\ball c\gamma$ means that $x$ and $c$
agree below $\gamma$; the centres of a chain of balls agree below their common thresholds, and the
map $f$ taking at each $g$ the value at $g$ of any centre whose threshold exceeds $g$, and $0$ if
there is none, lies in every ball. Its support is well ordered: in a sequence $s_0,s_1,\dots$ of
support points either $s_n\ge s_0$ for some $n>0$, or all $s_n$ with $n>0$ lie below $s_0$ and hence in
the support of a centre whose threshold exceeds $s_0$; that support is well ordered, so $s_m\le s_n$
for some $0<m<n$. If $\mathcal U$ has no singletons, it contains no finite set, hence every
set $\{n:n>i\}$; so the germs $\delta$ of $1$ and $\lambda$ of $n\mapsto n$ satisfy $0<\delta$ and
$j\delta<\lambda$ for all $j\in\N$. For $\Ip\N$, let $\alpha_i\le\beta_j$ for all $i,j$,
represent $\alpha_i,\beta_j$ by sequences $a_i,b_j\colon\N\to\Z$, let $M(n)$ be the largest
$m\le n$ with $a_i(n)\le b_j(n)$ for all $i,j<m$, and $\gamma(n)=\min_{j<M(n)}b_j(n)$, or $0$ if
$M(n)=0$. Each set $\{n:M(n)>i\}$ contains
$\{n:n>i\}\cap\bigcap_{i',j'\le i}\{n:a_{i'}(n)\le b_{j'}(n)\}\in\mathcal U$, and on
$\{n:M(n)>\max(i,j)\}$ we have $a_i(n)\le\gamma(n)\le b_j(n)$; so the germ of $\gamma$ interpolates.

\begin{proof}[Proof of \cref{thm:E}\textup{(ii)}]
Let $k$, $\mathcal U$, $\Gamma$, $v$ and $V$ be as in \cref{thm:E}(ii). Such ultrafilters exist: by
the ultrafilter lemma the filter of cofinite subsets of $\N$ extends to an ultrafilter, and it
contains no finite set. Take $c=t^\delta$ and $a=t^\lambda$, so that $v(c)=\delta>0$ and
$j\,v(c)<v(a)$ for all $j$. The paragraph on the coefficient ring gives $\RCoh(V)$ and $\Dim(V,1)$,
and \cref{thm:E}(i) the failures of right coherence. The group $\Gamma$ is nontrivial and $v$ is
onto $\Gamma$. A decreasing sequence of balls is a chain of balls, so by $\SphC(v)$ it has a common
point; hence the hypothesis of $\Nv v$ is never met and $\Nv v$ holds. With $\Ip\N$ this is $P$,
and \cref{thm:B}(i) gives $\Dim(\SB VX,2)$, $\Sylv(\SB VX)$ and $\Pres(v,X)$ for every nonempty
countable $X$. For $X=\{\ast\}$, \cref{sec:facts}(b), (e) transport $\Dim(\cdot,2)$ to $\ps Vz$.
Both $V$ and $\ps Vz$ are commutative, so \cref{lem:homological}(c) turns $\Dim(V,1)$ and
$\Dim(\ps Vz,2)$ into the assertions on $\operatorname{fd}_VM$ and $\operatorname{fd}_{\ps Vz}M$.
\end{proof}

Let $k$ be a field, let
$\mathcal U$ be an ultrafilter on $\N$ with $\{n\}\notin\mathcal U$ for every $n\in\N$, and let $V$
be the valuation ring of the Hahn valuation $v$ of a field $K$ that is $\Hahn k\R$ or
$\Hahn k{\Germ(\mathcal U,\Z)}$. For a set $X$ let $\mathcal S(X)$ be the statement that
$\Dim(\SB VX,2)$, $\Sylv(\SB VX)$ and $\Pres(v,X)$ hold, and $\mathcal D(X)$ the statement that none
of the five statements of \cref{thm:F}(iii) holds for $B=V$ and $D=\DB VX$. Then
\begin{equation}\label{prop:supports}
\begin{array}{lll}
 & \mathcal S(X)\text{ holds for} & \mathcal D(X)\text{ holds for}\\
K=\Hahn k\R & \text{every nonempty }X & \text{every infinite }X\\
K=\Hahn k{\Germ(\mathcal U,\Z)} & \text{every countable nonempty }X & \text{every infinite }X.
\end{array}
\end{equation}
To prove \eqref{prop:supports}, note that by the paragraph on Hahn fields and integer germs, in
both cases $v$ is onto the value group and $\SphC(v)$ holds, so every chain of balls has a common
point, and $\Nv v$ and $\Hv v$ hold. For $\Hahn k\R$, $\Ip J$ holds in $\R$
for every set $J$, and $\Fr1$ for $v$ onto $\R$, by the least-upper-bound property
(\cref{lem:real-one}); in particular $\Ip\N$ and $\IX=\Ip{\N\sqcup X}$ hold, and \cref{thm:C}(iii)
gives $\mathcal S(X)$ for nonempty $X$. For $\Germ(\mathcal U,\Z)$, $\mathcal S(X)$ for countable
nonempty $X$ is part of \cref{thm:E}(ii). Both value groups are nontrivial, so by
\cref{thm:F}(iv) it remains for $\mathcal D(X)$ to exclude an isomorphism of ordered groups $e$ onto
$\Z$. For $e\colon\R\to\Z$ and $y=e^{-1}(1)$ we would have $y>0$ and $0=e(0)<e(y/2)<e(y)=1$. For
$e\colon\Germ(\mathcal U,\Z)\to\Z$ the germs $\delta$ and $\lambda$ of that paragraph would give $e(\delta)\ge1$ and
$e(\lambda)>j\,e(\delta)\ge j$ for $j=\max(e(\lambda),0)$, which is impossible.

\begin{proposition}\label{prop:separation}
Let $k$ be a field, $K$ the subfield of $\Hahn k\R$ generated by the series with finite support and
$v$ the restriction of the Hahn valuation to $K$. Then $v$ is onto $\R$, $\Ip\N$ and $\Fr1$ hold,
and $\Nv v$ and $\Fr2$ fail.
\end{proposition}

\begin{proof}
For $\gamma\in\R$ the series $t^\gamma$ has finite support, so it lies in $K$, and
$v(t^\gamma)=\gamma$; thus $v$ is onto $\R$. Then $\Ip\N$ holds in $\R$, and $\Fr1$ for $v$ onto
$\R$, by the least-upper-bound property (\cref{lem:real-one}).

First, every $x\in K$ has support in the subgroup $\langle F\rangle$ of $\R$ generated by some
finite $F\subseteq\R$. The series with finite support form a subring $A$ of $\Hahn k\R$, so
$x=y/z$ with $y,z\in A$ and $z\ne0$. For $F$ the union of the supports of $y$ and $z$ and
$G=\langle F\rangle$, extension of coefficients by zero is an injective ring map
$\varphi\colon\Hahn kG\to\Hahn k\R$ with $y=\varphi(y')$ and $z=\varphi(z')$, and as a ring map
between fields commutes with division, $x=\varphi(y'/z')$ has support in $G$.

Second, put $\rho_n=1-1/(n+1)$ for $n\in\N$. No subgroup $G=\langle F\rangle$ with $F$ finite
contains all $\rho_n$. Otherwise $1=2\rho_1\in G$, so $1/(m+1)=1-\rho_m\in G$ for every $m$, and in
particular $e_n=1/(n+1)!\in G$ for every $n$. As $e_n=(n+2)e_{n+1}$, the subgroups $\Z e_n$ increase
with $n$. The group $G$ is a finitely generated module over the noetherian ring $\Z$, so this chain
stabilizes: $e_{n+1}=ze_n$ for some $n\in\N$ and $z\in\Z$, that is, $z(n+2)=1$, which is impossible
since $n+2\ge2$.

Third, put $c_n=\sum_{i<n}t^{\rho_i}\in K$ and consider the balls $\ball{c_n}{\rho_n}$ of $v$. The
sequence $\rho$ is strictly increasing and bounded above by $1$. The balls decrease: if
$v(x-c_{n+1})\ge\rho_{n+1}$, then
$v(x-c_n)\ge\min\bigl(v(x-c_{n+1}),v(t^{\rho_n})\bigr)\ge\rho_n$. Their intersection is empty:
if $x$ lies in every ball, then for every $m$ the series $x-c_{m+1}$ has value at least
$\rho_{m+1}>\rho_m$, so its coefficient at $\rho_m$ is $0$, and since the $\rho_i$ are distinct the
coefficient of $x$ at $\rho_m$ equals that of $c_{m+1}$, which is $1$; thus every $\rho_m$ lies in the
support of $x$, hence in a subgroup $\langle F\rangle$ with $F$ finite, contradicting the second step.
Suppose that $\Nv v$ holds, with a convex subgroup $D$, $\eta\in\R$ and $N\in\N$ as in
\cref{def:balls}(c). If $D$ has a nonzero element, it has an element $d>0$, and for $M\in\N$ with
$Md>1-\eta$ some $n\ge N$ has $\eta+Md\le\rho_n\le1$, a contradiction. If $D=\{0\}$, then
$\rho_N=\eta=\rho_{N+1}$, contradicting $\rho_N<\rho_{N+1}$. Hence $\Nv v$ fails, so $\Ip\N\wedge\Nv v$ fails
and $\Fr2$ fails by \cref{thm:B}(ii).
\end{proof}

Chernikov and Mennen use the missing
coefficients of $\sum_{n\ge1}t^{1-1/n}$ in the field $\bigcup_{n\ge1}k(\!(t^{1/n})\!)$ of Puiseux
series to give a convex subset of its plane without a flag description
\cite[Example~3.11, pp.~10--12]{ChernikovMennen2021}. Ben-Bassat notes that in the complex Novikov
field the closed balls around the partial sums of $\sum_{n\ge1}T^{1-1/(n+1)}$ are nested with empty
intersection \cite[\S6, p.~31]{BenBassat2026}.

Below, $\Lex$ is ordered by the first coordinate and then by the second.

\begin{proposition}\label{prop:lex}
Let $k$ be a field and $V$ the valuation ring of the Hahn valuation $v$ of $\Hahn k{\Lex}$. Then $V$
is a valuation ring and a Bézout domain (every finitely generated ideal of $V$ is principal), and
none of the rings $\ps Vz$, $\SB V{\{\ast\}}$, $\DB V{\{\ast\}}$ and $\Compl V{\{\ast\}}$ satisfies
$\W2$, right coherence or the Sylvester property.
\end{proposition}

\begin{proof}
Let $a=t^{(1,0)}$, $c=t^{(0,1)}$ and $E=\sum_kac^{-k^2}z^k$. Then $n\,v(c)<v(a)$ for all $n$, so
$\ps Vz$ is not right coherent by \cref{thm:E}(i); by the first step of its proof, read in $\ps Vz$,
$Eg=ah$ forces the coefficient $g_0$ of $z^0$ to satisfy all bounds, and as a nonzero element
satisfying all bounds has a value with first coordinate at least $1$, a product of two such elements
has value greater than $v(a)$. With $E_2=E^2/a$, integral since its coefficients are sums of
elements $ac^{-i^2-j^2}$, put
\[
Z=\begin{pmatrix}a&E\\E&E_2\end{pmatrix},\quad T=[\,E,\ -a\,],\quad R=\begin{pmatrix}-E\\a\end{pmatrix},
\quad TZ=0,\quad ZR=0.
\]
If $TU=0$, $Z=UD$ and $DR=0$, then $EU_{0k}=aU_{1k}$ and $ED_{k0}=aD_{k1}$ for every $k$, so
$a=\sum_k(U_{0k})_0(D_{k0})_0$ would have value greater than $v(a)$; hence $\FlatKer(T)$ and $\W2$
fail. A factorization $Z=yq$ with a column $y=(g,h)^{\top}$ and a row $q=(g',h')$ gives
$Eg=ah$ and $Eg'=ah'$ from $a=gg'$ and $E=gh'=hg'$, and then the same contradiction for
$a=g_0g'_0$, while width $0$ gives $a=0$; so $\irk{\ps Vz}Z\ge2$, and as $[-E,\ a]\,Z=0$ and
$\irk{\ps Vz}{[-E,\ a]}\ge1$, the Sylvester inequality fails. Finally $V$ is a valuation ring by the
paragraph on the coefficient ring, hence a Bézout domain, since of finitely many generators of an
ideal one of least value divides the others and the empty set generates $(0)$; and the ring
isomorphisms $\SB V{\{\ast\}}\to\ps Vz$, $\DB V{\{\ast\}}\to\SB V{\{\ast\}}$ and
$\DB V{\{\ast\}}\to\Compl V{\{\ast\}}$ of \cref{sec:facts}(b), (f) and \cref{prop:completion} carry
the three failures to the other rings by \cref{sec:facts}(d), (e).
\end{proof}

%% file: leanmap.tex
\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:A}] \path{Statements.PrincipalIdealDomainSeries}, \path{PrincipalSeriesProperties}, \path{InnerRankByFiniteSubalphabets}, \path{R0450}, \path{principalIdealDomainSeries}, \path{thm_principal}, \path{Statements.PrincipalSeries}, \path{Statements.SeriesBaseChange}, \path{principalSeries}, \path{Series.finiteSubalphabetRank}, \path{Series.exists_eq_mul_injective}, \path{Series.scaledConstants}, \path{Series.exists_const_denom}, \path{Series.innerRank_le_innerRank_map}, \path{Series.innerRank_map_eq}, \path{Series.isSylvesterDomain_principal}, \path{Series.scaledConstantsFin}, \path{Series.exists_degreewise_factorization}, \path{Series.DetectsConstants.of_map}, \path{Series.DetectsConstants}, \path{Series.detectsConstants_singleton}, \path{Series.detectsConstants_of_injective}, \path{Series.coeffVec_mulVec_append}, \path{Series.DetectsConstants.finite_support}, \path{Series.DetectsConstants.mem_degreewiseFinite}, \path{Series.rightQuotient_mem_degreewiseFinite}, \path{Series.innerRank_includeMatrix}, \path{Series.isSylvesterDomain_degreewiseFinite}, \path{Series.innerRank_mapDegreewiseFinite}, \path{Series.exists_degreewise_kernel_basis}, \path{Series.degreewise_kernel}, \path{Series.hasFreeRightKernels_degreewiseFinite}, \path{Series.hasFreeRightKernels_degreewiseFinite_op}, \path{Series.letter}, \path{Series.not_weakDimensionLEOne}, \path{Series.not_weakDimensionLEZero_of_letter}, \path{weakDimensionLEZero_field}, \path{weakDimensionLEOne_principal}, \path{Series.constantRingEquiv}, \path{Series.not_weakDimensionLEZero_of_not_isUnit}, \path{Series.exists_ne_zero_not_isUnit}, \path{Series.hasWeakGlobalDimension_principal}, \path{Series.not_regular_degreewise_letter}, \path{Series.not_weakDimensionLEOne_degreewise}, \path{Series.hasWeakGlobalDimension_degreewiseFinite}, \path{Series.exists_left_inverse_degreewise}, \path{Series.weakDimensionLEOne_degreewiseFinite}, \path{Series.diagonal_blocks_le_width}, \path{Series.regularRepresentation}, \path{Series.regularRepresentation_mul}, \path{Series.innerRank_le_of_basis}, \path{Series.innerRank_finite_extension}, \path{Series.innerRank_le_of_constants}, \path{Series.exists_field_for_constants}, \path{Series.exists_fixed_vector}, \path{Series.FixedField}, \path{Series.exists_descended_relation}, \path{Series.innerRank_of_fixedField}, \path{Series.translationEquiv}, \path{Series.exists_move_transcendental}, \path{Series.fixedField_of_isAlgClosed}, \path{Series.innerRank_of_isAlgClosed}, \path{Series.innerRank_of_algebraicClosure}, \path{Series.innerRank_algebraic}, \path{Series.innerRank_extension}, \path{fieldExtensionRank}, \path{seriesBaseChange}, in \path{B0176/Statements/Main.lean}, \path{B0176/Verify.lean}, \path{B0176/Main.lean}, \path{P0063/Theorems.lean}, \path{B0176/Statements/Auxiliary.lean}, \path{B0176/Series/PrincipalSeries.lean}, \path{B0176/Series/FieldKernel.lean}, \path{B0176/Series/PrincipalRank.lean}, \path{B0176/Series/DegreewiseRank.lean}, \path{B0176/Series/DegreewiseFinite.lean}, \path{B0176/Series/DegreewiseDomain.lean}, \path{B0176/Series/DegreewiseKernel.lean}, \path{B0176/Series/WeakDimension.lean}, \path{B0176/Series/PrincipalDimension.lean}, \path{B0176/Series/DegreewiseDimension.lean}, \path{B0176/Series/DegreewiseSplitting.lean}, \path{B0176/Series/DiagonalBlocks.lean}, \path{B0176/Series/FiniteExtension.lean}, \path{B0176/Series/ConstantTermDescent.lean}, \path{B0176/Series/InvariantSubspace.lean}, \path{B0176/Series/GaloisDescent.lean}, \path{B0176/Series/AlgebraicallyClosed.lean}, \path{B0176/Series/BaseChange.lean}
\item[\cref{thm:F}] \path{Statements.BezoutDegreewiseSeries}, \path{fieldMatrix}, \path{ScalarInterpolation}, \path{R0578}, \path{degreewiseSeries_criterion}, \path{valuation_degreewise}, \path{bezoutDegreewiseSeries}, \path{not_properties_of_not_principal}, \path{properties_of_principal}, \path{properties_of_not_scalarInterpolation}, \path{properties_of_scalarInterpolation}, \path{integer_isFractionRing}, \path{isPrincipalIdealRing_iff_nonempty_orderAddIso}, \path{thm_bezout}, \path{cor_two_letters}, \path{cor_infinite_alphabet}, \path{cor_principal_criterion}, \path{cor_discrete_criterion}, \path{cor_completion_criterion}, \path{cor_every_alphabet}, \path{cor_every_alphabet_completion}, \path{cor_completion_discrete}, \path{completion_transport}, \path{rank_completion_iff}, \path{innerRank_map_ringEquiv}, \path{isSylvesterDomain_of_ringEquiv}, \path{completionEquiv}, \path{augmentationCompletion}, \path{toCompletion}, \path{IsRightCoherent.ringEquiv_iff}, \path{WeakDimensionLETwo.of_ringEquiv}, in \path{B0212/Statements/Main.lean}, \path{B0212/Verify.lean}, \path{B0212/Valuation/Degreewise.lean}, \path{B0212/Bezout/Criterion.lean}, \path{B0212/Bezout/TwoLetters.lean}, \path{B0212/Bezout/InfiniteAlphabet.lean}, \path{B0212/Valuation/Discrete.lean}, \path{P0063Bezout/Theorems.lean}, \path{P0063Bezout/Bezout.lean}, \path{P0063Bezout/Completion.lean}, \path{B0176/Coherence/RingEquiv.lean}, \path{B0176/Valuation/HahnCounterexample.lean}
\item[\cref{thm:B}] \path{Statements.ValuationDomainSeries}, \path{R0451}, \path{valuationDomainSeries}, \path{thm_valuation}, \path{Statements.ValuationCriterion}, \path{Statements.BoundedCriterion}, \path{valuationCriterion}, \path{smallWitness}, \path{not_criterion_properties}, \path{exists_smallWitness_of_not_criterion}, \path{interpolationOver_of_finitelyGeneratedInterpolation}, \path{nestedBallsCondition_of_finitelyGeneratedInterpolation}, \path{exists_min_val}, \path{cor_weak_dimension_tests}, \path{finitelyGeneratedInterpolation_of_weakDimension}, \path{not_properties_of_not_interpolation}, \path{boundedCriterion}, \path{Statements.InterpolationDimensionTwo}, \path{Statements.InterpolationRowWitness}, \path{R0579}, \path{R0580}, \path{interpolationDimensionTwo}, \path{interpolationRowWitness}, \path{uniformRowWitness}, \path{exists_uniformWitness}, \path{finitelyGeneratedInterpolation_one_of_two}, \path{thm_interpolation_two}, \path{thm_row_witness}, \path{cor_dimension_two}, \path{cor_uniform_row}, \path{cor_row_test}, \path{cor_uniform_three}, \path{cor_small_tests}, \path{cor_fixed_dimension}, \path{exists_small_witness}, \path{finitelyGeneratedInterpolation_mono}, \path{cor_alphabet_witness}, in \path{B0176/Statements/Main.lean}, \path{B0176/Verify.lean}, \path{B0176/Main.lean}, \path{P0063/Theorems.lean}, \path{B0176/Statements/Auxiliary.lean}, \path{B0176/Valuation/ValuationCriterion.lean}, \path{B0176/Valuation/SmallWitness.lean}, \path{B0176/Valuation/Necessity.lean}, \path{P0063/Valuation.lean}, \path{B0176/Valuation/FactorizationCriterion.lean}, \path{B0176/Valuation/BoundedCriterion.lean}, \path{B0212/Statements/Main.lean}, \path{B0212/Verify.lean}, \path{B0212/Witness/Uniform.lean}, \path{P0063Bezout/Theorems.lean}, \path{P0063Bezout/Tests.lean}, \path{P0063Bezout/Witness.lean}
\item[\cref{thm:C}] \path{Statements.ValuationDomainSeries}, \path{R0451}, \path{valuationDomainSeries}, \path{thm_valuation}, \path{cor_weak_dimension_tests}, \path{interpolationOver_of_finitelyGeneratedInterpolation}, \path{nestedBallsCondition_of_finitelyGeneratedInterpolation}, \path{exists_min_val}, \path{finitelyGeneratedInterpolation_of_weakDimension}, \path{Statements.BoundedCriterion}, \path{InterpolationOver.nat_sum}, \path{not_properties_of_not_interpolation}, \path{boundedCriterion}, \path{exists_letters}, \path{Statements.InterpolationDimensionTwo}, \path{Statements.InterpolationRowWitness}, \path{R0579}, \path{R0580}, \path{interpolationDimensionTwo}, \path{interpolationRowWitness}, \path{uniformRowWitness}, \path{exists_uniformWitness}, \path{finitelyGeneratedInterpolation_one_of_two}, \path{thm_interpolation_two}, \path{thm_row_witness}, \path{cor_dimension_two}, \path{cor_uniform_row}, \path{cor_row_test}, \path{cor_uniform_three}, \path{cor_small_tests}, \path{cor_fixed_dimension}, \path{exists_small_witness}, \path{finitelyGeneratedInterpolation_mono}, \path{cor_alphabet_witness}, in \path{B0176/Statements/Main.lean}, \path{B0176/Verify.lean}, \path{B0176/Main.lean}, \path{P0063/Theorems.lean}, \path{P0063/Valuation.lean}, \path{B0176/Valuation/Necessity.lean}, \path{B0176/Valuation/FactorizationCriterion.lean}, \path{B0176/Statements/Auxiliary.lean}, \path{B0176/Valuation/BoundedCriterion.lean}, \path{B0176/Valuation/LargeAlphabet.lean}, \path{B0212/Statements/Main.lean}, \path{B0212/Verify.lean}, \path{B0212/Witness/Uniform.lean}, \path{P0063Bezout/Theorems.lean}, \path{P0063Bezout/Tests.lean}, \path{P0063Bezout/Witness.lean}
\item[\cref{thm:D}] \path{Statements.RealCriterion}, \path{realCriterion}, \path{realValueGroupLift}, \path{Series.exists_integral_span}, \path{Series.innerRanksPreserved_of_bounded}, \path{Series.isRightCoherent_of_bounded}, \path{Statements.ValuationDomainSeries}, \path{R0451}, \path{valuationDomainSeries}, \path{thm_valuation}, \path{RealValueGroupLift}, \path{realCriterion_of}, \path{HasInfima}, \path{hasInfima_real}, \path{denselyOrdered_top_real}, \path{Series.mem_leadingIdeal_of_approximation}, \path{Series.exists_least_leadingIdeal}, \path{Series.exists_integral_generators}, \path{exists_injective_basis}, \path{Series.hasFreeRightKernels_of_isRightCoherent}, \path{Series.hasFreeRightKernels_op_of_isRightCoherent}, \path{eq_zsmul_of_least}, \path{exists_least_of_ideal}, \path{isPrincipalIdealRing_integer}, \path{isFractionRing_integer}, \path{exists_pos_lt}, \path{exists_between_approx}, \path{not_interpolationOver_of_dense}, \path{ball_subset_of_le}, \path{not_nestedBallsCondition}, \path{Series.isSylvesterDomain_of_innerRanksPreserved}, \path{exists_mul_eq_of_le}, \path{exists_min_ne_zero}, \path{Series.exists_elimination}, \path{Series.exists_eq_mulVec_of_forall}, \path{Series.rightQuotient_mem}, \path{Series.exists_const_bound}, \path{Series.constantCosetsIntersect_of_bounded}, \path{Series.mul_mem_constantImage}, \path{Series.Approximable.complete}, \path{Series.Approximable.exists_solution}, \path{exists_val_pos}, \path{Series.liftMatrix}, \path{Series.map_liftMatrix}, \path{Series.mul_isIntegral}, \path{not_criterion_properties}, \path{Series.hasFreeRightKernels}, \path{Series.exists_kernel_basis}, \path{HasFreeRightKernels.of_ringEquiv}, \path{Series.innerRank_map_eq}, \path{Series.exists_eq_mul_injective}, \path{Series.isSylvesterDomain}, \path{weakDimensionLETwo_of_hasFreeRightKernels}, \path{Series.not_weakDimensionLEOne}, \path{Series.exists_eq_mulVec}, \path{Series.eq_zero_of_mulVec_eq_zero}, \path{Series.rightQuotient_eq_zero_of_mulVec}, \path{IsRightCoherent.ringEquiv_iff}, \path{Series.reverse}, in \path{B0176/Statements/Auxiliary.lean}, \path{B0176/Valuation/RealCriterion.lean}, \path{B0176/Statements/Main.lean}, \path{B0176/Verify.lean}, \path{B0176/Main.lean}, \path{P0063/Theorems.lean}, \path{B0176/Valuation/RealValueGroup.lean}, \path{B0176/Valuation/PrincipalImage.lean}, \path{B0176/Valuation/IntegralGenerators.lean}, \path{B0176/Valuation/CoherentKernel.lean}, \path{B0176/Valuation/RankOne.lean}, \path{B0176/Valuation/ValuationRing.lean}, \path{B0176/Valuation/IntegralFactorization.lean}, \path{B0176/Valuation/Approximation.lean}, \path{B0176/Valuation/IntegralSolution.lean}, \path{B0176/Valuation/SphericalCriterion.lean}, \path{B0176/Valuation/SmallWitness.lean}, \path{B0176/Series/Kernel.lean}, \path{B0176/Series/PrincipalRank.lean}, \path{B0176/Series/FieldKernel.lean}, \path{B0176/Series/WeakDimension.lean}, \path{B0176/Series/Generation.lean}, \path{B0176/Coherence/RingEquiv.lean}, \path{B0176/Series/Equivalences.lean}
\item[\cref{thm:E}] \path{thm_incoherence}, \path{hahnCounterexample_of_valuation}, \path{nestedBallsCondition_of_isSphericallyComplete}, \path{Statements.WeakDimensionWithoutCoherence}, \path{R0452}, \path{R0451}, \path{weakDimensionWithoutCoherence}, \path{Statements.HigherRankIncoherence}, \path{Statements.HahnCounterexample}, \path{higherRankIncoherence}, \path{not_isRightCoherent_series}, \path{not_spansKernel}, \path{le_val_of_mul_eq}, \path{le_val_of_sum_eq}, \path{sum_eq_of_weighted_sum_eq}, \path{nonneg_of_le_mul}, \path{nsmul_le_nsmul_of_le}, \path{isRightCoherent_integer}, \path{exists_spansKernel_row}, \path{exists_mul_eq_of_le}, \path{exists_min_ne_zero}, \path{exists_factor_single}, \path{exists_factor}, \path{weakDimensionLEOne_integer}, \path{not_weakDimensionLEZero_integer}, \path{hasWeakGlobalDimension_integer}, \path{mem_closedBall_addVal}, \path{isSphericallyComplete_addVal}, \path{addVal_single}, \path{addVal_surjective}, \path{lt_mem_ultrafilter}, \path{interpolationOver_germ}, \path{nsmul_lt_germ}, \path{germ_pos}, \path{hahnCounterexample}, \path{HasWeakGlobalDimension.of_ringEquiv}, \path{InterpolationOver.alphabetInterpolation}, \path{Series.innerRanksPreserved}, \path{Series.isSylvesterDomain_integer}, \path{Series.weakDimensionLETwo_integer}, \path{Series.hasWeakGlobalDimension_integer}, \path{Series.exists_integral_factorization}, \path{Series.toPowerSeries}, \path{Series.reverse}, \path{IsRightCoherent.ringEquiv_iff}, \path{hahn_flatDimension}, \path{thm_hahn_flat_dimension}, \path{cor_exact_dimension}, \path{exists_ultrafilter_singleton}, in \path{P0063/Theorems.lean}, \path{P0063/Corollaries.lean}, \path{B0176/Statements/Main.lean}, \path{B0176/Verify.lean}, \path{B0176/Main.lean}, \path{B0176/Statements/Auxiliary.lean}, \path{B0176/Valuation/Incoherence.lean}, \path{B0176/Valuation/ValuationRing.lean}, \path{B0176/Valuation/HahnCounterexample.lean}, \path{B0176/Valuation/SphericalCriterion.lean}, \path{B0176/Valuation/IntegralFactorization.lean}, \path{B0176/Series/Equivalences.lean}, \path{B0176/Coherence/RingEquiv.lean}, \path{B0212/Flat/Dimension.lean}, \path{P0063Bezout/Theorems.lean}, \path{P0063Bezout/Hahn.lean}, \path{P0063/Examples.lean}
\item[\cref{def:rank}] \path{Mat}, \path{innerRank}, \path{IsSylvesterDomain}, \path{FlatColumnSpace}, \path{FlatKernel}, \path{WeakDimensionLEZero}, \path{WeakDimensionLEOne}, \path{WeakDimensionLETwo}, \path{HasWeakGlobalDimension}, \path{SpansKernel}, \path{IsRightCoherent}, \path{HasFreeRightKernels}, in \path{B0176/Statements/Main.lean}
\item[\cref{lem:homological}] \path{flatKernel_iff_flat}, \path{flatColumnSpace_iff_flat}, \path{flat_iff_matrix}, \path{apply_eq_sum_single}, \path{isRightCoherent_iff_finitePresentation}, \path{ker_fg_iff}, \path{finitePresentation_range_iff}, \path{mem_ker_linearCombination_iff}, \path{Module.Flat.of_forall_isTrivialRelation}, \path{Module.Flat.exists_factorization_of_comp_eq_zero_of_free}, \path{Module.Flat.iff_forall_exists_factorization}, \path{Module.Flat.of_forall_exists_factorization}, \path{Module.projective_lifting_property}, \path{Module.Flat.of_projective}, \path{matrix_weakDimension}, \path{weakDimensionLEZero_iff}, \path{weakDimensionLEOne_iff}, \path{weakDimensionLETwo_iff}, \path{hasFiniteResolutionOfLength_one_of_weakDimensionLETwo}, \path{hasFiniteResolutionOfLength_of_exact}, \path{hasFiniteResolutionOfLength_prod}, \path{hasFiniteResolutionOfLength_succ}, \path{exists_of_hasFiniteResolutionOfLength_succ}, \path{exists_comp_eq_of_injective}, \path{exact_subtype_ker_rangeRestrict}, \path{flatDimensionLE_of_succ}, \path{flatDimensionLE_zero_iff}, \path{flatKernel_iff}, \path{flatColumnSpace_iff}, \path{exists_comp_eq_of_range_le}, \path{flat_prod}, \path{flat_of_exact}, \path{exists_retraction_finsupp}, \path{flat_of_weakDimensionLEZero}, \path{flat_of_weakDimensionLEOne}, \path{flat_ker_of_weakDimensionLETwo}, \path{weakDimensionLEZero_of_flat}, \path{isFlat}, \path{FlatDimensionLE}, \path{thm_matrix_weak_dimension}, \path{cor_exact_dimension}, \path{Module.FinitePresentation.fg_ker_iff}, \path{CategoryTheory.ObjectProperty.hasFiniteResolutionOfLength}, in \path{P0063/Homological.lean}, \path{Mathlib/RingTheory/Flat/EquationalCriterion.lean}, \path{Mathlib/Algebra/Module/Projective.lean}, \path{Mathlib/RingTheory/Flat/Basic.lean}, \path{B0212/Flat/Dimension.lean}, \path{B0212/Flat/Matrix.lean}, \path{B0212/Flat/Exact.lean}, \path{B0212/Flat/Free.lean}, \path{B0212/Statements/Main.lean}, \path{P0063Bezout/Theorems.lean}, \path{P0063Bezout/Hahn.lean}, \path{Mathlib/Algebra/Module/FinitePresentation.lean}, \path{Mathlib/CategoryTheory/ObjectProperty/HasFiniteResolution/Basic.lean}
\item[\cref{def:series}] \path{Series}, \path{Series.coeff_one}, \path{Series.coeff_mul}, \path{Series.C}, \path{Series.degreewiseFinite}, \path{Series.map}, \path{Series.mapDegreewiseFinite}, \path{Series.restrict}, \path{Series.ofPowerSeries}, \path{Series.restrictToLetter}, \path{Series.constantCoeff}, \path{Series.letter}, \path{fieldMatrix}, in \path{B0176/Series/Basic.lean}, \path{B0176/Series/SingleLetter.lean}, \path{B0176/Series/Equivalences.lean}, \path{B0176/Series/WeakDimension.lean}, \path{B0212/Statements/Main.lean}
\item[\cref{def:valuation}] \path{AddValuation}, \path{integer}, \path{closedBall}, \path{InterpolationOver}, in \path{Mathlib/RingTheory/Valuation/Basic.lean}, \path{B0176/Statements/Main.lean}
\item[\cref{def:balls}] \path{BoundedBallChainsIntersect}, \path{IsSphericallyComplete}, \path{NestedBallsCondition}, in \path{B0176/Statements/Main.lean}
\item[\cref{def:fgi}] \path{FinitelyGeneratedInterpolation}, \path{FinitelyGeneratedInterpolationOver}, in \path{B0176/Statements/Main.lean}, \path{B0212/Statements/Main.lean}
\item[\cref{prop:completion}] \path{augmentationIdeal}, \path{mem_augmentationIdeal}, \path{pow_eq_lowIdeal}, \path{augmentationCompletion}, \path{toCompletion}, \path{toCompletion_apply}, \path{completionEquiv}, \path{cor_augmentation_completion}, \path{span_letters_eq_augmentationIdeal}, \path{twoSided_span_letters_eq_augmentationIdeal}, \path{letter_mem_augmentationIdeal}, \path{Series.coeff_mul}, \path{Series.degreewiseFinite}, \path{FreeAlgebra}, in \path{P0063/Completion.lean}, \path{P0063/Corollaries.lean}, \path{B0176/Series/Basic.lean}, \path{Mathlib/Algebra/FreeAlgebra.lean}
\item[\cref{lem:generation}] \path{Series.rightQuotient}, \path{Series.rightQuotient_mul}, \path{Series.rightQuotient_mulVec}, \path{Series.rightQuotient_eq_zero_of_mulVec}, \path{Series.residual}, \path{Series.exists_eq_mulVec}, \path{Series.eq_zero_of_mulVec_eq_zero}, \path{Series.exists_eq_mulVec_of_surjective}, \path{Series.exists_eq_mulVec_of_forall}, in \path{B0176/Series/Generation.lean}, \path{B0176/Valuation/IntegralFactorization.lean}
\item[\cref{prop:kernel-basis}] \path{Series.constantKernel}, \path{Series.exists_kernel_basis}, \path{Series.hasFreeRightKernels}, \path{Series.hasFreeRightKernels_op}, \path{weakDimensionLETwo_of_hasFreeRightKernels}, \path{exists_kernel_basis_le}, in \path{B0176/Series/Kernel.lean}, \path{B0176/Series/FieldKernel.lean}, \path{P0063/Kernels.lean}
\item[\cref{lem:field-complement}] \path{Series.exists_kernel_complement}, \path{Series.isSylvesterDomain}, \path{Series.weakDimensionLEOne}, \path{Series.injective_of_minimal}, in \path{B0176/Series/FieldKernel.lean}, \path{B0176/Series/DegreewiseRank.lean}
\item[\cref{lem:finite-observation}] \path{exists_comp_eq_of_ker_le}, \path{evalForm}, \path{exists_solution}, \path{Series.coeffForm}, \path{Series.evalForm_coeffForm}, \path{Series.exists_constant_formula}, in \path{B0176/LinearAlgebra/LinearSystem.lean}, \path{B0176/Series/FiniteCoefficients.lean}
\item[\cref{lem:relations}] \path{Series.LeftFactor}, \path{Series.LeftFactor.trans}, \path{Series.exists_leftFactor}, \path{Series.exists_common_leftFactor}, \path{Series.InColumnSpace}, \path{Series.InFactor}, \path{Series.InColumnSpace.trans}, \path{Series.exists_leftFactor_family}, \path{Series.FactorRelation}, \path{Series.FactorRelation.add}, \path{Series.FactorRelation.smul}, \path{Series.factorRelations}, \path{Series.exists_factorRelation}, \path{Series.FactorRelation.constant_zero}, \path{Series.FactorRelation.rightQuotient_mem}, \path{Series.IndependentModulo}, \path{Series.exists_maximal_family}, \path{Series.exists_generators_of_relations}, in \path{B0176/Series/CommonFactor.lean}, \path{B0176/Series/FactorRelations.lean}, \path{B0176/Series/PrincipalSeries.lean}
\item[\cref{prop:finite-subalphabet}] \path{FiniteSubalphabetRank}, \path{Series.finiteSubalphabetRank}, \path{Series.pullback}, \path{Series.pullback_mulVec}, \path{Series.pullback_C}, \path{Series.LeftFactor.pullback_map}, \path{Series.InFactor.pullback_map}, \path{Series.FactorRelation.pullback_map}, \path{Series.inclusion}, \path{Series.pullback_restrict}, \path{Series.map_restrict_inclusion}, \path{Series.innerRank_restrict_mono}, \path{Series.exists_maximal_restriction}, \path{Series.projectedColumns}, \path{Series.mem_projectedColumns}, \path{Series.exists_projected_relation}, \path{Series.rightQuotientSet}, \path{Series.rightQuotientSet_mul}, \path{Series.exists_rightQuotient_relation}, in \path{B0176/Series/FiniteSubalphabets.lean}, \path{B0176/Series/PrincipalSeries.lean}, \path{B0176/Series/Restriction.lean}, \path{B0176/Series/ProjectedRelations.lean}
\item[\cref{thm:field-extension}] \path{Statements.SeriesBaseChange}, \path{seriesBaseChange}, \path{fieldExtensionRank}, \path{Series.innerRank_algebraic}, \path{Series.innerRank_extension}, \path{FieldExtensionRank}, \path{seriesBaseChange_of}, \path{Series.diagonal_blocks_le_width}, \path{Series.regularRepresentation}, \path{Series.regularRepresentation_mul}, \path{Series.regularRepresentation_map}, \path{Series.innerRank_le_of_basis}, \path{Series.innerRank_finite_extension}, \path{Series.innerRank_le_of_constants}, \path{Series.exists_field_for_constants}, \path{Series.exists_fixed_vector}, \path{Series.FactorRelation.map_field}, \path{Series.FixedField}, \path{Series.exists_descended_relation}, \path{Series.innerRank_of_fixedField}, \path{Series.translationEquiv}, \path{Series.exists_move_transcendental}, \path{Series.fixedField_of_isAlgClosed}, \path{Series.innerRank_of_isAlgClosed}, \path{Series.innerRank_of_algebraicClosure}, \path{Series.exists_eq_mul_injective}, \path{Series.exists_generators_of_relations}, \path{Series.innerRank_includeMatrix}, in \path{B0176/Statements/Auxiliary.lean}, \path{B0176/Series/BaseChange.lean}, \path{B0176/Series/FieldExtension.lean}, \path{B0176/Series/DiagonalBlocks.lean}, \path{B0176/Series/FiniteExtension.lean}, \path{B0176/Series/ConstantTermDescent.lean}, \path{B0176/Series/InvariantSubspace.lean}, \path{B0176/Series/GaloisDescent.lean}, \path{B0176/Series/AlgebraicallyClosed.lean}, \path{B0176/Series/FieldKernel.lean}, \path{B0176/Series/PrincipalSeries.lean}, \path{B0176/Series/DegreewiseDomain.lean}
\item[\cref{prop:block}] \path{block_properties}, \path{factorization_identities}, \path{C_ne_zero}, \path{C_one}, \path{C_cancel}, \path{block_factorization}, \path{not_properties_of_width}, \path{coeff_finset_sum}, \path{coeff_mul_eq_zero_of_length_lt}, \path{matrix_coeff_mul_eq_zero}, \path{eq_zero_of_mul_self_eq}, \path{C_mul_C}, \path{commute_scalar_C}, \path{mul_eq_scalar_comm}, in \path{B0212/Series/Block.lean}, \path{B0212/Series/Width.lean}
\item[\cref{lem:discrete}] \path{valuationRing_integer}, \path{integer_isFractionRing}, \path{exists_value}, \path{isUnit_of_value_eq_zero}, \path{dvdNotUnit_of_value_lt}, \path{isPrincipalIdealRing_of_orderAddIso}, \path{nonempty_orderAddIso}, \path{isPrincipalIdealRing_iff_nonempty_orderAddIso}, \path{not_isField_integer}, in \path{B0212/Valuation/Discrete.lean}, \path{P0063Bezout/Bezout.lean}
\item[\cref{lem:lattice}] \path{exists_vecMul_eq_zero}, \path{exists_pivot}, \path{exists_transition}, \path{exists_latticeChain}, \path{LatticeChain.mem_of_basis_mul_mem}, \path{LatticeChain.basis_mul_mem}, \path{LatticeChain}, \path{LatticeChain.partialSeries_succ}, \path{LatticeChain.partialSeries_eq_add}, \path{LatticeChain.series_eq_add}, \path{LatticeChain.series_mul_mem}, \path{LatticeChain.det_completion}, \path{LatticeChain.basis_mul_constantCoeff_mem}, \path{constantCoeff_series}, \path{basis_mul_constantCoeff_mem_of_series_mul}, in \path{B0176/Valuation/Lattice.lean}, \path{B0176/Valuation/LatticeSeries.lean}, \path{B0212/Witness/Extraction.lean}
\item[\cref{prop:obstruction}] \path{exists_uniformWitness}, \path{le_of_mul_eq_smul_one_of_field}, \path{constantCoeff_ofPowerSeries}, \path{C_ne_zero_of_ne_zero}, \path{exists_row}, \path{constantCoeff_series}, \path{basis_mul_constantCoeff_mem_of_series_mul}, \path{interpolation_of_series_factorization}, \path{exists_latticeChain}, \path{LatticeChain.mem_of_basis_mul_mem}, \path{LatticeChain.basis_mul_mem}, \path{LatticeChain.series_mul_map_C_mem}, \path{LatticeChain.series_eq_add}, \path{LatticeChain.det_completion}, \path{LatticeChain.series_mul_mem}, \path{LatticeChain.C_mul_series_mem}, \path{liftMatrix}, \path{map_liftMatrix}, \path{map_subtype_injective}, \path{flatKernel_descends}, \path{le_innerRank}, \path{innerRank_le_of_eq_mul}, \path{innerRank_map_le_of_eq_mul}, \path{innerRank_map_le}, \path{innerRank_map_eq_of_leftInverse}, \path{Series.restrictToLetter_ofPowerSeries}, \path{Series.map_ofPowerSeries}, in \path{B0212/Witness/Uniform.lean}, \path{B0212/Witness/Row.lean}, \path{B0212/Witness/Extraction.lean}, \path{B0176/Valuation/Lattice.lean}, \path{B0176/Valuation/LatticeSeries.lean}, \path{B0176/Valuation/Witness.lean}, \path{B0176/Valuation/SmallWitness.lean}, \path{B0176/Rank/InnerRank.lean}, \path{B0176/Series/SingleLetter.lean}
\item[\cref{cor:explicit-witness}] \path{cor_indexed_degree}, \path{not_interpolationOver_one}, \path{cor_scalar_witness}, \path{cor_alphabet_witness}, \path{DegreeAtMost}, \path{DegreeAtMost.mono}, \path{DegreeAtMost.mul}, \path{DegreeAtMost.neg}, \path{degreeAtMost_zero}, \path{degreeAtMost_sum}, \path{degreeAtMost_C}, \path{degreeAtMost_letterSeries}, \path{degreeAtMost_of_map}, \path{cor_indexed_witness}, \path{thm_row_witness}, \path{Statements.InterpolationRowWitness}, \path{FinitelyGeneratedInterpolationOver}, \path{R0580}, \path{interpolationRowWitness}, \path{not_properties_of_interpolationOver}, \path{isIntegral_sum_letterSeries_mul}, \path{isIntegral_letterSeries}, \path{coeff_letterSeries_of_exists}, \path{coeff_letterSeries_of_not_exists}, \path{block_properties}, \path{exists_failure_data}, \path{exists_letters}, \path{Series.letterSeries}, \path{Series.coeff_letterSeries_letter}, \path{Series.coeff_letterSeries_nil}, \path{exists_min_val}, \path{val_le_val_sum}, in \path{P0063Bezout/Witness.lean}, \path{P0063Bezout/Theorems.lean}, \path{B0212/Statements/Main.lean}, \path{B0212/Verify.lean}, \path{B0212/Witness/Uniform.lean}, \path{B0212/Valuation/LargeAlphabet.lean}, \path{B0212/Series/Block.lean}, \path{B0176/Valuation/LargeAlphabet.lean}, \path{B0176/Valuation/Necessity.lean}
\item[\cref{prop:factorization-criterion}] \path{Series.IntegralFactorization}, \path{Series.IntegralFactorization.innerRanks}, \path{Series.IntegralFactorization.sylvester}, \path{Series.IntegralFactorization.weakDimension}, \path{Series.hasWeakGlobalDimension_two}, \path{Series.IsIntegral}, \path{Series.integralPreimage}, \path{exists_val_pos}, \path{Series.liftMatrix}, \path{Series.map_liftMatrix}, \path{Series.matrix_map_val_injective}, \path{Series.matrix_map_val_mul}, \path{Series.mul_isIntegral}, \path{Series.isIntegral_map}, \path{Series.exists_eq_mul_injective}, \path{Series.isSylvesterDomain}, \path{Series.exists_kernel_basis}, \path{Series.eq_zero_of_mulVec_eq_zero}, \path{Series.not_weakDimensionLEOne}, \path{innerRank_map_le}, \path{innerRank_le_of_eq_mul}, in \path{B0176/Valuation/FactorizationCriterion.lean}, \path{B0176/Valuation/IntegralFactorization.lean}, \path{B0176/Valuation/SphericalCriterion.lean}, \path{B0176/Series/FieldKernel.lean}, \path{B0176/Series/Kernel.lean}, \path{B0176/Series/Generation.lean}, \path{B0176/Series/WeakDimension.lean}, \path{B0176/Rank/InnerRank.lean}
\item[\cref{lem:leading}] \path{Series.constantImage}, \path{Series.mul_mem_constantImage}, \path{Series.CoefficientBound}, \path{Series.leadingIdeal}, \path{Series.ConstantsVanish}, \path{Series.IntegralOn}, \path{Series.evalForm_coeffForm_eq}, \path{Series.exists_const_bound}, \path{Series.leadingThresholds}, \path{Series.leadingThresholds_bddAbove}, \path{Series.leadingIdeal_lower_bound}, \path{Series.integer_mul_iff}, \path{exists_ne_zero_mul_mem}, \path{Series.exists_constant_formula}, in \path{B0176/Valuation/Approximation.lean}, \path{B0176/Valuation/IntegralFactorization.lean}, \path{B0176/Valuation/SimultaneousLift.lean}, \path{B0176/Valuation/FiniteImage.lean}, \path{B0176/Series/FiniteCoefficients.lean}
\item[\cref{lem:simultaneous-lift}] \path{Series.Approximable}, \path{Series.ConstantCosetsIntersect}, \path{Series.Approximable.extend}, \path{Series.CoefficientBound.add}, \path{Series.CoefficientBound.sub}, \path{Series.CoefficientBound.mono}, \path{Series.Approximable.complete}, \path{Series.remainder}, \path{Series.remainder_eq}, \path{Series.Approximable.remainder}, \path{Series.Approximable.exists_solution_bounds}, \path{Series.exists_lift_of_intersect}, \path{Series.integer_mul_iff}, \path{Series.rightQuotient}, \path{Series.rightQuotient_mulVec}, in \path{B0176/Valuation/Approximation.lean}, \path{B0176/Valuation/IntegralSolution.lean}, \path{B0176/Valuation/SimultaneousLift.lean}, \path{B0176/Series/Generation.lean}
\item[\cref{lem:bounded-cosets}] \path{exists_mem_bounded_cosets}, \path{IsIntegerModule}, \path{IsIntegerModule.le_total}, \path{IsIntegerModule.val_lt}, \path{IsIntegerModule.mem_of_val_le}, \path{coset_subset}, \path{closedBall_subset}, \path{Series.constantImage_bound}, \path{Series.constantCosetsIntersect_of_bounded}, \path{Series.exists_simultaneous_lift}, in \path{B0176/Valuation/BoundedCosets.lean}, \path{B0176/Valuation/SphericallyComplete.lean}, \path{B0176/Valuation/Approximation.lean}, \path{B0176/Valuation/SimultaneousLift.lean}
\item[\cref{lem:intermediate}] \path{exists_intermediate_value}, \path{Series.exists_common_divisor_of_lift}, \path{InterpolationBetween}, \path{InterpolationOver.interpolationBetween}, \path{mk_option_le}, \path{exists_surjective_of_le}, \path{Series.leadingIdeal_lower_bound}, in \path{B0176/Valuation/CommonDivisor.lean}, \path{B0176/Valuation/IntegralFactorization.lean}, \path{B0176/Valuation/LargeAlphabet.lean}, \path{B0176/Valuation/SimultaneousLift.lean}
\item[\cref{prop:bounded-factorization}] \path{Series.integralFactorization_of_bounded}, \path{Series.exists_factorization_of_bounded}, \path{Series.exists_elimination}, \path{Series.exists_eq_mulVec_of_forall}, \path{Series.rightQuotient_mem}, \path{Series.sub_mem_integralPreimage}, \path{Series.mem_leadingIdeal_zero}, \path{Series.C_mul_mul_C_inv}, \path{Series.C_inv_mul_C_mul}, \path{Series.eq_zero_of_mulVec_eq_zero}, in \path{B0176/Valuation/FactorizationCriterion.lean}, \path{B0176/Valuation/BoundedFactorization.lean}, \path{B0176/Valuation/IntegralFactorization.lean}, \path{B0176/Series/Generation.lean}
\item[\cref{lem:residue-detection}] \path{Series.exists_coeffs_for_residueTail}, \path{Series.exists_lift_of_mem_residueTail}, \path{Series.injective_of_independentModuloTail}, \path{Series.mulVec_mem_residueTail}, \path{Series.exists_residue_generators}, \path{Series.exists_maximal_independent}, \path{Series.residueImage}, \path{Series.residueTail}, \path{Series.exists_relation_residueTail}, \path{Series.residueVec_mem_residueTail}, \path{Series.residueSeries_mul}, \path{Series.exists_integralIn_lift}, \path{Series.ofRightQuotients}, \path{Series.rightQuotient_ofRightQuotients}, \path{Series.exists_eq_mulVec}, \path{Series.rightQuotient_mulVec}, \path{Series.rightQuotient_eq_zero_of_mulVec}, \path{Series.detectsConstants_of_injective}, in \path{B0176/Valuation/ResidueCoefficients.lean}, \path{B0176/Valuation/ResidueGenerators.lean}, \path{B0176/Valuation/ResidueImage.lean}, \path{B0176/Series/Generation.lean}, \path{B0176/Series/DegreewiseFinite.lean}
\item[\cref{lem:coarsening}] \path{Series.exists_coarsened_lift}, \path{Series.exists_finite_lift}, \path{Series.exists_integral_scalar}, \path{Series.val_affine}, \path{coarsening}, \path{coarseningIdeal}, \path{coarseningIdeal_maximal}, \path{exists_coarsening_residue}, \path{Series.exists_coeffs_for_residueTail}, \path{Series.exists_lift_of_mem_residueTail}, in \path{B0176/Valuation/CoarsenedLift.lean}, \path{B0176/Valuation/Coarsening.lean}, \path{B0176/Valuation/ResidueCoefficients.lean}
\item[\cref{prop:countable-cofinal}] \path{Series.exists_lift_of_cofinalCoset}, \path{Series.exists_lift_of_countable_cofinal}, \path{Series.CofinalCoset}, \path{Series.cofinalCoset_of_not_intersect}, \path{Series.exists_separated_sequence}, \path{Series.constantImage_gap}, \path{Series.cofinalCoset_of_interlacing}, \path{Series.constantImage_mono}, \path{Series.constantImage_module}, \path{Series.exists_lift_of_coset}, \path{IsIntegerModule.val_lt}, \path{IsIntegerModule.mem_of_val_le}, \path{Series.exists_lift_of_intersect}, \path{Series.leadingThresholds_bddAbove}, in \path{B0176/Valuation/CountableDivisibility.lean}, \path{B0176/Valuation/ThresholdCosets.lean}, \path{B0176/Valuation/CosetLift.lean}, \path{B0176/Valuation/SphericallyComplete.lean}, \path{B0176/Valuation/SimultaneousLift.lean}
\item[\cref{lem:common-divisor}] \path{Series.exists_countable_divisor}, \path{Series.exists_cofinal_of_no_divisor}, \path{Series.exists_common_divisor_of_lift}, \path{InterpolationOver.nat_sum}, in \path{B0176/Valuation/CountableDivisibility.lean}, \path{B0176/Valuation/CommonDivisor.lean}, \path{B0176/Valuation/BoundedCriterion.lean}
\item[\cref{lem:iterated-choice}] \path{Series.Column}, \path{Series.Normalized}, \path{Series.IntegralMultiple}, \path{Series.Lifts}, \path{Series.HasCommonLift}, \path{Series.IntegralMultiple.mono}, \path{Series.Lifts.mono}, \path{Series.exists_normalized_lift}, \path{Series.exists_nonzero_of_no_common}, \path{Series.translations}, \path{Series.translations_lower}, \path{Series.translations_comparable}, \path{Series.leadingThresholds_lower}, \path{Series.Precedes}, \path{Series.LiftFamily}, \path{Series.EventuallyOn}, \path{Series.EventuallyOn.mono}, \path{Series.EventuallyOn.and}, \path{Series.eventuallyOn_of_forall}, \path{Series.eventuallyOn_normalized}, \path{Series.EventuallyOn.diagonal}, \path{Series.LiftOrder}, \path{Series.exists_liftOrder}, \path{Series.exists_countable_divisor}, in \path{B0176/Valuation/NormalizedLift.lean}, \path{B0176/Valuation/TranslationStabilizer.lean}, \path{B0176/Valuation/UniformBound.lean}, \path{B0176/Valuation/IteratedFilter.lean}, \path{B0176/Valuation/IntegralMultiples.lean}, \path{B0176/Valuation/CountableDivisibility.lean}
\item[\cref{prop:uniform-bound}] \path{Series.SeparatelyAffine}, \path{Series.SeparatelyAffine.update}, \path{Series.translationStabilizer}, \path{Series.exists_gap_of_not_cofinalCoset}, \path{Series.exists_bound_of_translation}, \path{Series.leadingThresholds_lower}, \path{Series.not_cofinal_of_no_common}, \path{Series.Lifts.affine}, \path{Series.exists_smaller_of_precedes}, \path{Series.uniform_bound_step}, \path{Series.uniform_bound_family}, \path{Series.exists_smaller_leading}, \path{Series.exists_uniform_bound}, \path{Series.eventuallyOn_integralMultiple}, in \path{B0176/Valuation/SeparateAffinity.lean}, \path{B0176/Valuation/TranslationStabilizer.lean}, \path{B0176/Valuation/NormalizedLift.lean}, \path{B0176/Valuation/UniformBound.lean}, \path{B0176/Valuation/IntegralMultiples.lean}
\item[\cref{thm:countable-factorization}] \path{Series.IntegralFactorization}, \path{Series.exists_multiplier_of_elimination}, \path{Series.exists_integral_multiplier}, \path{Series.integralFactorization_of_countable}, \path{Series.liftMatrixAt}, \path{Series.eliminate}, \path{Series.eliminate_affine}, \path{Series.Admissible}, \path{Series.Elimination}, \path{Series.Elimination.succ}, \path{Series.eventuallyOn_elimination}, \path{Series.residualAt}, \path{Series.residualAt_affine}, \path{Series.Elimination.constant_zero}, \path{Series.eventuallyOn_residualAt}, \path{Series.exists_simultaneous_elimination}, \path{Series.separatelyAffine_const}, \path{Series.SeparatelyAffine.sub}, \path{Series.SeparatelyAffine.succ}, \path{Series.SeparatelyAffine.mul_entry}, \path{Series.exists_eq_mulVec_of_forall}, \path{Series.sub_mem_integralPreimage}, \path{Series.rightQuotient_mem}, \path{InterpolationOver.interpolationBetween}, \path{Series.leadingIdeal_lower_bound}, \path{exists_intermediate_value}, in \path{B0176/Valuation/FactorizationCriterion.lean}, \path{B0176/Valuation/ValuationCriterion.lean}, \path{B0176/Valuation/SuccessiveElimination.lean}, \path{B0176/Valuation/EliminationPath.lean}, \path{B0176/Valuation/SeparateAffinity.lean}, \path{B0176/Valuation/IntegralFactorization.lean}, \path{B0176/Valuation/SimultaneousLift.lean}, \path{B0176/Valuation/CommonDivisor.lean}
\item[\cref{def:hahn}] \path{HahnSeries}, \path{HahnSeries.addVal}, \path{Filter.Germ}, \path{Filter.Germ.instLinearOrder}, in \path{Mathlib/RingTheory/HahnSeries/Basic.lean}, \path{Mathlib/RingTheory/HahnSeries/Valuation.lean}, \path{Mathlib/Order/Filter/Germ/Basic.lean}, \path{Mathlib/Order/Filter/FilterProduct.lean}
\item[\cref{prop:separation}] \path{Statements.InterpolationDimensionTwo}, \path{R0579}, \path{interpolationDimensionTwo}, \path{finiteSupportSubring}, \path{exists_embDomain_eq}, \path{exists_finite_support_subset_closure}, \path{finiteSupportField}, \path{finiteSupportValuation}, \path{monomial}, \path{finiteSupportValuation_apply}, \path{finiteSupportValuation_monomial}, \path{not_nestedBallsCondition}, \path{finiteSupportHahnField}, \path{finitelyGeneratedInterpolation_one_of_real}, \path{exists_not_mem_closure_of_finite}, \path{interpolationOver_real}, \path{addVal_single}, \path{thm_interpolation_two}, \path{cor_generated_subfield}, in \path{B0212/Statements/Main.lean}, \path{B0212/Verify.lean}, \path{B0212/Witness/Uniform.lean}, \path{B0212/Hahn/FiniteSupport.lean}, \path{B0212/Hahn/FiniteSupportField.lean}, \path{B0212/Hahn/FinitelyGenerated.lean}, \path{B0212/Valuation/Degreewise.lean}, \path{B0176/Valuation/HahnCounterexample.lean}, \path{P0063Bezout/Theorems.lean}
\item[\cref{prop:lex}] \path{lexExample}, \path{not_weakDimensionLETwo_and_not_isSylvesterDomain}, \path{nsmul_le_val_coeff_zero_of_mul_eq}, \path{mul_inv_pow_mem_integer}, \path{one_le_fst_of_forall_nsmul_le}, \path{lex_nsmul_toLex}, \path{toPowerSeries_ofPowerSeries_unit}, \path{toPowerSeries_C}, \path{Statements.LexExample}, \path{not_isRightCoherent_series}, \path{le_val_of_mul_eq}, \path{one_le_innerRank}, \path{le_innerRank}, \path{eq_zero_of_eq_mul_width_zero}, \path{innerRank_map_eq_of_leftInverse}, \path{cor_bezout_counterexample}, \path{valuationRing_integer}, \path{cor_completion_bezout}, \path{completionEquiv}, \path{augmentationCompletion}, \path{degreewiseEquiv}, \path{IsSylvesterDomain.of_ringEquiv}, \path{innerRank_map_ringEquiv}, \path{exists_mul_eq_of_le}, \path{Series.toPowerSeries}, \path{WeakDimensionLETwo.of_ringEquiv}, \path{IsRightCoherent.of_ringEquiv}, \path{ValuationRing.instIsBezout}, in \path{B0176/Valuation/LexExample.lean}, \path{B0176/Statements/Auxiliary.lean}, \path{B0176/Valuation/Incoherence.lean}, \path{B0176/Rank/InnerRank.lean}, \path{P0063/Examples.lean}, \path{P0063/Completion.lean}, \path{P0063/Principal.lean}, \path{B0176/Valuation/ValuationRing.lean}, \path{B0176/Series/Equivalences.lean}, \path{B0176/Valuation/HahnCounterexample.lean}, \path{B0176/Coherence/RingEquiv.lean}, \path{Mathlib/RingTheory/Valuation/ValuationRing.lean}
\end{itemize}
\end{small}